\documentclass[11pt,a4paper]{article}
\usepackage{jheppub}
\usepackage{amsmath,amssymb,mathtools,graphicx}
\usepackage{xcolor}
\definecolor{links}{RGB}{11,82,118}
\hypersetup{colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,linktoc=all}
\makeatletter
\def\@fpheader{\strut}
\makeatother
\usepackage{etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em \@plus\p@}{.32em plus .5pt minus .4pt}{}{}
\makeatother
\renewcommand{\beforetochook}{\pagestyle{myplain}\pagenumbering{roman}%
  \begingroup\hypersetup{linkcolor=black}%
  \renewcommand{\baselinestretch}{1}\small}
\renewcommand{\afterTocSpace}{\endgroup\medskip}
\renewcommand{\afterTocRuleSpace}{\clearpage}
\graphicspath{{figures/}}
\allowdisplaybreaks[1]
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\av}[1]{\left\langle#1\right\rangle_{\theta}}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\D}{\mathbb D}
\newcommand{\pr}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\difarea}{\frac{\dd^2z}{\pi}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\PaperTitle}{Geometric Quantization of Thermal Krylov Dynamics}
\newcommand{\entry}[1]{\paragraph{#1.}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{\PaperTitle}
\author[a,b]{Xichen Li}
\affiliation[a]{Institute of Theoretical Physics, Chinese Academy of Sciences, Beijing 100190, China}
\affiliation[b]{School of Physical Sciences, University of Chinese Academy of Sciences,
No. 19A Yuquan Road, Beijing 100049, China}
\emailAdd{lixichen@itp.ac.cn}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={Xichen Li},
  pdfkeywords={Black Holes, AdS-CFT Correspondence, Quantum Information}}
\abstract{We show that the Krylov number operator for a finite-temperature
thermofield double quantizes an action in the energy--time plane.
Bohr--Sommerfeld quantization fixes the area enclosed by each orbit,
while Berry parallel transport of holomorphic thermal states fixes
its shape. In complex time each orbit encloses a regular harmonic
disk whose symplectic area, in quantum units, bounds the Krylov
complexity along the orbit. On analytic branches where separated
thermal packets have exponentially small overlaps, we reconstruct
the Krylov number states and prove that this bound is saturated at
leading semiclassical order. The evolving thermofield double is
localized at one point on the orbit, whereas the number state of
the same semiclassical complexity samples the entire orbit uniformly
in angle and has an arcsine energy distribution. For static neutral
AdS black holes with constant-curvature horizons, we express this
action as a curvature-weighted spacetime volume. On an isolated
planar saddle in any dimension, the horizon separates two distinct
growth laws at late times: the exterior supplies the leading quadratic
term \(M_\beta t^2/\beta\), while the growth rate of the interior
action approaches the Lloyd value \(2M_\beta/\pi\) from below.}
\begin{document}
\maketitle
\raggedbottom

\section{Introduction}\label{sec:intro}

Krylov complexity measures the spread of a state or an operator
under time evolution \cite{BCMW,Parker}. For a state, one
orthogonalizes \(\ket{\psi_0},H\ket{\psi_0},H^2\ket{\psi_0},\ldots\)
to obtain a basis \(\{\ket{K_n}\}\) in which \(H\) couples nearest
neighbors. We take the finite-temperature thermofield double
(TFD) \(\ket{\Omega_\beta}\) as the initial state and evolve
the right copy with \(H=H_R\). Its complexity is the expectation
value of the Krylov number operator \(N_\beta\),
\[
 K_\beta(t)=\sum_{n\ge0}n\abs{\bra{K_n}\ee^{-\ii tH}\ket{\Omega_\beta}}^2,
 \qquad N_\beta\ket{K_n}=n\ket{K_n}.
\]

What measures this spread in the dual black hole geometry
\cite{Maldacena}? Both the maximal volume of the Einstein--Rosen
bridge \cite{Stanford} and the Wheeler--DeWitt action \cite{CA}
grow linearly at late times. On the Jackiw--Teitelboim (JT)
disk, by contrast, \(K_\beta(t)\sim
\langle H\rangle_\beta t^2/\beta\) at fixed Schwarzian coupling,
with energy measured from threshold \cite{LiSpectral}.
Quadratic growth also holds for isolated planar AdS black holes
in any dimension when the semiclassical limit is taken first
\cite{BTZ1}. We seek a bulk dual of this quadratic growth and
ask whether it contains a geometrically distinguished contribution
that grows linearly at the Lloyd rate \(2M_\beta/\pi\)
\cite{ML,Lloyd}, where \(M_\beta\) is the mass of the reference
black hole.

The choice of reference state matters for the bulk interpretation.%
\footnote{For certain coherent states the spread measures an area
\cite{CMP}, and for suitable AdS probes its growth rate measures
radial momentum \cite{LiTian}.}
In the double-scaled Sachdev--Ye--Kitaev model the zero-chord
state generates a basis of definite lengths in the JT limit
\cite{Rabinovici}. One can follow the prepared TFD in that
basis \cite{HPS}. When the TFD itself generates the basis,
the late-time spread is proportional to the second moment of
the renormalized length \cite{LiSpectral}. We exhibit two JT packets
centered at the same classical length but at different momenta.
Their complexities differ at leading semiclassical order.

We show that \(N_\beta\) quantizes an action in the plane of
mass \(M\) and relative boundary time \(t\). The TFD evolves
at fixed mass \(M_\beta\) in the classical limit. By contrast,
the rotation \(\ee^{-\ii\varphi N_\beta}\) preserves the site
probabilities but changes the relative phases between neighbors,
allowing the energy to vary at fixed complexity. Over one turn
the semiclassical center of the packet traces a closed orbit
\(\Gamma\). Bohr--Sommerfeld quantization associates site \(n\)
with the area
\[
 I_\beta[\Gamma]=\frac{1}{2\pi}\oint_\Gamma M\,\dd t=n .
\]
The area alone does not tell us when the evolving TFD reaches
this orbit. For that we need its shape.

We find that the orbits bound a nested family of \emph{regular
harmonic disks}. To see what selects them, continue the TFD
to complex time \(w=x+\ii t\). This varies the preparation
temperature, \(s^{-1}=(\beta+2x)^{-1}\), while keeping the
Krylov basis fixed. To construct \(\ket{K_n}\), we superpose
thermal packets around a closed curve. The \(n\)th Fourier mode
of the holomorphic vector in the conformal angle excludes all
higher sites by their order of vanishing at \(w=0\). For nearby
packets to add coherently, we choose the curve so that the Fourier
phase cancels the Berry phase locally. This selects precisely
the domains on which the average of every harmonic function
with respect to the Berry area measure \cite{BLS0} equals its
value at the origin. The Fourier mode can still contain lower
sites. To isolate a number state we fix the amplitude along
the orbit by requiring neighboring states to be orthogonal.

Let \(\Lambda\) set the scale of the thermal contribution to
\(\log Z\). At finite \(\Lambda\) the area \(I_Z(t)\) of the regular
disk through \(\ii t\), in quantum units, bounds the spread:
\begin{equation}
 K_\beta(t)=I_Z(t)-\mathcal D_\Lambda(\ii t),\qquad
 \mathcal D_\Lambda(\ii t)\ge0 .
 \label{eq:master}
\end{equation}
On an analytic branch where separated packets have exponentially
small overlaps, the deficit is subleading. The disk area then
gives the semiclassical complexity \(I_\beta(M_\beta,t)\).
Conversely, the contours of constant semiclassical complexity
recover the same disks.

At equal leading complexity an energy measurement distinguishes
the evolving TFD from a number state. The TFD is localized at
one point of the orbit, with mass sharply peaked at \(M_\beta\).
The reconstructed \(\ket{K_n}\) samples the entire orbit uniformly
in the canonical angle. Since the mass varies sinusoidally in
that angle, its distribution is the arcsine law between the two
turning masses. In the class of compact two-dimensional CFTs
we study, the difference is also visible in entanglement.
For a nontrivial orbit entirely in the black hole phase, the
left--right entropy of the number state exceeds that of the TFD
but falls below the equilibrium entropy at its mean mass.

The same arcsine law gives the mass distribution of one
infinitesimal layer of action. Adding the layers up to the orbit
through \((M_\beta,t)\) fills the disk. On a single black hole
branch we map each mass to a section of the reference geometry
with the corresponding horizon area, and each boundary time to
an ingoing null ray. The disk
then sweeps out a region \(\mathcal R(t)\). For neutral static
AdS black holes with constant-curvature horizons in Einstein
gravity we obtain
\[
 I_\beta(M_\beta,t)=\frac{1}{32\pi^2G_N}\int_{\mathcal R(t)}
  (\mathcal R_\Sigma-2\Lambda_{\rm cos})\sqrt{-g}\,\dd^{D+1}x .
\]
Here \(\Lambda_{\rm cos}\) is the cosmological constant and
\(\mathcal R_\Sigma\) is the intrinsic Ricci scalar of a
transverse section in \(D+1\) spacetime dimensions.

We find that the horizon itself selects the contribution with
the Lloyd rate. It cuts \(\mathcal R(t)\) at \(M=M_\beta\).
While the upper turning mass can grow without
bound, the interior samples only the finite interval between
the branch minimum \(M_0\) and \(M_\beta\). As long as the orbit
lies on this black hole branch, the interior action satisfies
\[
  \frac{\dd I_{\rm in}}{\dd t}<\frac{2(M_\beta-M_0)}{\pi},
  \qquad t>0 .
\]
On isolated planar saddles \(M_0=0\), and the rate approaches
the bound from below. Other fixed radial cuts also yield linear
growth at late times, but with a different slope. The leading
term \(M_\beta t^2/\beta\) comes entirely from the exterior.
On regular orbits the same mass measurement resolves both
the layer and the region. The probability of finding \(M<M_\beta\)
gives the interior fraction of one layer in a number state,
and of the whole region in a uniform mixture of the sites up
to that orbit.

How far in time can we follow this construction? Although
the TFD evolves at fixed mass, the lower turning point of
its orbit probes ever colder black holes. On a single stable
analytic branch, suppose the mass \(M_s\) at inverse temperature
\(s\) decreases from infinity to \(M_0\) as \(s\) increases from
zero to infinity. The regular disks reach
arbitrarily late times precisely when
\[
 \int_\beta^\infty\sqrt{M_s-M_0}\,\dd s=\infty .
\]
The integral diverges logarithmically for JT and isolated BTZ.
For planar black holes in \(D+1\) dimensions with \(D>2\),
\(M_s\propto s^{-D}\) and the orbit reaches zero mass at finite
time. The regular disks end there, yet the continued action
still gives the leading spread for the isolated planar spectrum.
A competing saddle can intervene earlier. In a class of compact
CFTs we establish agreement with the BTZ action up to and
including first contact with thermal AdS.

Section~\ref{sec:thermal} constructs the orbits and derives the
exact relation between action and complexity.
Section~\ref{sec:quantization} reconstructs the semiclassical
number states and treats contact with a spectral edge.
Section~\ref{sec:gravity} maps the action into black hole spacetime
and tests the construction in JT gravity and holographic CFTs.
Section~\ref{sec:discussion} concludes. The appendices collect
proofs and auxiliary calculations.

\section{Thermal geometry and the Krylov action}\label{sec:thermal}

Our aim is to identify the classical motion generated by the
Krylov number operator. We start with the quantum chain at
inverse temperature \(\beta\). Consider a family of systems with
\(Z_\Lambda(s)=\Tr\ee^{-sH}\), where \(\Lambda\) is the dimensionless
scale of the thermal contribution to \(\log Z_\Lambda\). Examples
are the number of independent copies of a system and \(N_{\rm c}^2\)
in a deconfined adjoint theory. The trace is over one Hilbert
space. On the doubled space the TFD is
\begin{equation}
 \ket{K_0}=\ket{\Omega_\beta}
 =\frac{\sum_i\ee^{-\beta E_i/2}\ket{\bar i}_L\ket i_R}
 {\sqrt{Z_\Lambda(\beta)}} .
 \label{eq:TFD}
\end{equation}
Here the bar denotes conjugation on the left. We evolve only the
right copy, writing \(H=H_R\). For
\(\ket{\Omega_\beta(t)}=\ee^{-\ii tH}\ket{K_0}\),
\[
 \left.(\ii\partial_t)^n\ket{\Omega_\beta(t)}\right|_{t=0}
 =H^n\ket{K_0},\qquad n=0,1,\ldots .
\]
Orthonormalizing these derivatives in order gives the Krylov
basis \(\{\ket{K_n}\}\) and the Lanczos recursion \cite{BCMW}
\begin{equation}
 H\ket{K_n}=b_{n+1}\ket{K_{n+1}}+a_n\ket{K_n}
              +b_n\ket{K_{n-1}},
 \qquad b_0=0 .
 \label{eq:chain}
\end{equation}
We choose \(b_n>0\) for \(n\ge1\) until the chain terminates.
Expanding the state as
\(\ket{\Omega_\beta(t)}=\sum_n\psi_n(t)\ket{K_n}\),
we measure its spread by the Krylov state complexity
\begin{equation}
 K_\beta(t)=\sum_n n\,|\psi_n(t)|^2
 =\bra{\Omega_\beta(t)}N_\beta\ket{\Omega_\beta(t)},\qquad
 N_\beta\ket{K_n}=n\ket{K_n}.
 \label{eq:complexity}
\end{equation}

The operator \(H\) moves the state along the chain. By contrast,
\(\ee^{-\ii\varphi N_\beta}\) rotates the phase at site \(n\) by
\(-n\varphi\) and returns to the identity at \(2\pi\). In an
oscillator the corresponding classical motion is a rotation on
circles of constant action. To find the thermal orbits we need
both a phase space and a rule that selects the curves of fixed
Krylov number.

\subsection{Quantum geometry of the thermal states}\label{sec:thermgeom}

Real time alone traces a line of fixed energy distribution.
To move off that line without changing the Krylov basis, we
vary the Euclidean preparation time of the state we measure.
Both operations are contained in the holomorphic vector
\(V_\Lambda(w)=\ee^{-wH}\ket{K_0}\), \(w=x+\ii t\).
Changing the reference \(\beta\) itself would instead move the
basis (appendix~\ref{app:basis-response}).

For the TFD, let \(\nu\) count energy levels with multiplicity,
or more generally let it be a positive spectral measure.
The seed weights are
\[
 \dd\mu_\beta(E)=\frac{\ee^{-\beta E}}{Z_\Lambda(\beta)}\dd\nu(E),
 \qquad Z_\Lambda(s)=\int\ee^{-sE}\dd\nu(E).
\]
We assume that the support contains at least two energies and
that \(Z_\Lambda(s)\) is finite on an open interval about \(\beta\).
In the spectral representation of \eqref{eq:chain},
\(\ket{K_n}=p_n(H)\ket{K_0}\), where \(p_n\) is the degree-\(n\)
orthonormal polynomial for \(\mu_\beta\) with positive leading
coefficient (appendix~\ref{app:cyclic}).

For \(s=\beta+2x\) in this interval,
\begin{equation}
 \norm{V_\Lambda(w)}^2=\int\ee^{-2xE}\dd\mu_\beta(E)
 =\frac{Z_\Lambda(s)}{Z_\Lambda(\beta)} .
 \label{eq:thermal-norm}
\end{equation}
The normalized packets and their overlaps are
\begin{align}
 \ket{\psi_w}&=\frac{V_\Lambda(w)}{\norm{V_\Lambda(w)}}
 =\ee^{-\ii tH}\ket{\Omega_{s_w}},\qquad s_w=\beta+2\Re w ,
 \label{eq:states}\\
 \langle\psi_v|\psi_w\rangle&=
 \frac{Z_\Lambda(\beta+w+\bar v)}{\sqrt{Z_\Lambda(s_w)Z_\Lambda(s_v)}} .
 \label{eq:overlap}
\end{align}

It is the mean energy, rather than the preparation time, that
is canonically conjugate to \(t\). Indeed, differentiating the
normalized packet gives
\[
 \dd\ket{\psi_w}
 =\big[-(H-\langle H\rangle_s)\,\dd x-\ii H\,\dd t\big]\ket{\psi_w}.
\]
Its Berry connection and curvature are therefore
\begin{equation}
 \mathcal A=\ii\langle\psi_w|\dd\psi_w\rangle
            =\langle H\rangle_s\,\dd t,\qquad
 \dd\mathcal A=\dd\langle H\rangle_s\wedge\dd t .
 \label{eq:berry-energy}
\end{equation}
The metric on the packet rays also follows from the partition
function. For any nonvanishing holomorphic vector \(V(w)\),
let \(P_w\) project onto its span. The Fubini--Study metric is
\cite{BLS0}
\begin{equation}
 \dd s_{\rm FS}^2=g_{w\bar w}|\dd w|^2,\qquad
 g_{w\bar w}=\partial_w\partial_{\bar w}\log\norm{V(w)}^2
 =\frac{\norm{(1-P_w)\partial_w V(w)}^2}{\norm{V(w)}^2}.
 \label{eq:ray-geometry}
\end{equation}
For \(V_\Lambda\) the K\"ahler potential per unit \(\Lambda\) is
\begin{equation}
 \phi_\Lambda(s):=\frac1\Lambda\log
 \frac{Z_\Lambda(s)}{Z_\Lambda(\beta)}
 =\frac1\Lambda\log\norm{V_\Lambda(w)}^2 .
 \label{eq:thermal-potential}
\end{equation}
Write \(\phi(s)=\lim_{\Lambda\to\infty}\phi_\Lambda(s)\) when the limit
exists. At finite \(\Lambda\), differentiating \(\phi_\Lambda\) gives
\begin{equation}
 e_\Lambda(x)=-\phi_\Lambda'(s)=\frac{\langle H\rangle_s}{\Lambda},
 \qquad
 g_{w\bar w}=\Lambda\phi_\Lambda''(s)=\Var_s(H).
 \label{eq:thermal-derivatives}
\end{equation}
Since \(\dd e_\Lambda/\dd x=-2\phi_\Lambda''(s)<0\), we can use
\((e_\Lambda,t)\) as coordinates on the preparation plane.

To quantize this plane, associate to each point the complex
line \(L_w=\mathbb C V_\Lambda(w)\). A prequantum state is a
section \(\Phi(w)\in L_w\). In the unit frame \(\ket{\psi_w}\)
the connection \(\nabla=P_w\dd\) acts on its coefficient as
\(\nabla_X=X-\ii\mathcal A(X)\) along a vector field \(X\).
The usual curvature and holonomy formulas \cite{Wernli} are
\begin{equation}
 \nabla^2=-\frac{\ii}{\hbar_{\rm eff}}\omega,\qquad
 \operatorname{Hol}_{\partial U}(\nabla)
 =\exp\!\left(\frac{\ii}{\hbar_{\rm eff}}\int_U\omega\right).
 \label{eq:prequantum-hol}
\end{equation}
In our coordinates \eqref{eq:berry-energy} gives
\begin{equation}
 \nabla^2=-\ii\,\dd\mathcal A=-\ii\Lambda\omega_\Lambda,\qquad
 \omega_\Lambda=\dd e_\Lambda\wedge\dd t
 =-2\phi_\Lambda''(s)\,\dd x\wedge\dd t .
 \label{eq:prequantum}
\end{equation}
Thus \(\hbar_{\rm eff}=1/\Lambda\). We measure area in units
of one phase-space cell:
\begin{equation}
 \dd A_\Lambda=\frac{|\omega_\Lambda|}{2\pi}
 =\phi_\Lambda''(s)\frac{\dd x\,\dd t}{\pi},\qquad
 \text{one cell:}\quad \Lambda\int_{\rm cell}\dd A_\Lambda=1 .
 \label{eq:metric}
\end{equation}

A polarization specifies the directions \(\mathcal P\) along
which the section is transported in parallel:
\(\nabla_X\Phi=0\) for \(X\in\mathcal P\). In two dimensions
\(\mathcal P\) is a field of real or complex tangent lines.
For a number state we seek closed curves with this property.
In action--angle coordinates with
\(\omega_\Lambda=\dd j\wedge\dd\vartheta\), choose the gauge
\(\mathcal A=\Lambda j\,\dd\vartheta\). Along a curve of fixed \(j\),
\[
 (\partial_\vartheta-\ii\Lambda j)\Phi=0
 \quad\Longrightarrow\quad
 \Phi(j,\vartheta)=\ee^{\ii\Lambda j\vartheta}\Phi(j,0).
\]
A nonzero section is single-valued after a full turn only if
\(\Lambda j\in\mathbb Z\). This fixes the enclosed area, but
which closed curves represent the Krylov basis?

The ordering of the Krylov sites is already encoded in the
holomorphic amplitudes. For \(\ket\chi\) in the cyclic subspace,
write
\begin{equation}
 F_\chi(w)=\langle\chi|V_\Lambda(w)\rangle,\qquad
 P_w\ket\chi=\frac{V_\Lambda(w)}{\norm{V_\Lambda(w)}^2}
             \overline{F_\chi(w)} .
 \label{eq:polar}
\end{equation}
In the frame dual to \(V_\Lambda\), the bra \(\bra\chi\)
has holomorphic coefficient \(F_\chi\); equivalently the ket
obeys \(\nabla_{\partial_w}(P_w\ket\chi)=0\). This is the
holomorphic polarization. Its relevance to the chain follows
by differentiating at the reference state. Each power of \(H\)
advances at most one site, so
\[
 F_\chi^{(k)}(0)=(-1)^k\bra\chi H^k\ket{K_0},\qquad
 \bra{K_n}H^k\ket{K_0}=
 \begin{cases}
  0,&k<n,\\
  b_1\cdots b_n,&k=n .
 \end{cases}
\]
Thus the site index is exactly the order of vanishing:
\begin{equation}
 F_{K_n}(w)=\frac{(-w)^n}{n!}\,b_1\cdots b_n+O(w^{n+1}).
 \label{eq:zero}
\end{equation}
Let \(\Pi_r\) project onto states for which \(F_\chi\) vanishes
to order at least \(r\) at the origin. Then
\begin{equation}
 \operatorname{ran}\Pi_r
 =\overline{\operatorname{span}}\{\ket{K_n}:n\ge r\},
 \qquad N\equiv N_\beta=\sum_{r\ge1}\Pi_r .
 \label{eq:zeros}
\end{equation}
The same zeros that bound propagation in \cite{LiSpectral}
thus recover \(N\) from the nested subspaces of holomorphic
amplitudes \cite{RossHC,HW,Finski}. In particular,
\begin{equation}
 \mathcal K_\Lambda(w)=\bra{\psi_w}N\ket{\psi_w}
 =\sum_n n\,\frac{|F_{K_n}(w)|^2}{\norm{V_\Lambda(w)}^2},
 \qquad K_\beta(t)=\mathcal K_\Lambda(\ii t).
 \label{eq:packet}
\end{equation}

\subsection{Krylov rotations and harmonic disks}\label{sec:numberflow}\label{sec:realpol}

We seek a real polarization whose closed curves represent
states of definite Krylov number. The chain imposes a useful
constraint on any such construction. On finite Krylov sums,
a rotation \(R_\varphi=\ee^{-\ii\varphi N}\) can change the
mean energy only through the first harmonic of \(\varphi\).
Indeed, write
\[
 H=a(N)+H_++H_-,\qquad
 a(n)=a_n,\qquad H_+\ket{K_n}=b_{n+1}\ket{K_{n+1}},\qquad
 H_-=H_+^\dagger .
\]
Since \([N,H_\pm]=\pm H_\pm\), the rotated Hamiltonian
\(H_\varphi=R_\varphi^\dagger H R_\varphi\) is
\(a(N)+\ee^{\ii\varphi}H_++\ee^{-\ii\varphi}H_-\).
Equivalently, on the Krylov span \cite{Chak},
\begin{equation}
 [N,[N,[N,H]]]=[N,H]
 \quad\Longleftrightarrow\quad
 \frac{\dd^3 H_\varphi}{\dd\varphi^3}
  +\frac{\dd H_\varphi}{\dd\varphi}=0 .
 \label{eq:triple}
\end{equation}
Suppose \(N/\Lambda\) quantizes an action \(j\) with conjugate
angle \(\vartheta\). Write \(X_g\) for the Hamiltonian vector
field defined by \(\iota_{X_g}\omega=-\dd g\) and
\(\{f,g\}=X_g f\). The flow of \(j\) would translate
\(\vartheta\), so
\[
 [N,\cdot]/\ii \;\longleftrightarrow\; \{j,\cdot\}=-\partial_\vartheta,
 \qquad
 H_\varphi/\Lambda \;\longleftrightarrow\; e(j,\vartheta+\varphi).
\]
With \(\vartheta=0\) at maximum energy, \eqref{eq:triple} gives
\begin{equation}
 \begin{gathered}
 \partial_\vartheta^3e+\partial_\vartheta e=0
 \quad\Longrightarrow\quad
 \partial_\vartheta^2e+e=A(j),\\
 e(j,\vartheta)=A(j)+2B(j)\cos\vartheta,\qquad B(j)\ge0 .
 \end{gathered}
 \label{eq:first-harmonic}
\end{equation}
The commutator fixes the angular dependence but leaves both
turning energies \(A\pm2B\) undetermined. We now use the phases
of the thermal packets to select the orbit.

First consider the phase accumulated in one circuit.
Let \(U\) be a simply connected neighborhood of \(w=0\) with
analytic Jordan boundary and closure inside the thermal strip.
For a counterclockwise circuit in \(w\), \eqref{eq:prequantum}
gives
\begin{equation}
 q=\int_U\dd A_\Lambda,\qquad
 \operatorname{Hol}_{\partial U}(\nabla)
 =\exp\!\left(\ii\oint_{\partial U}\mathcal A\right)
 =\ee^{-2\pi\ii\Lambda q}.
 \label{eq:BS}
\end{equation}
The Bohr--Sommerfeld condition \(\Lambda q=n\in\mathbb Z\)
(without a half-form correction) makes the parallel section
single-valued. It does not guarantee that site \(n\) exists
in the thermal Hilbert space (section~\ref{sec:regular}).
To distinguish curves of the same area, we need a local
condition on the phase. The harmonic oscillator illustrates
the distinction. For a Gaussian seed measure of variance
\(\sigma^2\), \(b_n=\sigma\sqrt n\) and the normalized packet
is, up to a phase,
\begin{equation}\label{eq:coherent}
 \ket{\alpha}_{\rm osc}=\ee^{-|\alpha|^2/2}
 \sum_{n\ge0}\frac{\alpha^n}{\sqrt{n!}}\ket{K_n},
 \qquad \alpha=-\sigma w .
\end{equation}
On any circle \(\alpha=\rho\ee^{\ii\theta}\), the Fourier
weight \(\ee^{-\ii n\theta}\) selects \(\ket{K_n}\). Only on
the circle \(\rho^2=n\) does it cancel the Berry phase locally:
\[
 \langle\alpha|\partial_\theta\alpha\rangle-\ii n
 =\ii(\rho^2-n).
\]
The distinction matters when summing thermal packets around
a macroscopic orbit. Neighboring packets overlap over angles of
order \(\Lambda^{-1/2}\) (section~\ref{sec:regular}). A residual
phase rate of order \(\Lambda\) would produce many oscillations
even on this short arc. We therefore seek a contour on which
the Fourier weight cancels the phase rate point by point.

There is an apparent freedom here. On any curve with
\(\Lambda q=n\) we could simply rephase the boundary packets
to make the section parallel. But an arbitrary rephasing mixes
Fourier modes. To see why this matters, let \(f:\D\to U\) be
the conformal map with \(f(0)=0\), \(f'(0)>0\), and write
\(w_\theta=f(\ee^{\ii\theta})\), \(W=V_\Lambda\circ f\).
The Fourier integral now extracts a Taylor coefficient.
By \eqref{eq:zero}, sites above \(n\) are absent:
\[
 \av{\ee^{-\ii n\theta}W(\ee^{\ii\theta})}
 =\frac{W^{(n)}(0)}{n!}\in
 \operatorname{span}\{\ket{K_0},\ldots,\ket{K_n}\},
 \qquad \av{g}=\int_0^{2\pi}g(\theta)\,\frac{\dd\theta}{2\pi}.
\]
A rephasing with negative Fourier modes could bring higher sites
back into the integral. Instead we divide by a zero-free holomorphic
factor \(a\) that normalizes the packets on the circle:
\begin{equation}
 \widetilde W=W/a,\qquad |a(\ee^{\ii\theta})|=\norm{W(\ee^{\ii\theta})},
 \qquad a(0)>0 .
 \label{eq:gauge}
\end{equation}
The harmonic extension of the boundary values of \(\log\norm W\)
fixes \(\Re\log a\), and \(a(0)>0\) fixes the additive constant in
its harmonic conjugate. Parallel transport now constrains the
\emph{curve}:
\[
 \eta(\theta)=\ee^{-\ii n\theta}\widetilde W(\ee^{\ii\theta}),
 \qquad
 \langle\eta|\partial_\theta\eta\rangle=0
 \quad\Longleftrightarrow\quad
 -\ii\langle\widetilde W|\partial_\theta\widetilde W\rangle=n .
\]

The phase rate at each angle can be recovered from the Berry
curvature inside the loop. Let \(\Psi\) be a nonvanishing
holomorphic vector on a neighborhood of \(\overline{\D}\), and
put \(u=\log\norm{\Psi}\). If \(\norm{\Psi}=1\) on the circle,
\(\langle\Psi|\partial_\theta\Psi\rangle\) is purely imaginary
there. Using \(\partial_\theta\Psi=\ii r\partial_r\Psi\) and
\eqref{eq:ray-geometry}, we obtain
\[
 \rho_\Psi(\theta):=-\ii\langle\Psi|\partial_\theta\Psi\rangle
 =\left.\partial_r u\right|_{r=1},\qquad
 \Delta u=2g_\Psi,\qquad
 g_\Psi=\frac{\norm{(1-P_\Psi)\Psi'}^2}{\norm{\Psi}^2},
\]
where \(P_\Psi\) projects onto the ray of \(\Psi\). For \(h\)
harmonic on \(U\) and smooth
up to its boundary, set \(\widetilde h=h\circ f\). Green's
identity, with \(u=0\) on the circle and \(\Delta\widetilde h=0\)
in the disk, gives
\begin{equation}\label{eq:flux}
 \begin{aligned}
 \av{h(w_\theta)\rho_\Psi(\theta)}
 &=\frac1{2\pi}\int_0^{2\pi}
   [\widetilde h\,\partial_r u-u\,\partial_r\widetilde h]_{r=1}
   \,\dd\theta\\
 &=\frac1{2\pi}\int_\D
   (\widetilde h\,\Delta u-u\,\Delta\widetilde h)\,\dd^2z
 =\int_\D\widetilde h\,g_\Psi\,\difarea .
 \end{aligned}
\end{equation}

For the thermal packets, division by \(a\) leaves the ray unchanged.
By \eqref{eq:metric},
\[
 g_{\widetilde W}=g_W=\Lambda\phi_\Lambda''(\beta+2\Re f)|f'|^2,
 \qquad
 \av{h(w_\theta)\rho_{\widetilde W}(\theta)}
 =\Lambda\int_U h\,\dd A_\Lambda .
\]
A constant phase rate \(\Lambda q\) makes the average on the left
equal to \(\Lambda q\,\widetilde h(0)=\Lambda q\,h(0)\).
Conversely, take \(\widetilde h(z)=z^k\) or its real and imaginary
parts. If \(\int_U h\,\dd A_\Lambda=q\,h(0)\), then
\(\av{\ee^{\ii k\theta}\rho_{\widetilde W}}=\Lambda q\,\delta_{k0}\)
for every \(k\ge0\). The rate is real, so this fixes all its
Fourier modes:
\begin{equation}
 \boxed{\;
 -\ii\langle\widetilde W|\partial_\theta\widetilde W\rangle
 =\Lambda q
 \quad\Longleftrightarrow\quad
 \int_U h\,\dd A_\Lambda=q\,h(0)\quad\text{for all harmonic }h .
 \;}
 \label{eq:disk}
\end{equation}
A domain \(U_q\) satisfying \eqref{eq:disk} is a \emph{regular
harmonic disk}. The constant test \(h=1\) fixes the area;
the nonconstant tests fix the shape.

\subsection{Krylov orbits and real-time evolution}\label{sec:disks}

The TFD evolves along the imaginary axis \(w=\ii t\). To find
the action at time \(t\), we need to know when this line crosses
each orbit \(\Gamma_q=\partial U_q\). The two turning energies
left undetermined by \eqref{eq:first-harmonic} suffice to compute
these crossing times. We derive them from the equation of state
and its inverse \(X\), suppressing the subscript \(\Lambda\):
\[
 e(x)=-\phi'(\beta+2x),\qquad x=X(e),\qquad e_*=e(0).
\]
The same construction applies to an analytic limit with
\(\phi''>0\). Since \(\partial_{\bar w}e=-\phi''(\beta+2x)\),
the area integral in \eqref{eq:disk} reduces for holomorphic \(h\) to
\begin{equation}
 -\frac1{2\pi\ii}\oint_{\partial U}e\,h\,\dd w=q h(0).
 \label{eq:stokes}
\end{equation}
To isolate the Fourier modes of the boundary energy
\(Y(\theta)=e(\Re w_\theta)\), set \(w=f(z)\) and cancel
the Jacobian by choosing \(h(f(z))=z^k/f'(z)\). For \(k\ge0\),
\[
 \av{Y(\theta)\ee^{\ii(k+1)\theta}}=-\frac{q}{f'(0)}\delta_{k0}.
\]
Since \(Y\) is real, its Fourier series reduces to
\begin{equation}
 Y=A(q)-2B(q)\cos\theta,\qquad B(q)=q/f'(0).
 \label{eq:cos}
\end{equation}
Conversely, with \(B f'(0)=q\), only the mode \(-B/z\) in
\(Y=A-B(z+z^{-1})\) contributes to the residue of
\(Yh(f(z))f'(z)\). This recovers \eqref{eq:stokes} for arbitrary
holomorphic \(h\), hence the mean-value property.

Here \(A\) is the mean energy on the orbit and \(2B\) its
half-width. To fix them, use the constant and first cosine
modes of \(X(Y)=\Re f(\ee^{\ii\theta})\):
\begin{equation}
 \boxed{\begin{aligned}
 \av{X(Y)}&=\Re f(0)=0,\\
 -\av{Y X(Y)}&=2B\av{X(Y)\cos\theta}=B f'(0)=q .
 \end{aligned}}
 \label{eq:center}
\end{equation}
With \(s(e)=\beta+2X(e)\) these are the endpoint equations
of the continuum Lanczos construction \cite{BTZ1,WitteBessis}.
Here they determine the entire orbit, including the times at
which it crosses a given energy. Indeed, \(X(Y)\) is even in
\(\theta\), so its cosine coefficients and \(f_q(0)=0\) give
\begin{equation}
 f_q(z)=2\sum_{k\ge1}\av{X(Y)\cos(k\theta)}\,z^k .
 \label{eq:map}
\end{equation}
At each energy \(e=Y(\theta)\) between \(e_\pm=A\pm2B\), the
orbit passes through two points at times \(\pm T_q(e)\), with
\[
 T_q(e)=\Im f_q(\ee^{\ii\theta}),\qquad
 0<\theta<\pi,\qquad
 U_q=\{X(e)+\ii t:\ e_-<e<e_+,\ |t|<T_q(e)\}.
\]

Since \(X\) is strictly decreasing and \(X(e_*)=0\), the first
equation in \eqref{eq:center} has at most one root \(A\) for each
\(B\), and \(e_-<e_*<e_+\).
As \(B\) grows the endpoints move apart and the area increases.
Appendices~\ref{app:band} and~\ref{app:univalence} prove
these statements and the univalence of \(f_q\) \cite{HengSch}.

The angle \(\theta\) came from a conformal map. To see why it
also measures the area swept out by each arc, write that signed
area as \(J(q,\theta)\,\dd q\,\dd\theta/(2\pi)\). Differentiating
\eqref{eq:disk} at fixed \(h\) gives
\[
 \av{h(w_\theta)J}
 =\frac{\dd}{\dd q}\int_{U_q}h\,\dd A
 =h(0)=\av{h(w_\theta)} .
\]
The boundary tests include every Fourier mode, so \(J=1\)
pointwise. In particular the normal velocity is positive and
\[
 \dd A=\frac{\dd q\,\dd\theta}{2\pi}.
\]
The disks are therefore nested \cite{HedShim,RossHS}. Their
boundaries give the real polarization: through each swept point
other than the origin passes exactly one orbit. We define its
action by
\[
 j(w)=q\quad\text{for }w\in\Gamma_q,\qquad j(0)=0 .
\]
The conformal angle \(\theta\) starts at minimum energy and
runs counterclockwise in \(w\). The canonical angle \(\vartheta\)
in \eqref{eq:first-harmonic} starts at maximum energy and follows
the opposite orientation, that of \(\dd e\wedge\dd t\). Thus
\begin{align}
 \vartheta&=\pi-\theta,\qquad w(q,\vartheta)=f_q(-\ee^{-\ii\vartheta}),
 \nonumber\\
 \dd e\wedge\dd t&=\dd j\wedge\dd\vartheta,\qquad
 e=A(j)+2B(j)\cos\vartheta .
 \label{eq:canon}
\end{align}
Thus the angular dependence required by \eqref{eq:triple}
follows from the disk geometry alone, with \(A,B\) fixed by
\eqref{eq:center}.

Let \(j_\Lambda\) denote the finite-system action and \(j\)
its limit. For the regular disk \(U(t)\) through \(\ii t\),
write \(w=x+\ii t'\) and \(E_\Lambda=\Lambda e_\Lambda(x)\).
Integrating in the direction of increasing \(\vartheta\) gives
the action in quantum units:
\begin{equation}
 I_Z(t)=\Lambda j_\Lambda(\ii t)
 =\frac{1}{2\pi}\oint_{\partial U(t)}E_\Lambda\,\dd t'
 =\int_{U(t)}\Var_{\beta+2x}(H)\frac{\dd x\,\dd t'}{\pi}.
 \label{eq:IZ}
\end{equation}
The classical action in the same units is \(I_\beta=\Lambda j\).

The two conjugate pairs in \eqref{eq:canon} describe two
different motions. To compare their generators, use the
prequantum operator
\(\widehat h_{\rm pre}=h-\ii\Lambda^{-1}\nabla_{X_h}\).
For the energy, \(X_{e_\Lambda}=\partial_t\), and the connection
term cancels \(e_\Lambda\):
\begin{equation}
 \widehat{e_\Lambda}_{\rm pre}\langle\psi_w|\chi\rangle
 =-\frac{\ii}{\Lambda}\partial_t\langle\psi_w|\chi\rangle
 =\langle\psi_w|H/\Lambda|\chi\rangle .
 \label{eq:preH}
\end{equation}
For the action, \(X_{j_\Lambda}=\partial_\vartheta\). On
\(\Lambda q=n\) the parallel lift obeys
\[
 \nabla_{\partial_\vartheta}\eta=0
 \quad\Longrightarrow\quad
 \widehat{j_\Lambda}_{\rm pre}\eta=q\,\eta .
\]
This equation fixes a parallel section \emph{along} the orbit.
It does not yet give a vector in the original Hilbert space.
In section~\ref{sec:regular} we determine how to superpose
the packets along the curve to recover \(\ket{K_n}\).\footnote{For \(\Lambda q=n\ge1\) and at least \(2n+1\) occupied
energies, maximizing a joint measurement probability on \(2n+1\)
copies selects the same disk (appendix~\ref{app:rep-optimum}).}

Physical time evolution takes the TFD \emph{across} these orbits
at fixed energy \(e_*=e(0)\). We can compute the crossing times
without evaluating the map \eqref{eq:map}: in the canonical
coordinates \eqref{eq:canon}, Hamilton's equations are
\begin{equation}
 \dot j=2B(j)\sin\vartheta,\quad
 \dot\vartheta=A'(j)+2B'(j)\cos\vartheta .
 \label{eq:ham}
\end{equation}
Eliminating the angle at \(e=e_*\) gives
\[
 \dot j^{\,2}=4B(j)^2-[e_*-A(j)]^2
             =[e_*-e_-(j)][e_+(j)-e_*] .
\]
By nesting (appendix~\ref{app:nesting}), \(j\) increases with \(|t|\). Integrating from
\(j(0)=0\) gives the time at which the TFD reaches each action:
\begin{equation}
 \boxed{|t|=T_q(e_*)=\int_0^q
 \frac{\dd u}{\sqrt{[e_*-e_-(u)][e_+(u)-e_*]}} ,
 \qquad q=j(\ii t).}
 \label{eq:clock}
\end{equation}
With the finite-system equation of state this determines
\(I_Z(t)\) from \(Z_\Lambda\) alone. For example,
\(B^2\sim q\phi_\Lambda''(\beta)\) near the origin gives
\(I_Z(t)\sim\Var_\beta(H)t^2\), precisely the initial spread
since \(b_1^2=\Var_\beta(H)\) in \eqref{eq:chain}.

For the gamma law the agreement extends to all times, so we
can check the area prescription directly
(figure~\ref{fig:harmonic-disks}). Take
\(\dd\mu_\beta=\beta^\alpha E^{\alpha-1}
\ee^{-\beta E}\dd E/\Gamma(\alpha)\) on \(E>0\) and set
\(\zeta=w/(\beta+w)\). The Laguerre generating function gives
\[
 \langle K_n|V_\Lambda(w)\rangle
 =(-1)^n\sqrt{\frac{\Gamma(\alpha+n)}{\Gamma(\alpha)n!}}\,
 (1-\zeta)^\alpha\zeta^n,\qquad
 \Lambda\dd A_\Lambda=\frac{\alpha\,\dd^2\zeta}{\pi(1-|\zeta|^2)^2}.
\]
Number rotations preserve \(r=|\zeta|\); time evolution crosses
these circles. At \(w=\ii t\), summing the probabilities and
integrating the area give the same result:
\[
 K_\beta(t)=\frac{\alpha r^2}{1-r^2}
 =\Lambda\int_{|\zeta|<r}\dd A_\Lambda
 =I_Z(t)=\alpha\,\frac{t^2}{\beta^2}.
\]

\begin{figure}[tbp]
 \centering
 \includegraphics[width=\linewidth]{harmonic-disks.pdf}
 \caption{One harmonic disk in three coordinates for the gamma
 distribution with \(\alpha=\Lambda\).
 (a) The unit disk in \(z\). (b) Its image under
 \(w/\beta=rz/(1-rz)\). (c) The same disk in the energy--time plane,
 where \(\beta e=(1+2x/\beta)^{-1}\).
 The outer orbit has \(q=0.36\); dashed curves have
 \(q=0.045,\,0.155\). The dark blue dots mark equal increments
 of the conformal angle. The marked point \(z_0\) maps to
 \(w=\ii t_0\), \(t_0=0.6\beta\). The arrows in (b) and (c) trace
 physical evolution from the reference state to this point.}
 \label{fig:harmonic-disks}
\end{figure}

\subsection{The exact relation between action and complexity}\label{sec:balance}

On a gamma orbit the ray changes only by a number rotation.
What remains after undoing this rotation for a general spectrum?

Take a trial domain \(U\) as in section~\ref{sec:realpol}.
The inverse rotation on its boundary extends to the disk by
dividing the \(n\)th amplitude by \(z^n\):
\begin{align}
 W(z)&=V_\Lambda(f(z))=\sum_{n\ge0} W_n(z)\ket{K_n},\nonumber\\
 C(z)&=\sum_{n\ge0} C_n(z)\ket{K_n},\quad
 C_n(z)=\frac{W_n(z)}{z^n}.
 \label{eq:pair}
\end{align}
By \eqref{eq:zero} the quotients are regular at zero. For
\(r>1\) close to one,
\(\sup_{|z|\le r}|C_n|\le r^{-n}\sup_{|z|=r}\norm W\),
so \(C\) is holomorphic across the circle. Both vectors are
nonzero since \(W\ne0\), \(C_0(0)=1\), and
\begin{equation}
 W(z)=z^{N_\beta} C(z),\qquad
 W(\ee^{\ii\theta})=\ee^{\ii\theta N_\beta}C(\ee^{\ii\theta}).
 \label{eq:factor}
\end{equation}

The two vectors have the same boundary norm. The factor \(a\)
in \eqref{eq:gauge} therefore normalizes both on the circle.
Writing \(\widetilde C=C/a\) and differentiating
\(\widetilde W=\ee^{\ii\theta N_\beta}\widetilde C\) gives
\begin{equation}\label{eq:holonomy}
 \underbrace{-\ii\langle\widetilde W|\partial_\theta\widetilde W\rangle}
 _{\rho_{\widetilde W}(\theta)}
 =\underbrace{\langle\widetilde W|N_\beta|\widetilde W\rangle}
 _{\mathcal K_\Lambda(w_\theta)}
 +\underbrace{(-\ii\langle\widetilde C|\partial_\theta\widetilde C\rangle)}
 _{\rho_{\widetilde C}(\theta)} .
\end{equation}
In terms of \(u=\log(\norm W/\norm C)\), this is the boundary
value problem
\[
 \Delta u=2(g_W-g_C),\qquad
 u|_{\partial\D}=0,\qquad
 \partial_r u|_{\partial\D}=\mathcal K_\Lambda(w_\theta).
\]
Subtracting \eqref{eq:flux} for the two vectors gives, on any trial domain,
\begin{equation}
 \Lambda\int_U h\,\dd A_\Lambda
 =\av{h(w_\theta)\mathcal K_\Lambda(w_\theta)}
   +\int_\D(h\circ f)\,g_C\,\difarea .
 \label{eq:balance}
\end{equation}

To recover the spread at a single point rather than its
average around the orbit, we need the angular dependence of
the last term. The Poisson formula gives
\[
 (h\circ f)(z)=\av{h(w_\theta)\mathcal P_{\ee^{\ii\theta}}(z)},
 \qquad
 \mathcal P_{\ee^{\ii\theta}}(z)=
 \frac{1-|z|^2}{|\ee^{\ii\theta}-z|^2}.
\]
Since \(g_C\) is bounded and
\(\av{\mathcal P_{\ee^{\ii\theta}}(z)}=1\), we may integrate
first over \(z\). On a regular disk the left side of
\eqref{eq:balance} is \(\Lambda q\,\av{h(w_\theta)}\), so
\[
 \av{h(w_\theta)\left[
 \Lambda q-\mathcal K_\Lambda(w_\theta)
 -\int_\D\mathcal P_{\ee^{\ii\theta}}(z)\,g_C(z)\,\difarea
 \right]}=0 .
\]
The boundary tests include every Fourier mode. The integral
is continuous in \(\theta\), as is seen by rotating
\(z=\ee^{\ii\theta}\zeta\). Thus the bracket vanishes pointwise:
\begin{equation}\label{eq:loss}
 \begin{aligned}
 \mathcal K_\Lambda(w_\theta)&=\Lambda q-\mathcal D_\Lambda(w_\theta),\\
 \mathcal D_\Lambda(w_\theta)&=\rho_{\widetilde C}(\theta)
 =\int_\D\mathcal P_{\ee^{\ii\theta}}(z)\,g_C(z)\,\difarea\ge0 .
 \end{aligned}
\end{equation}
At the crossing \(w_\theta=\ii t\), we obtain the exact relation
\[
 \boxed{K_\beta(t)=I_Z(t)-\mathcal D_\Lambda(\ii t)\le I_Z(t).}
\]
Since the Poisson kernel is strictly positive, saturation at
one angle forces \(g_C\equiv0\). The ray of \(C\) is then constant
and the bound is saturated on the entire orbit. For the gamma orbit \(\zeta=r_0 z\) all \(C_n(z)\) are
proportional to \((1-r_0z)^\alpha\), explaining the equality in
figure~\ref{fig:harmonic-disks}. Appendix~\ref{app:losses} separates
the effects of changing site probabilities and additional zeros.

\section{Semiclassical quantization of Krylov orbits}\label{sec:quantization}

Consider a thermal packet at \(w\) on a regular orbit of action
\(J=\Lambda j_\Lambda(w)\). A measurement of \(N_\beta\) gives
site \(n\) with probability \(|\langle K_n|\psi_w\rangle|^2\).
By \eqref{eq:loss}, the entire deficit is bounded by the
contribution of sites below \(J\):
\begin{equation}\label{eq:deficit-tail}
 0\le\mathcal D_\Lambda(w)=J-\E_w n
 \le\E_w(J-n)_+
 =\sum_{n<J}(J-n)|\langle K_n|\psi_w\rangle|^2 .
\end{equation}
Here \(x_+=\max(x,0)\). If the number states are concentrated
on their respective orbits, a packet at \(J\) has little overlap
with states far inside that orbit. We first construct the states
and then use \eqref{eq:deficit-tail} to show that the spread
agrees with the action to leading order.

\subsection{Reconstruction of a Krylov number state}\label{sec:regular}\label{sec:localization}

On the orbit \(q=n/\Lambda\), the \(n\)th Fourier mode of the
holomorphic packet has no component above site \(n\)
by \eqref{eq:zero}. To isolate \(\ket{K_n}\) we must cancel
the components below it.

The construction requires control of overlaps both near and
far from the diagonal. Fix an interval of regular disks up to
scaled area \(Q_+\), and let \(V\) be a neighborhood of
\(\overline U_{Q_+}\). Assume that \(\phi_\Lambda\)
converges locally uniformly to \(\phi\) in a complex neighborhood
of the interval of \(s_w=\beta+2\Re w\) swept out by \(V\),
with the logarithm real and \(\phi''>0\) on that interval.
Nearby packets then have a width of order \(\Lambda^{-1/2}\):
by \eqref{eq:overlap},
\[
 \log|\langle\psi_w|\psi_{w+\delta w}\rangle|
 =-\tfrac12\Lambda\phi_\Lambda''(s_w)|\delta w|^2
   +O(\Lambda|\delta w|^3).
\]
Packets on distant arcs must not return to the same state.
We assume that for each fixed \(\epsilon>0\),
\begin{equation}
 \sup_{\substack{v,w\in V\\ |w-v|\ge\epsilon}}
 |\langle\psi_v|\psi_w\rangle|
 \le C_\epsilon\ee^{-c_\epsilon\Lambda},\qquad c_\epsilon>0.
 \label{eq:echo}
\end{equation}
The limiting free energy alone cannot rule out a return. Take
\(\Lambda\) copies of a system with a nondegenerate ground state
at zero and eight states at energy one. Retaining only total
energies in \(8\mathbb Z\) leaves \(\phi\), and hence every
classical orbit, unchanged. Yet at \(\beta=\log 8\)
the restricted TFD returns exactly at \(t=\pi/4\), while the
unrestricted state has mean Krylov number of order \(\Lambda\):
\[
 \frac{K_\beta^{\rm cut}(\pi/4)}{\Lambda}=0,\qquad
 \frac{K_\beta^{\rm full}(\pi/4)}{\Lambda}=\sin^2(\pi/8)
 \qquad\text{(appendix~\ref{app:return}).}
\]

The restriction can even remove the site associated with a
Bohr--Sommerfeld orbit. Set \(\Lambda=64k\).
The restricted spectrum has \(8k+1\) distinct energies, whereas
the regular disks extend past \(q=9/64\):
\[
 \frac{n_{\max}}{\Lambda}=\frac18
 <\frac9{64}<\sin^2(\pi/8).
\]
For all sufficiently large \(k\) the disk of action \(9k\)
therefore satisfies \eqref{eq:BS}, but there is no
\(\ket{K_{9k}}\). Appendix~\ref{app:return} checks that this
disk persists at finite \(\Lambda\).

Under \eqref{eq:echo}, only nearby packets contribute appreciably
to the overlaps. We can then fix the amplitude along each orbit
by requiring neighboring number states to be orthogonal. Let
\(f_{q,\Lambda}\) be the map \eqref{eq:map} for the finite-system
potential \(\phi_\Lambda\) (appendix~\ref{sm:stability}).
Set \(w_\theta=f_{q,\Lambda}(\ee^{\ii\theta})\) and
\(\widetilde\psi_q(\theta)=\widetilde W(\ee^{\ii\theta})\) in
the frame \eqref{eq:gauge}. For a smooth family of holomorphic
weights \(\chi_q\), consider the trial vectors
\[
 v_n=c_n\av{\ee^{-\ii n\theta}\chi_q(\ee^{\ii\theta})
                    \widetilde\psi_q(\theta)},\qquad
 q=\frac n\Lambda,\qquad
 c_n=\left(\frac{n!\,\ee^n}{n^n}\right)^{1/2}
       \sim(2\pi n)^{1/4}.
\]
Set \(v_0=\ket{K_0}\), \(c_0=1\). The weight \(\chi_q\) changes
the amplitude along the orbit while preserving the cutoff at
site \(n\) and the choice of frame \eqref{eq:gauge}.
The packet \(\eta=\ee^{-\ii n\theta}\widetilde\psi_q\) is
parallel along the orbit. Differentiating
\(\langle\eta|\eta'\rangle=0\) gives
\(\langle\eta|\eta''\rangle=-\norm{\eta'}^2=-\Lambda g_q\), where
\begin{equation}
 g_q(\theta)=\phi_\Lambda''(\beta+2\Re w_\theta)
                         |\partial_\theta w_\theta|^2.
\end{equation}
For fixed positive \(q\), the overlap is confined to an arc of
width \((\Lambda g_q)^{-1/2}\):
\[
 \log\langle\eta(\theta)|\eta(\theta+\delta)\rangle
 =-\tfrac12\Lambda g_q(\theta)\delta^2+O(\Lambda|\delta|^3).
\]

At fixed \(k\) the neighboring orbit differs in scaled action
by \(k/\Lambda\). Since
\(\langle\widetilde\psi_q|\partial_q\widetilde\psi_q\rangle=0\)
(appendix~\ref{app:phase-choice}), only the Fourier phase
\(\ee^{\ii k\theta}\) survives at equal angles. Integrating over
\(\delta\) gives
\[
 \begin{aligned}
 \langle v_{n+k}|v_n\rangle
 &=\av{\ee^{\ii k\theta}
  \frac{c_{n+k}c_n|\chi_q(\ee^{\ii\theta})|^2}
       {\sqrt{2\pi\Lambda g_q(\theta)}}}+o(1)\\
 &=\av{\ee^{\ii k\theta}
  \frac{|\chi_q(\ee^{\ii\theta})|^2}{\sqrt{g_q(\theta)/q}}}+o(1).
 \end{aligned}
\]
Orthonormality requires the zeroth Fourier coefficient to be
one and every other coefficient to vanish at leading order.
This fixes the angular weight. We take the zero-free holomorphic
function with \(\chi_q(0)>0\) and boundary modulus
\[
 |\chi_q(\ee^{\ii\theta})|=(g_q(\theta)/q)^{1/4}.
\]
Its phase varies by \(o(1)\) across the contributing arc.
The amplitude compensates for the local overlap width, leaving
equal probability in equal intervals of the canonical angle.

This calculation controls one diagonal of the Gram matrix
\(G_{mn}=\langle v_m|v_n\rangle\) at a time. To sum over the
\(O(\Lambda)\) lower sites, rotate both integration angles
together. This leaves the linear part of the overlap phase
unchanged. The remainder vanishes quadratically in the packet
separation, even after differentiation along the rotation
\eqref{sm:log}. Thus on a Gaussian arc each derivative costs
only \(O(1)\), while the Fourier weights supply a factor
\(\ii(m-n)\). Integrating by parts gives, for \(p>1\),
\[
 |G_{mn}|\le C_p(1+|m-n|)^{-p},\qquad
 \sup_n\sum_m|G_{mn}-\delta_{mn}|
 \le\sum_{|k|\le L}\sup_n|G_{n+k,n}-\delta_{k0}|+O(L^{1-p}).
\]
On the block \(0\le m,n\le\Lambda Q\), \(Q<Q_+\), the column
sums tend uniformly to zero as \(\Lambda\to\infty\) and then
\(L\to\infty\). Appendix~\ref{app:gram} treats the lowest sites,
where the short-arc estimate must be replaced by an expansion
at the origin. Since \(v_n\) has no component above
\(n\), its coefficients in the basis \((-1)^m\ket{K_m}\) form
the upper triangular factor \(R\) of \(G=R^\dagger R\).
The same summable bound gives \(\norm{R-1}_{\rm op}=o(1)\)
by \eqref{sm:weighted}. Thus
\begin{equation}
 \boxed{\displaystyle
 (-1)^n\ket{K_n}=
 c_n\av{\ee^{-\ii n\theta}\chi_q(\ee^{\ii\theta})
              \widetilde\psi_q(\theta)}+o(1).}
 \label{eq:loop}
\end{equation}
The error is uniform for \(n/\Lambda\) in compact intervals of
positive regular areas.

To bound the deficit in \eqref{eq:deficit-tail}, we need this
reconstruction for many sites at once. For \(J\le\Lambda Q\),
the overlap of the packet with \(v_n\) decays as a Gaussian
in \(\sqrt n-\sqrt J\). The weighted Gram estimate preserves
the resulting second-moment bound under orthogonalization
(appendix~\ref{app:inner-tail}):
\[
 \big[\E_w(J-n)_+\big]^2
 \le\sum_{n\le\Lambda Q}(n-J)^2|\langle K_n|\psi_w\rangle|^2
 =O(1+J).
\]
This controls the entire inner tail. Even if we have no
description of the outermost orbits, \eqref{eq:deficit-tail}
now gives a bound on the full chain:
\begin{equation}\label{eq:concentration}
 \E_w|n-J|=2\E_w(J-n)_+-\mathcal D_\Lambda(w)
 \le 2\E_w(J-n)_+=O(\sqrt{1+J}).
\end{equation}
Since \(J/\Lambda\to j(w)\), we obtain at each fixed regular point
\begin{equation}
 \E_w\left|\frac{n}{\Lambda}-j(w)\right|\longrightarrow0,
 \qquad
 \frac{\mathcal K_\Lambda(w)}{\Lambda}\longrightarrow j(w).
 \label{eq:convergence}
\end{equation}

We selected the orbits in section~\ref{sec:realpol} by cancelling
a local phase. We can now recover them without measuring any
phase, simply by tracing curves of constant complexity.
Let \(U\) be a simply connected neighborhood of the origin with
analytic Jordan boundary and impose the same hypotheses near
\(\overline U\). Then
\begin{equation}
 \boxed{\;
 \lim_{\Lambda\to\infty}\frac{\mathcal K_\Lambda(w)}{\Lambda}=c
  \quad(w\in\partial U)
 \quad\Longleftrightarrow\quad
  \int_U h\,\dd A=c\,h(0)\quad(\text{all harmonic }h).
 \;}
 \label{eq:iff}
\end{equation}
Taking \(h=1\) fixes \(c=\int_U\dd A\).

For a harmonic disk this follows from \eqref{eq:convergence}.
Conversely, expand the disks until one touches \(\partial U\).
Near contact the limiting complexity equals the action, so
constancy forces the two curves to coincide locally. The contact
set is then open and closed in the connected boundary
(appendix~\ref{app:boundary}).

\subsection{Energy and phase at fixed action}
\label{sec:angle}

Fix a thermal packet \(\ket{\psi_w}\) at \(w=w(q,\vartheta)\)
and a sequence of number states with \(n/\Lambda\to q>0\).
Assume the conditions of section~\ref{sec:regular} on a slightly
larger disk. Both preparations give the same limiting value \(q\)
for \(N_\beta/\Lambda\). An energy measurement distinguishes them:
\[
 \Var_{\psi_w}(H/\Lambda)=\frac{\phi_\Lambda''(s_w)}{\Lambda}\to0,
 \qquad
 \Var_{K_n}(H/\Lambda)=\frac{b_n^2+b_{n+1}^2}{\Lambda^2}
 \longrightarrow 2B(q)^2 .
\]
The amplitude \(2B(q)\) of the energy oscillation in
\eqref{eq:first-harmonic} thus has a direct quantum meaning.
To obtain it from the chain \cite{BTZ1}, we insert \(H/\Lambda\)
in the orbit integrals \emph{before} orthogonalization, since
norm convergence alone does not control an unbounded observable.
Differentiating \eqref{eq:overlap} gives
\[
 \frac{\langle\psi_v|H/\Lambda|\psi_w\rangle}
      {\langle\psi_v|\psi_w\rangle}
 =-\phi_\Lambda'(\beta+w+\bar v)
 \longrightarrow e(\Re w)
 \qquad(\Lambda\to\infty,\ v\to w).
\]
For distant packets \eqref{eq:echo} and Cauchy's estimate
suppress the matrix elements exponentially. The local pairs
have the same uniform angular weight as in \eqref{eq:loop}.
The signs in \eqref{eq:loop} turn the angular factor
\(\ee^{\ii k\theta}\) into \((-1)^k\ee^{\ii k\theta}
=\ee^{-\ii k\vartheta}\). The diagonal and adjacent matrix
elements therefore pick out
the constant and first harmonics of \(e=A+2B\cos\vartheta\)
(appendix~\ref{app:energy}):
\begin{equation}
 \boxed{\frac{a_n}{\Lambda}\longrightarrow A(q),\qquad
        \frac{b_n}{\Lambda}\longrightarrow B(q),\quad n/\Lambda\to q.}
 \label{eq:lanc}
\end{equation}
The full band of width \(4B(q)\) appears in the distribution of
\(H/\Lambda\) measured in \(\ket{K_n}\). For any fixed integer
\(r\ge0\), the \(r\)th moment involves only sites within distance
\(r\) of \(n\), all with the same limiting coefficients. Thus
\[
 \lim_{\substack{\Lambda\to\infty\\ n/\Lambda\to q}}
 \bra{K_n}(H/\Lambda)^r\ket{K_n}
 =\int_0^{2\pi}[A(q)+2B(q)\cos\vartheta]^r
                         \frac{\dd\vartheta}{2\pi}.
\]
These moments determine a unique law \(\nu_q\) since the band is
compact. For \(q>0\), changing variables from \(\vartheta\) to
\(e\) gives the arcsine distribution
\begin{equation}
 \dd\nu_q(e)=\frac{\mathbf 1_{e_-<e<e_+}\,\dd e}
 {\pi\sqrt{(e-e_-)(e_+-e)}} ,\qquad e_\pm=A(q)\pm2B(q).
 \label{eq:arcsine}
\end{equation}

Energy alone cannot distinguish the two points on an orbit
with the same energy and opposite times. We can resolve both
coordinates by measuring the overlap with thermal packets
(figure~\ref{fig:packet-orbit}). To test this distribution
against a smooth function \(h\), take \(q<Q<Q_+\) in the
regular range and define
\begin{equation}
 T_\Lambda(h)=\Lambda\int_{U_{Q_+,\Lambda}} h(w)\ket{\psi_w}\bra{\psi_w}\,\dd A_\Lambda .
 \label{eq:operator}
\end{equation}
Let \(P\) project onto \(n\le\Lambda Q\). On this subspace
\(S=P T_\Lambda(1)P=P+o(1)\) in operator norm. Conjugating
\(P T_\Lambda(h)P\) by \(S^{-1/2}\) on \(\operatorname{ran}P\)
normalizes the measurement exactly without changing the following
limits (appendix~\ref{app:angular}). The overlaps in \eqref{eq:loop} give
\begin{align}
 \langle\psi_w|T_\Lambda(h)|\psi_w\rangle
 &\longrightarrow h(w),\nonumber\\
 \bra{K_{n+k}}T_\Lambda(h)\ket{K_n}&\longrightarrow
 \int_0^{2\pi}h(w(q,\alpha))\,\ee^{-\ii k\alpha}
 \frac{\dd\alpha}{2\pi},\qquad k\ \text{fixed}.
 \label{eq:fourier}
\end{align}
Thus the number state is uniform in \(\vartheta\), not in
arclength. In figure~\ref{fig:packet-orbit}(b) this refers to
the probability integrated across the orbit with the measure
\(\Lambda\,\dd A_\Lambda\), not to the peak brightness.
The \(k\)th off-diagonal resolves the \(k\)th harmonic. For
\(\ket{+_\varphi}=(\ket{K_n}+\ee^{-\ii\varphi}\ket{K_{n+1}})/\sqrt2\),
\[
 \bra{+_\varphi}T_\Lambda(h)\ket{+_\varphi}\longrightarrow
 \int_0^{2\pi}h(w(q,\alpha))\,[1+\cos(\alpha-\varphi)]
                    \frac{\dd\alpha}{2\pi}.
\]
At \(\varphi=0\) the angular density doubles at maximum energy
and vanishes at minimum energy (figure~\ref{fig:packet-orbit}).
A phase change of \(\pi\) interchanges the two.

\begin{figure}[tbp]
 \centering
 \includegraphics[width=.98\linewidth]{packet-orbit.pdf}
 \caption{Thermal overlaps on the JT disk at \(\Lambda=256\)
 from the spectrum \eqref{eq:models}, with \(y=\beta e=(\beta/s)^2\).
 Blue shading shows \(Q_\chi(w)=|\langle\psi_w|\chi\rangle|^2\)
 relative to its maximum in each panel. The dashed curve is the
 classical orbit \(j=1/4\).
 (a) The packet \(\chi=\psi_{\ii t_0}\) at the upper crossing of
 \(y=1\), \(t_0/\beta\simeq0.3587\).
 (b) The number state \(\ket{K_{64}}\).
 (c) The superposition \((\ket{K_{64}}+\ket{K_{65}})/\sqrt2\).
 Before rescaling, \(Q_{+_0}/Q_{K_{64}}\) is \(1.77\times10^{-5}\)
 at the left turning point and \(1.986\) at the right
 (appendix~\ref{app:num-packet}).}
 \label{fig:packet-orbit}
\end{figure}

We can now identify the motion generated by \(N_\beta\).
Conjugating \(T_\Lambda(h)\) by \(R_\varphi=\ee^{-\ii\varphi N_\beta}\)
multiplies its \(k\)th diagonal by \(\ee^{\ii k\varphi}\).
In \eqref{eq:fourier} this is a translation of the angle.
The uniform estimate \eqref{sm:rot} sums the diagonals on the
regular block. Since \(R_\varphi\) preserves the site probabilities,
\eqref{eq:concentration} controls the omitted tail. For
\(w=w(q,\vartheta)\), \(0<q<Q<Q_+\), the rotated packet therefore
satisfies
\begin{equation}\label{eq:rotation}
 \boxed{\displaystyle
 \langle\psi_w|R_\varphi^\dagger T_\Lambda(h)R_\varphi|\psi_w\rangle
 \longrightarrow h\big(w(q,\vartheta+\varphi)\big).}
\end{equation}
Thus the center read out by the thermal probes moves along the
orbit at unit angular velocity. In operator form, on the same
block,
\begin{equation}\label{eq:comm}
 P\left(\frac{N_\beta}{\Lambda}-T_\Lambda(j)\right)P=o(1),\qquad
 P\left(\frac{[N_\beta,T_\Lambda(h)]}{\ii}
          +T_\Lambda(\partial_\vartheta h)\right)P=o(1).
\end{equation}

The first harmonic \(\ee^{\ii\vartheta}\) acts near the orbit
as the shift \(S_+\ket{K_n}=\ket{K_{n+1}}\) (zero on the last site of a finite chain).
For a thermal packet with amplitudes \(\psi_n(w)\),
\begin{equation}\label{eq:angle-readout}
 \langle S_+\rangle_w
 =\sum_n\overline{\psi_{n+1}(w)}\,\psi_n(w)
 \longrightarrow\ee^{\ii\vartheta},\qquad
 \norm{(S_+-\ee^{\ii\vartheta})\ket{\psi_w}}\longrightarrow0 ,
\end{equation}
so the relative phases determine the packet's angle
(appendix~\ref{sm:shift}).

For an energy measurement the rotation has a particularly
simple signature. We have
\(R_\varphi^\dagger S_+R_\varphi=\ee^{\ii\varphi}S_+\), and
on the occupied band of sites \eqref{eq:lanc} gives
\(H/\Lambda\simeq A(q)+B(q)(S_++S_+^\dagger)\).
Controlling the error off this band (appendix~\ref{app:rotated-energy})
gives the first harmonic of \eqref{eq:first-harmonic}:
\begin{equation}\label{eq:rotate-energy}
 \boxed{\frac H\Lambda
 \ \xrightarrow{\ \mathrm{prob.}\ }\ A(q)+2B(q)\cos(\vartheta+\varphi)
 \quad\text{in }R_\varphi\ket{\psi_w}.}
\end{equation}
This is concentration in probability; the regular block need
not control the mean of an unbounded energy after rotation.
A number state, by contrast, acquires only an overall phase.

\subsection{The action at a spectral edge}\label{sec:edges}

The TFD crosses each orbit at the same energy \(e_*\).
Nevertheless, the lower turning energy can reach the spectral
threshold in finite time. At that point the regular disks end.
The two measurements of section~\ref{sec:angle} then have
different status: we can still locate the evolving packet on
the chain under additional spectral assumptions, but the
reconstruction of a number state no longer applies.

Measure energies from the threshold and write
\([a,b]=[e_-,e_+]\), \(Y(\theta)=a+(b-a)\sin^2(\theta/2)\).
At first contact the action is still growing: by \eqref{eq:ham},
\[
 \dot j^{\,2}=e_*(b-e_*)>0
 \qquad(a=0).
\]

To determine whether contact occurs, suppose \(e=-\phi'(s)\)
falls from infinity to zero on one analytic branch,
\(0<s<\infty\), with \(\phi''>0\). At \(a=0\) the centering condition \eqref{eq:center}
for the inverse function \(s(e)\) reads
\[
 \beta=\frac1\pi\int_0^b\frac{s(x)}{\sqrt{x(b-x)}}\,\dd x .
\]
This equation has a finite solution precisely when the integral
converges at zero. The arcsine weight in \eqref{eq:arcsine}
thus makes the maximal time \(t_{\max}\) of regular disks
sensitive to the low-temperature equation of state.
Interchanging the energy and inverse-temperature integrals
gives the criterion (appendix~\ref{app:edge-contact})
\begin{equation}\label{eq:edge-cold}
 t_{\max}=\infty
 \quad\Longleftrightarrow\quad
 \int_\beta^\infty\sqrt{-\phi'(s)}\,\dd s=\infty .
\end{equation}
For \(e\propto s^{-D}\) the divergence is logarithmic in \(D=2\);
contact occurs at finite time for \(D>2\)
(figure~\ref{fig:edge-contact}).

Beyond contact no wider band with \(a\ge0\) satisfies
\(\av{s(Y)}=\beta\). To retain the area bound, we compare the
original spectrum with one for which regular disks exist at
all times. Let \(n_t\) be the Krylov number measured in the
evolving TFD. Its tail probability is a best approximation
error \cite[Eqs.~(2.5) and (2.7)]{LiSpectral}:
\[
 Q_R(t)=\pr(n_t\ge R)
 =\inf_{\deg P<R}\int|\ee^{-\ii tE}-P(E)|^2\,\dd\mu_\beta(E).
\]
Adding positive spectral weight can only increase the error
before normalization, even though it changes the Krylov basis.
We add a flat density of states on \(E>0\) with relative thermal
weight \(\eta_\Lambda=\ee^{-\Lambda^2}\). Then
\[
 \widetilde Z_\Lambda(s)=Z_\Lambda(s)
      +\eta_\Lambda Z_\Lambda(\beta)\frac{\beta}{s},\qquad
 K_\beta(t)=\sum_{R\ge1}Q_R(t)
 \le(1+\eta_\Lambda)\widetilde K_\beta(t).
\]
The added term leaves the limiting free energy unchanged at
each fixed \(s>0\). At fixed \(\Lambda\), however, it gives
\(-\widetilde\phi_\Lambda'(s)\ge c_\Lambda/s^2\) for
\(s\ge\beta\), with \(c_\Lambda>0\). By \eqref{eq:edge-cold}
the regularized disks reach every finite time.

At fixed \(q\) let \(Y_\Lambda(\theta)\) be the energy on the
regularized orbit. The inverse temperature
\(\widetilde s_\Lambda(Y_\Lambda)\) converges uniformly away from
the cold turning point \(\theta=0\) (appendix~\ref{app:edge-limit}).
Its angular mean is fixed at \(\beta\), so any missing weight
concentrates there:
\begin{equation}\label{eq:cold-atom}
 \widetilde s_\Lambda(Y_\Lambda)\frac{\dd\theta}{2\pi}
 \ \rightharpoonup\
 s(Y)\frac{\dd\theta}{2\pi}+\kappa\delta_0,\qquad
 \kappa=\beta-\av{s(Y)}\ge0 .
\end{equation}
Beyond contact \(a=0\), so \(Y\delta_0=0\). The second
equation in \eqref{eq:center} therefore survives unchanged:
\[
 Y=b\sin^2(\theta/2),\qquad
 2q=\av{Y[\beta-s(Y)]}.
\]
This fixes \(b\) while \(a\) stays at zero. In contrast, the
atom adds \(\tfrac{\kappa}{2}\sqrt{(b-e_*)/e_*}\) to the
crossing time in \eqref{eq:edge-height}. With this term the
clock \eqref{eq:clock} holds on both sides of contact
(appendix~\ref{app:edge-clock}):
\[
 \partial_q T_q(e_*)=\frac{1}{\sqrt{(e_*-a(q))(b(q)-e_*)}},
 \qquad T_{q(t)}(e_*)=|t|.
\]

\begin{figure}[tbp]
 \centering
 \includegraphics[width=.96\linewidth]{edge-contact.pdf}
 \caption{Contact with the spectral threshold for
 \(s(e)/\beta=(e_*/e)^{1/D}\).
 (a) The lower turning energy approaches zero asymptotically for
 \(D=2\) but reaches it at \(|t|/\beta=0.8083\) for \(D=3\) and
 \(0.4384\) for \(D=4\) (dots).
 (b) Beyond contact the lower endpoint stays at zero and the
 missing angular average \(\kappa\) grows.
 The curves follow from \eqref{eq:edge-system} and
 \eqref{eq:edge-height} (appendix~\ref{app:num-edge}).}
 \label{fig:edge-contact}
\end{figure}

Before contact \(q(t)=j(\ii t)\). On either side of contact
the regularized area converges to \(q(t)\) in scaled units.
Applying \eqref{eq:loss} to \(\widetilde K_\beta(t)\) therefore
gives, at fixed \(t\),
\begin{equation}\label{eq:edge-upper}
 \limsup_{\Lambda\to\infty}\frac{K_\beta(t)}{\Lambda}\le q(t).
\end{equation}
This bound uses only \(Z_\Lambda(s)\) for real \(s>0\) and allows first-order
transitions away from \(\beta\) (appendix~\ref{app:edge-inputs}).

For a matching lower bound, consider the original spectrum
and fix \(t>0\), \(0<u<q(t)\). The projection onto sites
\(n<\Lambda u\) measures how well polynomials of degree
below \(\Lambda u\) can follow the phase \(\ee^{-\ii\Lambda te}\). In terms of the thermal
law \(\mu_\Lambda\) of \(e=E/\Lambda\),
\[
 \sqrt{\pr(n_t<\Lambda u)}
 =\sup_{\substack{\deg P<\Lambda u\\\norm{P}_{L^2(\mu_\Lambda)}\le1}}
    \left|\int P(e)\,\ee^{-\ii\Lambda te}\,\dd\mu_\Lambda(e)\right|.
\]
Moving the contour below the real axis damps the oscillation.
How fast can the polynomial grow in the same direction?
Write \(V(e)=\beta e-\inf_{s>0}[\phi(s)+se]\), so that
\(V(e_*)=0\) and \(V'(e)=\beta-s(e)\). Assume the real-axis
bound \(\Lambda^{-1}\log|P|\le V/2+o(1)\) uniformly on the
band \([a(u),b(u)]\) for the polynomials above.

Let \(\mathcal H_u\) be harmonic off this band, with boundary
value \(V/2\) and growth \(u\log|z|+O(1)\) at infinity.
Since \(\deg P<\Lambda u\), the maximum principle gives
\(\Lambda^{-1}\log|P(z)|\le\mathcal H_u(z)+o(1)\) throughout
the exterior.

The same angular average that fixes the orbit determines this
harmonic extension. At action \(u\), put
\(a=a(u)\), \(b=b(u)\) and \(L(z)=\sqrt{(z-a)(z-b)}\sim z\).
We construct \(\mathcal H_u\) from its complex derivative
\[
 G_u(z):=2\partial_z\mathcal H_u(z)
 =\frac{L(z)}2\left[
 \av{\frac{V'(Y)}{z-Y}}-\frac{\kappa}{z-a}\right].
\]
The subtraction cancels the constant at infinity, leaving
\(G_u(z)\sim u/z\) by the area equation. For \(a<e<b\),
split \(V'(Y)=V'(e)+s(e)-s(Y)\). Since
\(\av{1/(z-Y)}=1/L(z)\), the first term gives \(V'(e)/2\).
On the lower side of the band \(L(e-\ii0)=-\ii\sqrt{(e-a)(b-e)}\);
the remaining terms reproduce the half-width \eqref{eq:edge-height},
including the atom at the cold end:
\begin{equation}\label{eq:edge-resolvent}
 \begin{aligned}
 G_u(e-\ii0)&=\tfrac12 V'(e)+\ii T_u(e),\\
 \left.\partial_v\mathcal H_u(e-\ii v)\right|_{v=0^+}
 &=\Im G_u(e-\ii0)=T_u(e).
 \end{aligned}
\end{equation}
Thus the half-width \(T_u(e)\) limits how rapidly a polynomial
can compensate for the damping. Appendix~\ref{app:edge-resolvent}
justifies the extension at the endpoints.

Assume also that near \(e_*\) the thermal law has an
analytic density with
\(\Lambda^{-1}\log|w_\Lambda(z)|\le-\Re V(z)+o(1)\)
(appendix~\ref{app:edge-inputs}). At \(z=e-\ii v\), \(v>0\),
\[
 \frac1\Lambda\log|P(z)\ee^{-\ii\Lambda tz}w_\Lambda(z)|
 \le -\tfrac12 V(e)-[t-T_u(e)]v+O(v^2)+o(1).
\]
Since \(T_u(e_*)<T_{q(t)}(e_*)=t\), a small contour shift suppresses
the integral near \(e_*\); the thermal weight suppresses the
rest. This gives \(\pr(n_t<\Lambda u)\le\ee^{-c_u\Lambda}\)
(appendix~\ref{app:edge-projection}). As in \eqref{eq:concentration},
the lower tail and the upper bound on the mean suffice:
\[
 \limsup_{\Lambda\to\infty}\E\abs{n_t/\Lambda-q(t)}
 \le\limsup_{\Lambda\to\infty}
 \left[\frac{K_\beta(t)}{\Lambda}-q(t)\right]+2[q(t)-u].
\]
Letting \(u\uparrow q(t)\) in this inequality and using
\eqref{eq:edge-upper} and time reversal gives
\begin{equation}\label{eq:edge-packet}
 \E\abs{\frac{n_t}{\Lambda}-q(t)}\longrightarrow0 .
\end{equation}
The additional spectral bounds hold for the isolated planar
models \(Z_\Lambda(s)=\exp(c\Lambda/s^{D-1})\), \(c>0\),
integer \(D\ge2\) (appendix~\ref{app:edge-power}).

The upper turning energy sets the late-time growth.
As \(q\to\infty\), \(a\to0\) and \(b\sim4q/\beta\)
(appendix~\ref{app:edge-band}), so
\[
 \partial_q T_q(e_*)\sim\frac12\sqrt{\frac{\beta}{e_*q}}
 \quad\Longrightarrow\quad
 q(t)\sim\frac{e_*t^2}{\beta}.
\]
For spectra satisfying \eqref{eq:edge-packet} this gives the
complexity with \(\Lambda\to\infty\) taken before \(|t|\to\infty\).
For gamma mixtures, appendix~\ref{app:joint-rate} derives the same
coefficient and both tail rates in the joint limit.

\begin{samepage}
Even after the orbit touches the threshold we can ask how
much of the action lies in an energy interval \(J\). Set
\(T_q(e)=0\) outside the band. For each fixed \(e>0\), the
time width starts at zero when the band first reaches \(e\).
Integrating \eqref{eq:edge-dt} from that point gives
\[
 T_q(e)=\int_{\{0<u<q:\,a(u)<e<b(u)\}}
 \frac{\dd u}{\sqrt{[e-a(u)][b(u)-e]}} .
\]
The integrand is \(\pi\) times the arcsine density
\eqref{eq:arcsine} on the band at \(u\). By positivity we can
integrate first over energy:
\begin{equation}\label{eq:layer-area}
 \frac1\pi\int_J T_q(e)\,\dd e=\int_0^q\nu_u(J)\,\dd u,
 \qquad \frac1\pi\int_0^\infty T_q(e)\,\dd e=q .
\end{equation}
Thus \(\nu_q(J)\) is the fraction of the next layer of action
in the interval \(J\). This geometric statement survives contact.
On regular orbits satisfying the assumptions of
section~\ref{sec:regular} it is also a measurement probability
in \(\ket{K_n}\). In a black hole geometry the interval below
\(e_*\) will select the part of the layer behind the horizon.
\end{samepage}

\section{The Krylov action in black hole geometries}\label{sec:gravity}

We now construct a semiclassical bulk dual of the Krylov
complexity of the finite-temperature TFD. On an isolated planar
black hole saddle, \(K_\beta(t)\sim M_\beta t^2/\beta\) at late
times \cite{BTZ1}. Can we isolate within this quadratic growth
a contribution that grows linearly at the Lloyd rate
\(2M_\beta/\pi\) \cite{ML,Lloyd}?

We find that the black hole horizon singles out precisely such
a contribution. When we map each layer of action in
\eqref{eq:layer-area} into the reference spacetime, the horizon
divides it at \(M=M_\beta\). For planar black holes the growth
rate of the interior action approaches the Lloyd value from
below, while the exterior supplies the leading quadratic term.

\subsection{Mass and boundary time}

For a two-sided black hole a Killing translation advances one
future-directed boundary time and retards the other
\cite{Maldacena,HJ}. The invariant time is their sum:
\[
 t=t_L+t_R,\qquad
 \ee^{-\ii(t_L H_L+t_R H_R)}\ket{\Omega_\beta}
 =\ee^{-\ii t H_R}\ket{\Omega_\beta}.
\]
The energy conjugate to \(t\) is the mass \(M\) at one boundary.

To sample other masses on the orbit we vary the Euclidean
preparation \(s=\beta+2x\) at fixed Krylov basis.
Suppose a single stable black hole branch dominates throughout.
Hold charges fixed or, at zero chemical potentials, maximize
the entropy \(S_{\rm BH}\) over the unfixed charges. To leading
exponential order,
\begin{equation}
 Z_\Lambda(s)\simeq\int\dd M\,\exp\{S_{\rm BH}(M)-sM\}.
 \label{eq:saddle}
\end{equation}
Write \(\beta_H=\partial_M S_{\rm BH}\) for the inverse Hawking
temperature. Assuming saddle dominance also for the first two
derivatives of the scaled log trace, the packet selects the saddle
mass \(M_s=O(\Lambda)\) with width \(O(\sqrt\Lambda)\):
\begin{equation}
 \beta_H(M_s)=s,\qquad \langle H\rangle_s\simeq M_s,\qquad
 \Var_s(H)\simeq-\partial_s M_s=-1/\beta_H'(M_s)>0 .
 \label{eq:saddleexpand}
\end{equation}
The heat capacity fixes the shape of a quantum cell but cancels
from its area. Indeed, \(2\dd x=\beta_H'(M)\dd M\) turns
\eqref{eq:metric} into the gravitational measure \cite{BLS0,HJ}:
\begin{equation}
 \dd s_{\rm FS}^2\simeq
 -\frac{\beta_H'(M)}4\,\dd M^2-\frac{\dd t^2}{\beta_H'(M)},
 \qquad \Lambda\,\dd A=\frac{|\dd M\wedge\dd t|}{2\pi}.
 \label{eq:bhmetric}
\end{equation}

The evolving TFD follows the line \(M=M_\beta\). To find
its Krylov complexity at time \(t\), we need the orbit through
\((M_\beta,t)\). On a regular disk, \eqref{eq:IZ} gives
\begin{equation}
 I_\beta(M_\beta,t)=\frac1{2\pi}\oint_{\Gamma(M_\beta,t)} M'\,\dd t'
 =\Lambda q,\qquad M'=\Lambda[A(q)+2B(q)\cos\vartheta].
 \label{eq:mass-orbit}
\end{equation}
Its turning masses are \(M_\pm=\Lambda e_\pm=\Lambda(A\pm2B)\).
To determine them from the equation of state, insert
\(2X(M'/\Lambda)=\beta_H(M')-\beta\) in \eqref{eq:center}
\cite{BTZ1}:
\begin{equation}
 \boxed{\begin{aligned}
 \beta&=\langle\beta_H(M')\rangle_\vartheta,\\
 I_\beta&=-\tfrac12\Cov_\vartheta(M',\beta_H(M')) .
 \end{aligned}}
 \label{eq:cov}
\end{equation}
Thus the temperature of the reference TFD stays fixed while
a number rotation varies the mass \eqref{eq:rotate-energy}.
It is the \emph{inverse} Hawking temperature that averages to
\(\beta\). Once \(M_-\) is pinned at the branch minimum \(M_0\),
the missing weight in \eqref{eq:cold-atom} modifies these relations:
\[
 \langle\beta_H(M')\rangle_\vartheta=\beta-\kappa,\qquad
 2I_\beta=\langle(M'-M_0)[\beta-\beta_H(M')]\rangle_\vartheta .
\]

Thermodynamics fixes the orbit. Under the analyticity and
overlap hypotheses of section~\ref{sec:regular}, its angular
mass distribution is the law \eqref{eq:arcsine} measured in
\(\ket{K_n}\), and \(K_\beta(t)=I_\beta(M_\beta,t)+o(\Lambda)\).
After contact, \eqref{eq:edge-packet} can still give this last
equality for the evolving TFD without reconstructing the number state.

\subsection{From phase space to black hole spacetime}\label{sec:spacetime}

The masses on an orbit label different black holes. How can we
represent them in the single spacetime of mass \(M_\beta\)?
Within a fixed family of solutions, let \(S(r)\) denote the area
of a transverse section in units of \(4G_N\) (the dilaton entropy
in JT), with the same transverse normalization throughout.
We assign to each mass a section whose area is independent of
which solution we take as reference. We also require the
reference mass to label its own horizon. Taking the solution
of mass \(M\) itself as reference then fixes the assigned
entropy to \(S_{\rm BH}(M)\).

In the geometry of mass \(M_\beta\), the equation
\(S(r)=S_{\rm BH}(M)\) has a unique solution since \(S'(r)>0\).
As \(\partial_M S_{\rm BH}=\beta_H>0\), the cold side of the
disk lies behind the reference horizon:
\begin{equation}\label{eq:entropy-cut}
 \Re w>0\quad\Longleftrightarrow\quad s>\beta
 \quad\Longleftrightarrow\quad M<M_\beta
 \quad\Longleftrightarrow\quad r<r_\beta .
\end{equation}

To place the section in time, choose \(t_L=0\) so that the
relative time \(\delta=\Im w\) is the right boundary time.
Follow the ingoing null ray emitted there at \(t_R=\delta\);
its advanced time is \(v=\delta\).
For \(t>0\), the disk through \(\ii t\) has action
\(I=I_\beta(M_\beta,t)=\Lambda q\). Its image is given by
\begin{equation}\label{eq:optical-map}
 \begin{gathered}
 S(r)=S_{\rm BH}(M),\qquad v=\delta,\\
 \mathcal R_q^{(2)}
 =\{(r,v):r_-<r<r_+,\ |v|<T_q(M(r)/\Lambda)\}.
 \end{gathered}
\end{equation}
Here \(M(r)\) is the mass of the solution with outer horizon at
\(r\), and \(r_\pm\) are the outer horizon radii at \(M_\pm\).
The chord at \(M=M_\beta\) maps to the segment
\(-t\le v\le t\) of the future horizon.
A different synchronization \(v=\delta+g(r)\) would shear
this region but preserve the integral below and its division at
the horizon (appendix~\ref{app:null-rays}).

Beyond contact with the lower mass threshold, we use the same
map on the continued mass--time region of half-width
\(T_q\) from \eqref{eq:edge-height}. This region is no longer
the image of a regular harmonic disk.
We use the metric mass convention throughout this section.
In formulas from section~\ref{sec:edges}, the energy above
threshold is \((M-M_0)/\Lambda\); we translate the argument
of \(T_q\) and the distribution \(\nu_q\) accordingly.
Integrating over \(v\) and using \(\dd M=T_H\,\dd S\) at fixed
charges gives
\begin{equation}\label{eq:surface-action}
 \begin{aligned}
 I&=\frac1\pi\int_{M_-}^{M_+}T_q(M/\Lambda)\,\dd M
 =\frac1{2\pi}\int_{\mathcal R_q^{(2)}} M'(r)\,\dd r\,\dd v\\
 &=\frac1{4\pi^2}\int_{\mathcal R_q^{(2)}}
       \kappa_H(M(r))\,S'(r)\,\dd r\,\dd v .
 \end{aligned}
\end{equation}
Here \(\kappa_H=2\pi T_H\) is the surface gravity of the
solution with horizon at \(r\). The family of black holes
therefore fixes the radial weight of the spacetime integral.

\begin{figure}[!t]
 \centering
 \includegraphics[width=.82\linewidth]{figures/btz-slices.pdf}
 \caption{Each column shows a harmonic disk of the isolated BTZ
 saddle in complex time, in ingoing coordinates and on the
 Penrose diagram. The dark chord \(-t\le\delta\le t\) maps to
 the right future horizon, separating the interior (orange)
 from the exterior (blue). In (g)--(i) the dashed diagonals
 mark the horizons and the wavy lines the singularities.
 Only this row shares a common scale. The action weights the
 shaded region by \eqref{eq:horizon-integral}, not by its
 area on the diagram (appendix~\ref{app:num-orbit}).}
 \label{fig:btz-slices}
\end{figure}

\begin{samepage}
Consider the neutral static AdS black holes with constant-curvature
horizons in \((D+1)\)-dimensional Einstein gravity. Write
\(R=r_h/L\), where \(L\) is the AdS radius. The unit transverse
section has curvature \(k=0,\pm1\) and volume \(\mathcal V\)
(regulated if necessary). In the metric mass convention
\cite{Birmingham},
\begin{equation}\label{eq:horizon-family}
 \begin{gathered}
 M=C_L R^{D-2}(R^2+k),\qquad
 T_H=\frac{D}{4\pi L}\left(R+\frac{k\lambda}{R}\right),\\
 C_L=\frac{(D-1)\mathcal V L^{D-2}}{16\pi G_N},\quad
 \lambda=\frac{D-2}{D}.
 \end{gathered}
\end{equation}
\end{samepage}
We use the outer horizon, \(R\ge\sqrt{\lambda}\) for \(k=-1\).
The radial measure in \eqref{eq:surface-action} now has a local
expression in the reference metric:
\[
 \frac{M'(r)}{\mathcal V r^{D-1}}
 =\frac{1}{16\pi G_N}\left(
 \underbrace{\frac{(D-1)(D-2)k}{r^2}}_{\mathcal R_\Sigma}
 +\underbrace{\frac{D(D-1)}{L^2}}_{-2\Lambda_{\rm cos}}\right).
\]
Here \(\mathcal R_\Sigma\) is the intrinsic Ricci scalar of
\(\Sigma_r\). Restoring these transverse sections over
\(\mathcal R_q^{(2)}\) gives the spacetime region \(\mathcal R_q\) and
\begin{equation}\label{eq:horizon-integral}
 \boxed{\displaystyle
 I_\beta(M_\beta,t)=\frac{1}{32\pi^2G_N}\int_{\mathcal R_q}
 (\mathcal R_\Sigma-2\Lambda_{\rm cos})\sqrt{-g}\,\dd^{D+1}x .}
\end{equation}
The integral gives the exact classical action and, under
\eqref{eq:convergence} or \eqref{eq:edge-packet}, the leading
complexity. Its time dependence comes entirely from the region,
bounded by the image of the orbit rather than the null sheets
of a Wheeler--DeWitt patch \cite{CA}.
For flat sections, including BTZ, the integral reduces to
\(I=-(D-1)I_{\rm EH,bulk}[\mathcal R_q]/(4\pi)\).
For spherical and hyperbolic sections in \(D>2\) the weight
varies with radius even though the spacetime Ricci scalar is
constant.

For the nonrotating Ba\~nados--Teitelboim--Zanelli (BTZ) black
hole, \(D=2\) and \(k=0\). In Kruskal coordinates the map
in figure~\ref{fig:btz-slices} reads
\[
 \rho=\frac{r}{r_\beta}=\sqrt{\frac{M}{M_\beta}}=\frac{\beta}{s},
 \qquad V=\ee^{2\pi v/\beta},\qquad UV=\frac{1-\rho}{1+\rho}.
\]
As the disk expands, it covers the right exterior and future
interior (\(V>0\)), approaching the bifurcation point only as
\(t\to\infty\). This limit concerns the isolated saddle;
in a compact CFT a competing saddle can intervene at finite
time (section~\ref{sec:hot}).

\subsection{The interior action and the Lloyd rate}\label{sec:interior}

Let \(I_{\rm in}\) denote the contribution from \(r<r_\beta\).
The cut \eqref{eq:entropy-cut} restricts the mass integral in
\eqref{eq:surface-action} to \(M<M_\beta\). Applying
\eqref{eq:layer-area} to this interval gives
\[
 I_{\rm in}=\frac1\pi\int_{M_-}^{M_\beta}T_q(M/\Lambda)\,\dd M
 =\Lambda\int_0^q\nu_u\big((-\infty,e_*)\big)\,\dd u,
 \qquad I=\Lambda q .
\]
Which boundary measurement gives the fraction behind the horizon?
Let \(P_< =\mathbf 1_{\{H/\Lambda<e_*\}}\), where
\(e_*=M_\beta/\Lambda\). On a regular disk of scaled area
\(q>0\) satisfying the hypotheses of section~\ref{sec:regular},
a single number state samples the outermost layer:
\begin{equation}\label{eq:in-probability}
 \boxed{\displaystyle
 \left.\frac{\dd I_{\rm in}}{\dd I}\right|_{I=\Lambda q}
 =\int_{e_-}^{e_*}\dd\nu_q(e)
 =\lim_{\substack{\Lambda\to\infty\\ n/\Lambda\to q}}
   \bra{K_n}P_<\ket{K_n}.}
\end{equation}

To sample the whole disk, choose a site uniformly among the
first \(R\). This is also the one-copy state obtained by the
postselection in appendix~\ref{app:rep-marginal}:
\begin{equation}\label{eq:filled-disk}
 \rho_R^{\rm out}=\frac1R\sum_{m=0}^{R-1}\ket{K_m}\bra{K_m},
 \qquad R/\Lambda\longrightarrow q .
\end{equation}
For \(0<x<1\), the site \(m=\lfloor Rx\rfloor\) satisfies
\(m/\Lambda\to qx\). Its limiting mass law \eqref{eq:arcsine}
has no atom at the cut. Bounded convergence therefore gives
\begin{equation}\label{eq:in-fraction}
 \begin{aligned}
 \Tr(\rho_R^{\rm out}P_<)
 &=\int_0^1\bra{K_{\lfloor Rx\rfloor}}P_<\ket{K_{\lfloor Rx\rfloor}}\,\dd x\\
 &\longrightarrow
 \frac1q\int_0^q\nu_u\big((-\infty,e_*)\big)\,\dd u
 =\frac{I_{\rm in}}{I}.
 \end{aligned}
\end{equation}
For any smooth probe \(h\), the diagonal estimate in
\eqref{sm:angular} is uniform over these sites. Averaging
\eqref{eq:fourier} and using \eqref{eq:canon} gives
\[
 \Tr\big(\rho_R^{\rm out}T_\Lambda(h)\big)
 \longrightarrow\frac1q\int_0^q\!\dd u\int_0^{2\pi}
 h(w(u,\vartheta))\frac{\dd\vartheta}{2\pi}
 =\frac1q\int_{U_q} h\,\dd A .
\]
The mixture thus fills the disk uniformly in symplectic area.
Table~\ref{tab:dictionary} contrasts this preparation with a
single number state and a localized packet.

\begin{table}[tbp]
 \centering
 \small
 \renewcommand{\arraystretch}{1.43}
 \begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
 \hline
 Krylov description & Action--angle variables & Black hole geometry\\
 \hline
 \(N_\beta/\Lambda\) & \(j\) & \(I_\beta/\Lambda\)\\
 \(H/\Lambda\) & \(A(j)+2B(j)\cos\vartheta\) & \(M/\Lambda\)\\[3pt]
 \(a_n/\Lambda,\ b_n/\Lambda\) & \(A(q),\ B(q)\) &
 \(\dfrac{M_++M_-}{2\Lambda},\ \dfrac{M_+-M_-}{4\Lambda}\)\\[3pt]
 \(\ee^{-\ii\varphi N_\beta}\) & \(\vartheta\mapsto\vartheta+\varphi\)
 & Motion at fixed action\\
 \hline
 Thermal packet \(\ket{\psi_w}\) & Point \((q,\vartheta)\)
 & \(r=r_h(M_s),\ v=\Im w\)\\
 Number state \(\ket{K_n}\) & \(\dd\vartheta/(2\pi)\) at \(j=q\)
 & Layer: \(\dd I_{\rm in}/\dd I\)\\
 Mixture \(\rho_R^{\rm out}\) & \(\dd A/q\) on \(U_q\)
 & Full region: \(I_{\rm in}/I\)\\
 \hline
 \end{tabular*}
 \caption{Semiclassical dictionary for a regular harmonic disk, with
 \(n/\Lambda\to q\) for a single site and \(R/\Lambda\to q\)
 for the mixture. The last two entries give the fractions of
 action behind the horizon measured by the same projector \(P_<\).}
 \label{tab:dictionary}
\end{table}

Beyond first contact with the spectral edge, the geometric
layer formula \eqref{eq:layer-area} still holds. We use it
to compute the growth rate without assuming either quantum
identification \eqref{eq:in-probability} or \eqref{eq:in-fraction}.

Write \(X=M_\beta-M_-\), \(Y=M_+-M_\beta\).
With \(M=M_-+(M_+-M_-)\sin^2\alpha\), the arcsine integral and
the crossing time \eqref{eq:edge-dt} give
\[
 \int_{M_-}^{M_\beta}
 \frac{\dd M}{\pi\sqrt{(M-M_-)(M_+-M)}}
 =\frac2\pi\int_0^{\arctan\sqrt{X/Y}}\dd\alpha,
 \qquad \frac{\dd t}{\dd I}=\frac1{\sqrt{XY}} .
\]
Thus on both sides of contact
\begin{equation}\label{eq:in-layer}
 \frac{\dd I_{\rm in}}{\dd I}=\frac2\pi\arctan\sqrt{X/Y},
 \qquad \frac{\dd I}{\dd t}=\sqrt{XY}.
\end{equation}
The band can grow without bound above \(M_\beta\), but its
width below is limited by the branch minimum \(M_0\).
With \(\Delta=M_\beta-M_0\), \eqref{eq:in-layer} gives
\begin{equation}\label{eq:lloyd-rate}
 \frac\pi2\frac{\dd I_{\rm in}}{\dd t}
 =\int_0^1\frac{XY}{Y+u^2 X}\,\dd u<X\le\Delta .
\end{equation}
Nesting makes both widths nondecreasing. As \(X\to\Delta\)
and \(Y\to\infty\), the interior rate rises to \(2\Delta/\pi\).
The limiting slope has the form of the Lloyd rate \(2E/\pi\)
\cite{ML,Lloyd}, with \(E\) measured from the branch minimum,
which need not be the ground energy. The bound is on the
interior contribution alone; the full spread can grow
quadratically.

What distinguishes the horizon from any other fixed radial cut?
Let \(I_{r_c}\) be the action inside \(r_c\), with
\(\widehat M=M(r_c)>M_0\) under \eqref{eq:optical-map}.
On the planar and hyperbolic branches that persist down to
zero temperature, \(M_-\to M_0\) and \(M_+\to\infty\).
Once \(M_-<\widehat M<M_+\), only the upper limit of the
arcsine integral changes. The crossing time still refers to
the reference mass \(M_\beta\), so \(\dot I=\sqrt{XY}\) and
\begin{equation}\label{eq:radial-cut-rate}
 \frac{\dd I_{r_c}}{\dd t}
 =\dot I\,\frac{2}{\pi}
    \arctan\sqrt{\frac{\widehat M-M_-}{M_+-\widehat M}}
 \ \xrightarrow{\,t\to\infty\,}\
 \frac{2}{\pi}\sqrt{(M_\beta-M_0)(\widehat M-M_0)} .
\end{equation}
Every such cut gives asymptotically linear growth. Only the
horizon, \(\widehat M=M_\beta\), gives the Lloyd rate
\(2\Delta/\pi\).

The limiting horizon slope depends only on \(\Delta\). The distance to the
line \(2\Delta t/\pi\), by contrast, retains information about
the entire equation of state \(M(T)\). For a planar or
hyperbolic branch that persists down to zero temperature,
we find at fixed \(\beta\) as \(t\to\infty\):
\begin{equation}\label{eq:offset}
 I_{\rm in}(t)=\frac{2\Delta t}{\pi}-\Delta_\infty
                   +\frac{\Delta\beta^2}{6\pi t}+o(t^{-1}).
\end{equation}
Appendix~\ref{app:offset-proof} derives \eqref{eq:offset} and
expresses the positive gap \(\Delta_\infty\) in terms of \(M(T)\).
Section~\ref{sec:curved} compares its values on the two branches.

\subsection{JT gravity and the isolated BTZ saddle}\label{sec:jt-btz}

The JT disk and the isolated BTZ saddle have different spectra
but the same equation of state \(M_s/M_\beta=(\beta/s)^2\).
In units of \(M_\beta\) and \(\beta\) their classical orbits
therefore coincide.

In pure Jackiw--Teitelboim (JT) gravity the two boundaries share
one mass. A Euclidean half disk of boundary length \(s/2\) prepares
the Hartle--Hawking packet. With Schwarzian coupling \(C_{\rm JT}\)
and topological entropy \(S_0\), its wave function in \(\dd M\)
and the disk density are \cite{HJ,SSS}
\begin{align}
 \langle M|\psi_w\rangle
 &=\sqrt{\rho_0(M)/Z_{\rm disk}(s)}\,\ee^{-(s/2+\ii t)M},\nonumber\\
 \rho_0(M)&\propto\ee^{S_0}\sinh(2\pi\sqrt{2C_{\rm JT}M}),\quad M>0 .
 \label{eq:HH}
\end{align}
Gluing the halves gives the exact trace and, at large
\(C_{\rm JT}/\beta\), the saddle mass:
\begin{equation}
 Z_{\rm disk}(s)\propto s^{-3/2}\exp(2\pi^2 C_{\rm JT}/s),
 \qquad M_s=\frac{2\pi^2 C_{\rm JT}}{s^2}.
 \label{eq:JT}
\end{equation}
Increasing \(S_0\) alone leaves all normalized overlaps unchanged.

For a two-dimensional CFT, let \(L\) now denote the circumference
of the spatial circle. With \(c_L=c_R=c\), the trace at zero angular potential sums
over spins. At fixed mass \(M\) above massless BTZ, the shifted
chiral weights satisfy \(h_L+h_R=LM/(2\pi)\). The Cardy entropy
is proportional to \(\sqrt{h_L}+\sqrt{h_R}\), so the dominant
black hole is nonrotating \cite{Cardy,BTZ,Brown,Strominger,HKS}:
\begin{equation}
 S_{\rm BH}(M)=\sqrt{\frac{2\pi cLM}{3}},\qquad
 M_s=\frac{\pi cL}{6s^2},\qquad \log Z_{\rm BTZ}(s)=\frac{\pi cL}{6s}.
 \label{eq:BTZ}
\end{equation}
We first take this saddle in isolation, even for \(s>L\) where
thermal AdS dominates the canonical trace.

With \(\Lambda=\beta M_\beta\) set by the reference state,
the two traces take the form
\begin{equation}
 Z_\Lambda(s)\propto s^{-\nu}\ee^{\Lambda\beta/s},
 \quad \nu_{\rm JT}=3/2,\quad \nu_{\rm BTZ}=0,\qquad
 \phi(s)=\beta/s-1 .
 \label{eq:models}
\end{equation}
For both traces the cold integral \eqref{eq:edge-cold} diverges
logarithmically, and the overlaps \eqref{eq:overlap} obey
\eqref{eq:echo} on every compact disk (appendix~\ref{app:isolated-trace}).
The common action thus gives the leading spread at every fixed time.

To compute when the TFD crosses each orbit, write
\(y=M/M_\beta\), \(y_\pm=\beta(A\pm2B)\) and \(\tau=|t|/\beta\).
Since \(\beta_H=\beta/\sqrt y\), \eqref{eq:cov} and
\eqref{eq:clock} give
\begin{align}
 \langle y^{-1/2}\rangle_\vartheta&=1,\qquad
 \langle y-\sqrt y\rangle_\vartheta=2q,\nonumber\\
 \tau&=\int_0^{j(\ii t)}
 \frac{\dd q}{\sqrt{(1-y_-)(y_+-1)}} .
 \label{eq:dimensionless}
\end{align}
The speed of the spread depends on the distances from \(y=1\)
to the two ends of the band. Expanding the angular averages at
small \(q\) gives \(y_\pm=1\pm\sqrt{8q}+O(q)\). At large \(q\)
the lower end tends to zero while \(y_+\sim4q\). Thus
\((1-y_-)(y_+-1)\) changes from \(8q\) to \(4q\) at leading
order, halving the quadratic coefficient:
\begin{equation}
 \lim_{\Lambda\to\infty}\frac{K_\beta(t)}{\Lambda}=j(\ii t)
 \sim\begin{cases}
 2\tau^2,&\tau\to0,\\
 \tau^2,&\tau\to\infty .
 \end{cases}
 \label{eq:result}
\end{equation}
The short-time law agrees with the disk calculation \cite{Basu}.
At late times on the isolated BTZ saddle, the spread grows
quadratically \cite{BTZ1,BTZ2} while the maximal bridge volume
grows linearly \cite{Stanford}. Appendix~\ref{app:isolated-trace} compares the two orders of
limits; appendix~\ref{app:isolated} gives the corrections to
\eqref{eq:result}.

Does the action contain more information than the bridge length?
For the basis generated by the TFD on the JT disk we know that
\cite[Eqs.~(3.27)--(3.28)]{LiSpectral}
\[
 K_\beta(t)\sim\frac{C_{\rm JT}}{2\beta}\langle\ell(t)^2\rangle_\beta
 \qquad (|t|\to\infty).
\]
On a single trajectory the renormalized length \(\ell\)
increases with \(|t|\). To separate the effects of length and
momentum, we compare two packets whose classical centers
have the same length, using a common Krylov basis.

To locate their centers, use the momentum \(p_\ell\) conjugate
to \(\ell\) and set \(k=\sqrt{2C_{\rm JT}M}\). The JT Hamiltonian
and its solution with a turning point at \(t=0\) are \cite{HJ,YangJT}
\begin{align}
 M&=\frac{p_\ell^2+4\ee^{-\ell}}{2C_{\rm JT}},&
 \dd p_\ell\wedge\dd\ell&=\dd M\wedge\dd t ,
 \label{eq:JTH}\\
 p_\ell&=k\tanh\frac{kt}{2C_{\rm JT}},&
 \ell&=2\log\left(\frac2k\cosh\frac{kt}{2C_{\rm JT}}\right).
 \label{eq:length}
\end{align}
Thus \(I_\beta=\oint p_\ell\,\dd\ell/(2\pi)\).
With reference length \(\ell_0=2\log(2\pi/\Lambda)\)
and \(P_\ell=\pi p_\ell/\Lambda\), the change of coordinates is
\begin{equation}
 y=P_\ell^2+\ee^{-(\ell-\ell_0)},\qquad
 \frac{t}{\beta}=\frac{\operatorname{artanh}(P_\ell/\sqrt y)}
 {\pi\sqrt y}.
 \label{eq:bridge}
\end{equation}

Near the reference bridge, both coordinates enter the action
already at quadratic order:
\[
 j=\frac{(\ell-\ell_0)^2}{8}+\frac{2P_\ell^2}{\pi^2}
 +O((|\ell-\ell_0|+|P_\ell|)^3).
\]
For a finite separation, prepare packet \(P\) at \(s=\beta/\sqrt2\).
It reaches the length of the reference packet \(O\) at
\(t/\beta=\operatorname{arsinh}(1)/(\pi\sqrt2)\simeq0.19838\).
The centers (appendix~\ref{app:bridge-chart}) lie on distinct
orbits in figure~\ref{fig:action}:
\[
 \begin{aligned}
 O:\quad (y,\ell,P_\ell)&=(1,\ell_0,0), & j(O)&=0,\\
 P:\quad (y,\ell,P_\ell)&=(2,\ell_0,1), & j(P)&\simeq0.20421.
 \end{aligned}
\]
In the Krylov basis of \(O\), direct projection gives
\(\mathcal K_\Lambda(P)/\Lambda=0.21241\) at \(\Lambda=16\)
and \(0.20472\) at \(\Lambda=256\). At equal length the
complexities differ by order \(\Lambda\).

\begin{figure}[tb]
 \centering
 \includegraphics[width=\textwidth]{action.pdf}
 \caption{The JT action in two coordinate systems. (a) Orbits at
 \(q=0.025,0.09,0.20421\) (dotted, dashed, solid) and physical
 evolution at fixed mass (arrow). (b) The reference packet \(O\)
 and the packet \(P\) have equal classical bridge length.
 At \(O\), \(n=0\) exactly; at \(P\), \(n/\Lambda\) concentrates near
 \(0.20421\). (c) Cumulative distribution of \(n/\Lambda\) at
 \(P\), computed from the JT disk spectrum in the basis of \(O\).
 The vertical line marks the scaled
 action calculated independently from thermodynamics
 (appendices~\ref{app:num-orbit} and~\ref{app:num-packet}).}
 \label{fig:action}
\end{figure}

We can reverse the measurement: prepare a number state and
measure its mass. Figure~\ref{fig:orbit-test}(a,b) compares
the turning masses and the arcsine law with the JT spectrum.
The transition to the next site also probes the angular
variation of the evolution phase, as shown in panel (c).

\begin{figure}[tb]
 \centering
 \includegraphics[width=\textwidth]{orbit-test.pdf}
 \caption{A Krylov number state in JT gravity. (a) The scaled
 Lanczos coefficients approach the center and one quarter of the
 full width of the classical mass band. (b) At \(n/\Lambda=1/4\)
 the cumulative distribution of \(y=\beta M/\Lambda\) approaches
 the arcsine law \(F_\nu\) (dashed). (c) The transition to the
 next site tests the first angular harmonic in Eq.~\eqref{eq:wave}.
 The solid curve is \(J_1\). Circles and squares in (a),(c) are
 direct calculations at \(\Lambda=16,256\), respectively.}
 \label{fig:orbit-test}
\end{figure}

The same curves tell us how the BTZ interior grows. At
\(q=1/4\) the dashed curve in figure~\ref{fig:orbit-test}(b)
gives \(F_\nu(1)\simeq0.343\). By \eqref{eq:in-probability},
\(34.3\%\) of the new layer of action lies inside the reference
horizon. This prediction uses the common scaled orbit of the
two isolated saddles.

\subsection{Compact CFTs and the thermal AdS transition}\label{sec:hot}

The isolated BTZ saddle ignores both thermal AdS and the
discreteness of the CFT spectrum. Even for a hot TFD with
\(\beta<L\), reconstructing a Krylov site requires colder
packets on the same orbit. We must check how long these packets
remain in the BTZ phase and whether the discrete spectrum
allows returns between them.

\begin{samepage}
Take compact, unitary, modular-invariant two-dimensional CFTs
with \(c_L=c_R=c\to\infty\) at fixed \(0<\beta<L\) and
\(\Lambda=\pi cL/(6\beta)\). For the full spin-summed trace
\(Z_c\), assume the low-temperature trace with the vacuum
factor removed stays bounded:
\begin{equation}
 1\le W_c(s):=\ee^{-\pi cs/(6L)}Z_c(s)=O(1)
 \qquad\text{at each fixed }s>L.
 \label{eq:cftassume}
\end{equation}
\end{samepage}
Bosonic symmetric products with a fixed compact seed, a unique
vacuum and a gap provide examples \cite{Keller,HKS}
(appendix~\ref{app:symmetric-products}).

The coldest point controls both tests. On the BTZ orbit,
\(\Re[\beta+2f_q(\ee^{\ii\theta})]=\sqrt{\beta/(A-2B\cos\theta)}\).
Expanding in powers of \(\cos\theta\) gives nonnegative Fourier
coefficients, so by \eqref{eq:map} the Taylor coefficients of
\(\beta+2f_q\) are nonnegative. Its modulus is therefore largest
at \(z=1\), the cold tip. For the overlap of any two packets
\(w,v\in\overline U_q\) this gives
\begin{equation}
 |\beta+w+\bar v|\le
 \max_{w'\in\overline U_q}|\beta+2w'|
 =\beta+2 f_q(1)=\frac{\beta}{\sqrt{y_-(q)}}=:s_{\max}(q).
 \label{eq:coldtip}
\end{equation}
For \(s_{\max}<L\), modular inversion gives both the BTZ
potential and exponential suppression of overlaps between
separated packets (appendix~\ref{app:hot-overlap}).

Let \(q_*\) solve \(s_{\max}(q_*)=L\) and let \(t_{\rm hot}>0\)
satisfy \(j(\ii t_{\rm hot})=q_*\) on the isolated branch.
At first contact only the tip reaches the phase boundary.
The evolving packet at \(\ii t_{\rm hot}\) stays away from the
tip, and its scaled number still concentrates at the BTZ action:
\[
 \lim_{c\to\infty}\E_{\ii t}\abs{n/\Lambda-j(\ii t)}=0
 \qquad (|t|\le t_{\rm hot}).
\]
The contribution of a shrinking cap around the tip to the upper
bound on the mean vanishes. A bound on the propagation speed
controls the lower tail up to contact (appendix~\ref{app:hot-contact}).
This extends the packet result to \(t_{\rm hot}\). The
number-state construction requires \(s_{\max}<L\), and
contact need not be the time at which the spread first deviates
from its BTZ value.

This interval grows only logarithmically in thermal units.
Taking \(c\to\infty\) first, we find
\begin{equation}
 \frac{t_{\rm hot}}{\beta}
 =\frac1\pi\log\frac{2L}{\beta}+o(1),
 \qquad L/\beta\to\infty .
 \label{eq:hot}
\end{equation}
Even at \(L/\beta=100\), contact occurs at
\(t_{\rm hot}/\beta\simeq1.64\), when \(j/\tau^2\simeq1.59\)
is still far from the isolated saddle's asymptotic value of one
(figure~\ref{fig:growth}).

\begin{figure}[t]
 \centering
 \includegraphics[width=0.73\linewidth]{growth.pdf}
 \caption{Scaled action \(j(\ii t)\) for the JT disk and the
 BTZ saddle, divided by \(\tau^2=(t/\beta)^2\). Each dot marks
 the first contact of the corresponding orbit with the thermal
 phase boundary of a CFT at the indicated \(L/\beta\).
 Beyond each dot the curve continues the isolated saddle.}
 \label{fig:growth}
\end{figure}

\subsection{Entanglement at fixed Krylov number}\label{sec:site-entropy}

One-sided evolution preserves the left--right entropy of the
TFD. Projecting onto a single Krylov site instead produces a
broad mass distribution. Does the new entropy measure the mean
horizon area or the area at the mean mass? This question requires
a tensor product, which the pure JT mass spectrum alone does
not supply.

For a TFD with a Gibbs trace, label individual states by \(i\),
counting degeneracies. The Schmidt probabilities of
\(\ket{K_n}=p_n(H_R)\ket{\Omega_\beta}\) give
\begin{equation}
 P_{ni}=p_n(E_i)^2\,\frac{\ee^{-\beta E_i}}{Z_\Lambda(\beta)},
 \qquad S_{\rm LR}(K_n)=-\sum_i P_{ni}\log P_{ni}.
 \label{eq:weights}
\end{equation}
Unlike the action, this entropy depends on the absolute
normalization of the trace: multiplying every degeneracy by
\(g\) adds \(\log g\) without moving any orbit. Assume that
\(p(s)=\lim_{\Lambda\to\infty}\Lambda^{-1}\log Z_\Lambda(s)\)
is finite on the branch. Define the thermal entropy density
\(\mathcal S(e)=\inf_s[se+p(s)]\).
Under the hypotheses of section~\ref{sec:regular} on a slightly
larger disk, as \(n/\Lambda\to q\),
\begin{equation}
 \frac{S_{\rm LR}(K_n)}{\Lambda}
 \longrightarrow\langle\mathcal S(A+2B\cos\vartheta)\rangle_\vartheta .
 \label{eq:entropy}
\end{equation}
The arcsine law fixes the mass distribution but does not
resolve individual Schmidt weights. For each microstate \(i\)
let \(g_i\) be its largest Gibbs probability over a compact
temperature interval containing the orbit. The reconstruction
bounds \(P_{ni}\) by \(C\sqrt{1+n}\,g_i\). Conversely a single
mixture of \(O(\sqrt\Lambda)\) Gibbs states assigns every \(i\)
probability at least \(c\,g_i/\sqrt\Lambda\).
These two bounds give
\[
 S_{\rm LR}(K_n)=-\sum_iP_{ni}\log g_i+O(\log\Lambda)
\]
by \eqref{sm:entropy-window}. Now \(-\Lambda^{-1}\log g_i\)
converges to \(\mathcal S(E_i/\Lambda)\) on the band, where
the arcsine law applies (appendix~\ref{sm:entropy}).

When a single Einstein saddle describes the band, the first law
and the area formula \cite{Bek,Hawk} give
\begin{equation}
 S_{\rm LR}(K_n)=
 \left\langle\frac{\mathrm{Area}_H(M)}{4G_N}\right\rangle_\vartheta
 +o(\Lambda).
 \label{eq:areaentropy}
\end{equation}
Strict concavity puts this below the entropy at the mean mass
by order \(\Lambda\) for fixed \(q>0\).

For the compact CFT of \eqref{eq:cftassume}, the trace includes
rotating states. To use the nonrotating horizon area after
projection, we must control both energy and momentum. On a
strictly hot orbit, \(s_{\max}(q)<L\), a
joint measurement of right energy and momentum gives
\[
 \left(\frac{H_R}{\Lambda},\frac{P_R}{\Lambda}\right)
 \ \xrightarrow{\ \rm law\ }\
 \big(A(q)+2B(q)\cos\vartheta,0\big),\qquad
 \vartheta\ \text{uniform on }[0,2\pi).
\]
The scaled momentum concentrates at zero even though the
mass has a finite relative width (appendix~\ref{sm:spin}).
Thus in an Einstein dual we average the nonrotating horizon
entropy \(\mathcal S(e)=2\sqrt{\beta e}\) per unit \(\Lambda\).
Equation~\eqref{eq:dimensionless} gives
\(2\langle\sqrt y\rangle_\vartheta=2\beta A(q)-4q\).
Since \(a_n=\bra{K_n}H_R\ket{K_n}\) satisfies
\(a_n/\Lambda\to A(q)\), one diagonal matrix element suffices:
\begin{equation}
 \boxed{S_{\rm LR}(K_n)=2\beta a_n-4n+o(\Lambda).}
 \label{eq:cardyentropy}
\end{equation}
At the same leading complexity \(j(\ii t)=q>0\), the number
state is \emph{more} entangled than the TFD. Indeed, the
harmonic mean of \(\sqrt y\) is one by \eqref{eq:dimensionless},
so its arithmetic mean lies strictly between one and its
root mean square:
\begin{equation}\label{eq:site-entropy-gap}
 \lim_{\Lambda\to\infty}\frac{S_{\rm LR}(\Omega_\beta(t))}{2\Lambda}
 =1<
 \lim_{\substack{\Lambda\to\infty\\ n/\Lambda\to q}}
 \frac{S_{\rm LR}(K_n)}{2\Lambda}
 =\langle\sqrt y\rangle_\vartheta
 <\sqrt{\beta A(q)} .
\end{equation}
The last term is the equilibrium entropy in the same units
at the mean mass of the number state, which exceeds \(M_\beta\).

\subsection{Horizon curvature and spectral thresholds}\label{sec:curved}

The compact CFT illustrates one way the black hole description
can fail: another saddle takes over at the cold end of the orbit.
A second possibility is that the black hole remains dominant down
to zero temperature but its mass reaches the spectral threshold
on an orbit of finite action. The two cases lead to different
predictions for the spread.

Return to the Einstein family \eqref{eq:horizon-family}, with
\(L\) the AdS radius and \(R_\beta=r_\beta/L\). We compare the
cold criterion \eqref{eq:edge-cold} and, when the branch persists,
the gap to the Lloyd line \eqref{eq:offset}.

For a planar horizon (\(k=0\)), \(M_s=M_\beta(\beta/s)^D\).
The early quadratic coefficient is the variance
\(-\partial_s M_s|_{s=\beta}=DM_\beta/\beta\) to leading order.
At late times the upper turning mass sets the coefficient
\(M_\beta/\beta\) (section~\ref{sec:edges}). For the isolated
planar spectrum \(Z_\Lambda(s)=\exp(c\Lambda/s^{D-1})\),
\(c>0\), we obtain \cite{BTZ1}
\begin{equation}\label{eq:planar-coefficients}
 \lim_{\Lambda\to\infty}\frac{K_\beta(t)}{\beta M_\beta}
 =\frac{q(t)}{\beta e_*}
 \sim\begin{cases}
 D\tau^2,&\tau\to0,\\
 \tau^2,&\tau\to\infty,
 \end{cases}
 \qquad \tau=|t|/\beta .
\end{equation}
The ratio of the two coefficients is the boundary spacetime
dimension \(D\). For \(D>2\) the lower turning mass reaches
zero at finite time and remains there
(figure~\ref{fig:edge-contact}; appendix~\ref{app:planar-contact}). The late-time equality uses the packet estimate
\eqref{eq:edge-packet} for this spectrum.

After contact the time width in \eqref{eq:optical-map} diverges
as \(M^{-1/2}\) near zero, but is integrable in mass
(appendix~\ref{app:extent}). How much of the interior rate
comes from small radii? Since \(M(r)/M_\beta=(r/r_\beta)^D\),
subtracting two cuts in \eqref{eq:radial-cut-rate} gives
\begin{equation}\label{eq:excised-rate}
 \lim_{t\to\infty}\frac{\dd}{\dd t}
 \big(I_{\rm in}-I_{\epsilon r_\beta}\big)
 =\frac{2M_\beta}{\pi}\big(1-\epsilon^{D/2}\big),
 \qquad 0<\epsilon<1 .
\end{equation}
Excising a fixed core changes the linear term, even though
the leading quadratic growth is unaffected. For the full
classical interior the distance to the line \(2M_\beta t/\pi\)
instead tends to a finite constant.
In units of \(S_\beta=S_{\rm BH}(M_\beta)\) the gap depends
only on \(D\) (appendix~\ref{app:offset-evaluation}):
\begin{equation}\label{eq:offset-planar}
 \frac{\Delta_\infty}{S_\beta}
 =\begin{cases}
 1/\pi^2,&D=2,\\
 \dfrac{1-2/D}{2\pi}\tan(\pi/D),&D>2 .
 \end{cases}
\end{equation}

For a hyperbolic horizon (\(k=-1\), \(D>2\)), the extremal mass
\(M_0\) is negative. Measuring energy from \(M_0\), we have
\(M-M_0\propto T_H^2\) near extremality (appendix~\ref{app:hyperbolic}).
The cold integral diverges logarithmically as in BTZ. If the
branch remains stable and dominant, regular orbits persist at
all finite times and the limiting slope is \(2(M_\beta-M_0)/\pi\).
A scalar instability can intervene \cite{BMM}; see
appendix~\ref{app:mod-ball} for the implications for modular
evolution in a CFT ball.
Near extremality the gap depends on the entropy \emph{above}
the extremal value:
\[
 \Delta_\infty\sim\frac{S_\beta-S_{\rm BH}(M_0)}{\pi^2}
 \qquad (\beta\to\infty).
\]

On the sphere (\(k=1\), \(D>2\)), start on the large black hole
branch with \(R_\beta>1\) and assume that thermal AdS is the only
competing phase. The lower turning mass reaches the Hawking--Page
transition \cite{HawkingPage} at \(R=1\), before the black hole
loses local stability. In our mass convention the equilibrium
mass jumps from \(M_c=2C_L\) to zero. The continuation prescribed
by \eqref{eq:edge-potential} assigns the transition inverse
temperature \(\beta_c=2\pi L/(D-1)\) to this entire mass gap.
Black hole solutions still exist at intermediate masses, but
they do not form a continuous family of dominant saddles at
\(\beta_c\). The continued band in the gap therefore has no
horizon interpretation of the kind used in
\eqref{eq:optical-map}.

At fixed TFD temperature, the lower turning mass of the continued
orbit enters the coexistence interval at \(t_{\rm HP}\)
(\(M_-=M_c\)) and reaches zero at \(t_2\).
At high temperature \(t_{\rm HP}/\beta\)
approaches the planar contact time in the same units
(appendix~\ref{app:sphere-first}). Near coexistence the two
times separate parametrically. Set \(u=|t|/\beta_c\),
\(u_{\rm HP}=t_{\rm HP}/\beta_c\), \(u_2=t_2/\beta_c\) and
\(\varepsilon=1-\beta/\beta_c\). Taking the thermodynamic limit
first and then approaching the transition from the hot side,
\(\varepsilon\downarrow0\), we find
\begin{equation}\label{eq:sphere-contacts}
 u_{\rm HP}\sim\frac{\varepsilon}{2},\qquad
 u_2\sim\left[\frac{9\varepsilon^2}{16\pi(D-1)^2}\right]^{1/3}.
\end{equation}
The free energy fixes the latent heat but not the spectral
weights between the two phases. Across this interval the
continued action \(I(t)=\Lambda q(t)\) therefore gives only an
upper bound \eqref{eq:edge-upper}. In units of the critical
black hole entropy \(S_c=\beta_c M_c\),
\begin{equation}\label{eq:sphere-times}
 \limsup_{\Lambda\to\infty}\frac{K_\beta(t)}{S_c}
 \le \frac{I(t)}{S_c}\asymp
 \begin{cases}
 u^3/\varepsilon,&u_{\rm HP}\ll u\ll u_2,\\
 u^{3/2},&u_2\ll u\ll 1 .
 \end{cases}
\end{equation}
The change of power occurs when \(M_-\) stops moving.
Appendix~\ref{app:contacts} gives the coefficients. A matching
lower bound would require additional spectral information
(appendix~\ref{app:edge-inputs}).

\section{Discussion}\label{sec:discussion}

A Krylov number measurement resolves an orbit but loses
the position of the packet along it. The evolving TFD remains
sharply peaked at the reference mass, whereas projection onto
one site gives the broad mass distribution \eqref{eq:arcsine}.
In the compact CFT, on an orbit
entirely in the hot phase (\(0<q<q_*\)), the distinction is
visible in entanglement. At equal leading complexity the
number state has a larger left--right entropy
than the TFD, yet a smaller one than a black hole at the
number state's mean mass \eqref{eq:site-entropy-gap}.

The mass distribution also gives a boundary meaning to the
horizon cut. Measuring whether \(M<M_\beta\) in one number
state probes a layer of the bulk region. Choosing the site
uniformly up to that layer probes the entire region
\eqref{eq:in-fraction}.

On the isolated planar branch, the horizon separates a
contribution that approaches the Lloyd rate from the exterior
contribution that accounts for the quadratic growth. In fact,
by \eqref{eq:offset} and \eqref{eq:planar-coefficients},
\[
 \dot I_{\rm in}\longrightarrow\frac{2M_\beta}{\pi},
 \qquad
 \frac{I_{\rm in}}{I}\sim\frac{2\beta}{\pi t}\longrightarrow0 .
\]
Can the boundary measurement still recover this diminishing
fraction after the orbit reaches the spectral edge? In \(D>2\)
we can still locate the evolving TFD on the chain by
\eqref{eq:edge-packet}, but the converse measurement probes
orbits that extend all the way to zero mass. For the total
interior fraction it would suffice to control the average of
the cut probabilities over the first \(R\) sites, even if
individual sites no longer obey the arcsine law.

The sphere poses a different problem. The lower turning
mass enters the Hawking--Page coexistence interval while the
reference state is still hot. Whether the spread reaches the
upper bound \eqref{eq:sphere-times} then depends on spectral
information absent from the leading free energy. In particular,
one must test for returns of the kind exhibited in
appendices~\ref{app:return} and~\ref{app:common-gaps}.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\appendix
\section{The thermal Hilbert space and the area deficit}\label{app:area}

\subsection{Completeness of the thermal Krylov basis}\label{app:cyclic}

In the spectral representation of \eqref{eq:thermal-norm}, applying
Gram--Schmidt to \(H^n\ket{\Omega_\beta}\) orthogonalizes the monomials
in \(L^2(\mu_\beta)\). To prove completeness, let \(\mathcal C\) be
their closed span. The exponential moments in \eqref{eq:thermal-norm}
give norm analyticity on the open strip, with
\(V_\Lambda^{(n)}(0)=(-H)^n\ket{\Omega_\beta}\). Hence
\[
 v\perp\mathcal C
 \quad\Longrightarrow\quad
 \langle v|V_\Lambda^{(n)}(0)\rangle=0\quad(n\ge0)
 \quad\Longrightarrow\quad \langle v|V_\Lambda(w)\rangle\equiv0 .
\]
Thus every packet belongs to \(\mathcal C\). Conversely, the
real-time orbit spans \(\mathcal C\) by finite differences at \(t=0\).
In \(L^2(\mu_\beta)\) a vector perpendicular to that orbit has
\(\int \bar v(E)\ee^{-\ii tE}\dd\mu_\beta(E)=0\) for all \(t\);
uniqueness of the Fourier transform gives \(v=0\).
Changing \(\beta\) within the strip translates the holomorphic
family up to normalization, so the cyclic space is unchanged.

\subsection{Rotation of the basis with temperature}\label{app:basis-response}

To vary the reference state rather than the packet in \eqref{eq:states},
differentiate \(\ket{K_n}=p_n(H)\ket{\Omega_\beta}\) at fixed \(H,\Lambda\)
\cite{Toda,Taka}:
\[
 2\partial_\beta\ket{K_n}
 =2(\partial_\beta p_n)(H)\ket{\Omega_\beta}
  -(H-\langle H\rangle_\beta)\ket{K_n}.
\]
Since \(\deg\partial_\beta p_n\le n\), only the second term reaches
site \(n+1\), with coefficient \(-b_{n+1}\). The real matrix
\(\bra{K_m}\partial_\beta\ket{K_n}\) is skew-symmetric by orthonormality. Hence
\[
 2\partial_\beta\ket{K_n}=b_n\ket{K_{n-1}}-b_{n+1}\ket{K_{n+1}}.
\]
To differentiate the unbounded \(N_{\beta'}\) on the fixed vector
\(\ket{K_n(\beta)}\), set \(z=(\beta-\beta')/2\) and keep \(p_n\) at
\(\beta\). Polynomial orthogonality gives, for \(m>n\),
\[
 Y(w)=p_n(H)\ee^{-wH}\ket{\Omega_{\beta'}},\qquad
 \langle K_m(\beta')|Y(w)\rangle=O(w^{m-n}).
\]
The exponential moments bound \(\|Y\|\) on a common circle \(|w|=R\)
for all nearby \(\beta'\), and \(Y(z)\) is a multiple of
\(\ket{K_n(\beta)}\) with norm tending to one. Dividing by \(w^{m-n}\)
and applying the maximum principle gives, for \(|z|<R/2\),
\[
 \sum_{m\ge n+2}m^2|\langle K_m(\beta')|K_n(\beta)\rangle|^2
 \le C_n\sum_{\ell\ge2}(n+\ell)^2(|z|/R)^{2\ell}=O_n(|z|^4).
\]
Only \(m\le n+1\) contribute to the derivative at \(\beta'=\beta\):
\[
 2(\partial_\beta N)\ket{K_n}
 =2(n-N)\partial_\beta\ket{K_n}
 =(H_++H_-)\ket{K_n}.
\]
Thus on the finite Krylov span the temperature and time responses
\(X_N,Y_N\) obey
\begin{align}
 X_N&=2\partial_\beta N=[N,[N,H]]=H_++H_-,\nonumber\\
 Y_N&=\ii[H,N]=-\ii(H_+-H_-),\nonumber\\
 [N,X_N]/\ii&=Y_N,\qquad [N,Y_N]/\ii=-X_N .
 \label{eq:doublet}
\end{align}

To isolate the same effect classically, hold the physical
packet fixed. In the coordinate \(u=x+\beta/2=s/2\), varying
\(\beta\) at fixed \((u,t)\) and \(\Lambda\) preserves the area
measure but moves the center to \((\beta/2,0)\). We suppress
the subscript \(\Lambda\).
In the original action coordinates the displaced boundary
\(j_{\beta+\dd\beta}=q\) lies at \(j_\beta=q-(\partial_\beta j)\dd\beta\)
to first order. Since \(\dd A=\dd j\,\dd\theta/(2\pi)\), differentiating
the mean-value identity at fixed \(q,h\) gives the first line below.
The second is the first cosine coefficient of
\(h(\beta/2+f_q(\ee^{\ii\theta}))\), with \(\vartheta=\pi-\theta\):
\[
 \begin{aligned}
 -2\av{h\,\partial_\beta j}&=q \partial_u h(\beta/2,0),\\
 -2\av{h\cos\vartheta}&= f'_q(0)\partial_u h(\beta/2,0).
 \end{aligned}
\]
Since \(q=B f'_q(0)\) and the harmonic tests span the boundary
Fourier modes, comparison gives the first response below.
Hamilton's equation \eqref{eq:ham} gives the second:
\begin{equation}
 2\partial_\beta j=2B\cos\vartheta,\qquad
 \partial_t j=2B\sin\vartheta .
 \label{eq:classical}
\end{equation}
Acting with \(\{j,\cdot\}=-\partial_\vartheta\) rotates these
two responses exactly as \([N,\cdot]/\ii\) rotates the pair in
\eqref{eq:doublet}.

\subsection{Relative entropy and excess zeros in the deficit}\label{app:losses}

Boundary probabilities alone do not determine the zeros of a
holomorphic amplitude. To separate their contributions to
\eqref{eq:loss}, take \(a=\ee^{\ii\theta_0}\),
\(f(a)=\ii t\). Set
\(p_n(z)=|C_n(z)|^2/\|C(z)\|^2\); on the circle these are the
site probabilities of the thermal packet. With
\(D_{\rm KL}(p\Vert q)=\sum_n p_n\log(p_n/q_n)\) and
\(\mathcal P_a(z)=(1-|z|^2)/|a-z|^2\), the two contributions are
\begin{equation}\label{eq:area-two-losses}
 \begin{aligned}
 \mathcal D_\Lambda(\ii t)&=\mathcal D_{\rm prob}+\mathcal D_{\rm zeros},\\
 \mathcal D_{\rm prob}
 &=\frac12\int_0^{2\pi}
  \frac{D_{\rm KL}\bigl(p(a)\Vert p(e^{\ii\varphi})\bigr)}
       {1-\cos(\varphi-\theta_0)}\frac{\dd\varphi}{2\pi},\\
 \mathcal D_{\rm zeros}
 &=\sum_{n:p_n(a)>0}p_n(a)
    \sum_{\substack{z_j\in\mathbb D\\C_n(z_j)=0}}\mathcal P_a(z_j).
 \end{aligned}
\end{equation}
Zeros count with multiplicity. A factor
\((z-z_j)/(1-\bar z_j z)\) has unit boundary modulus but contributes
\(\mathcal P_a(z_j)\) to the outward logarithmic derivative at \(a\).

The Poisson kernel is singular at \(a\). To apply Green's identity
site by site, set \(r_n=p_n(a)\) and cancel the linear term there:
\[
 d_n=p_n-r_n+r_n\log(r_n/p_n)\ge0,\qquad
 d_n(z)=O(|z-a|^2),\qquad \sum_n d_n=D_{\rm KL}(p(a)\Vert p(z)).
\]
If \(r_n=0\), then \(d_n=p_n\) still vanishes quadratically
or faster because \(C_n(a)=0\). Since
\(\log p_n=\log|C_n|^2-\log\|C\|^2\), the distributional
Laplacian separates the zeros from the smooth density \(g_C\):
\[
 \Delta d_n=\Delta p_n+4r_n g_C
       -4\pi r_n\sum_{C_n(z_j)=0}\delta_{z_j}.
\]
The quadratic vanishing of \(d_n\) makes the boundary term from
a small semicircle about \(a\) tend to zero. Using
\(\partial_r \mathcal P_a(e^{\ii\varphi})=-[1-\cos(\varphi-\theta_0)]^{-1}\)
away from \(a\), Green's identity gives
\[
 \int_{\mathbb D}\mathcal P_a\,\Delta d_n\,\frac{\dd^2z}{2\pi}
 =\int_0^{2\pi}\frac{d_n(e^{\ii\varphi})}
   {1-\cos(\varphi-\theta_0)}\frac{\dd\varphi}{2\pi}.
\]
At any other boundary zero, a semicircle of radius \(\epsilon\)
contributes \(O(\epsilon|\log\epsilon|)\) since \(\mathcal P_a\)
vanishes linearly there. Move the point masses to the boundary
side of the identity and sum over \(n\). The geometric bound after
\eqref{eq:pair} and Cauchy estimates give \(\sum_n\Delta p_n=0\)
uniformly, so the left side reduces to
\(2\int_\D\mathcal P_a g_C\,\difarea=2\mathcal D_\Lambda(\ii t)\).
Both sums on the right are nonnegative, so monotone convergence
gives \eqref{eq:area-two-losses}.

\section{Harmonic disks and their range in real time}
\label{smgeo:orbits}\label{app:orbits}

\subsection{Uniqueness of the energy band at fixed action}\label{app:band}

To solve \eqref{eq:center}, first fix the half-width \(D=2B\)
and vary the center \(A\). As in section~\ref{sec:disks}, assume
\(\phi\) real analytic with \(\phi''>0\) on an open interval
\(\mathcal J\ni\beta\). Write \(X\) for the inverse of
\(e(x)=-\phi'(\beta+2x)\) and \(e_*=e(0)\). The band must lie
in the open range of \(e\). With \(a=A-D\), \(b=A+D\),
\begin{equation}
 Y(\theta)=A-D\cos\theta,\qquad
 \av{X(Y)}=0\quad\Longrightarrow\quad a<e_*<b .
 \label{smgeo:balance}
\end{equation}
Indeed \(X(e_*)=0\) and \(X'<0\). The mean decreases strictly
with \(A\); its root starts at \(A(0)=e_*\) and obeys
\[
 A'(D)=\frac{\av{X'(Y)\cos\theta}}{\av{X'(Y)}}\in(-1,1).
\]
Thus \(a\) decreases and \(b\) increases. Every smaller half-width
\(0<d<D\) is admissible: holding either endpoint fixed gives
\[
 \av{X(a+d(1-\cos\theta))}>0>
 \av{X(b-d(1+\cos\theta))}.
\]
Sliding this shorter band between the two positions gives its
unique root. The branch therefore fills \(0<D<D_{\max}\).
At finite \(D_{\max}\) an endpoint must reach the edge of the
energy range, or the implicit function theorem would extend it.

Set \(g(\theta)=X(Y(\theta))\). By parts,
\(\av{g\cos\theta}=-D\av{X'(Y)\sin^2\theta}\).
Differentiating the second equation in \eqref{eq:center} now gives
\begin{equation}
 \begin{aligned}
 q(D)&=D\av{g\cos\theta}=-\av{YX(Y)},\\
 q'(D)&=\av{g\cos\theta}
       +D\av{X'(Y)(A'-\cos\theta)\cos\theta}\\
      &=-D\av{X'(Y)}[1-A'(D)^2]>0 .
 \end{aligned}
 \label{smgeo:action}
\end{equation}
Thus the two endpoints are unique at every attainable action.

\subsection{Univalence and the two crossing times}\label{app:univalence}

A centered band determines a holomorphic map by \eqref{eq:map}.
We must check that it traces a simple boundary. At width \(D\),
\begin{equation}
 f_D(z)=2\sum_{j\ge1}\av{g\cos(j\theta)}z^j,\qquad
 f_D'(0)=2q(D)/D>0 .
 \label{smgeo:map}
\end{equation}
Analyticity on the compact band gives convergence across the
circle, and the maximum principle keeps the image inside the
strip. To verify univalence
\cite{HengSch}, observe that on \(z=\ee^{\ii\theta}\)
\[
 \Re[(1-z^2)f_D'(z)]=-2\sin\theta\,g'(\theta)
                    =-2D X'(Y)\sin^2\theta\ge0 .
\]
The real part is strictly positive inside. To absorb \(1-z^2\),
map the strip \(|\Im\zeta|<\pi/4\) onto \(\D\) by \(z=\tanh\zeta\).
For \(F(\zeta)=f_D(z)\), \(F'=(1-z^2)f'_D(z)\). By convexity of
the strip,
\[
 \Re\frac{F(\zeta_2)-F(\zeta_1)}{\zeta_2-\zeta_1}
 =\int_0^1\Re F'\big((1-u)\zeta_1+u\zeta_2\big)\,\dd u>0 .
\]
Thus \(F\), and hence \(f_D\), is one-to-one.

For \(0<\theta<\pi\), put \(e=Y(\theta)\) and
\(d(e)=\sqrt{(e-a)(b-e)}=D\sin\theta\).
To compare the crossing time with \eqref{eq:edge-potential}, use
\(V(e)=\sup_{s\in\mathcal J}\{\phi(\beta)-\phi(s)+(\beta-s)e\}\).
The maximizer is \(s=\beta+2X(e)\), hence \(V'=-2X\).
In the harmonic conjugate of \(g\), subtract \(g(\theta)\) to
remove the pole, pair \(\pm\varphi\) and set \(y=Y(\varphi)\):
\begin{align}
 T_q(e):=\Im f_D(\ee^{\ii\theta})
 &=\int_{-\pi}^{\pi}
    [g(\varphi)-g(\theta)]\cot\frac{\theta-\varphi}{2}\,
    \frac{\dd\varphi}{2\pi}
 \notag\\
 &=\frac{\sin\theta}{\pi}\int_0^\pi
   \frac{g(\varphi)-g(\theta)}{\cos\varphi-\cos\theta}\,\dd\varphi
 \notag\\
 &=d(e)\int_a^b\frac{X(e)-X(y)}{y-e}\frac{\dd y}{\pi d(y)}
 =\frac{d(e)}{2\pi}\int_a^b
   \frac{V'(y)-V'(e)}{y-e}\frac{\dd y}{d(y)} .
 \label{smgeo:height}
\end{align}
The divided difference of \(-X\) is positive, with diagonal
value \(-X'(e)\), so \(T_q/d\) stays positive and finite up to
the tips. On the upper arc \(x=X(e)\) decreases strictly.
The lower arc is its reflection by \eqref{smgeo:map}, and
\(T_q\) vanishes linearly in the angular distance to either tip.
Thus the boundary is regular and
\begin{equation}
 U_q=\{X(e)+\ii t:\ a<e<b,\ |t|<T_q(e)\},\qquad
 q=\frac1\pi\int_a^b T_q(e)\,\dd e .
 \label{smgeo:slices}
\end{equation}

The endpoint equations used in the continuation past a spectral
threshold follow from \eqref{eq:center} by \(y=Y(\theta)\):
\begin{equation}
 \int_a^b V'(y)\frac{\dd y}{\pi d(y)}=0,\qquad
 \int_a^b yV'(y)\frac{\dd y}{\pi d(y)}=2q .
 \label{smgeo:endpoints}
\end{equation}

\subsection{Nesting and the maximal time interval}\label{app:nesting}

To prove nesting, we need the change in \(T_q(e)\) at \emph{fixed}
energy, not at fixed angle. Write \(t=t(D,\theta)\) on the boundary.
In the orientation of \(\theta\), the Jacobian in \eqref{eq:canon} is
\begin{equation}
 -\dd e\wedge\dd t=J\,\dd D\wedge\dd\theta=\dd q\wedge\dd\theta,
 \qquad J=Y_\theta t_D-Y_D t_\theta=q'(D).
 \label{smgeo:canonical}
\end{equation}
For the differentiation in section~\ref{sec:disks}, one needs
harmonic tests defined also on nearby disks. At a chosen \(D_0\),
Schwarz reflection extends \(f_{D_0}^{-1}\) across the analytic
boundary. With
\(h=(f_{D_0}^{-1})^k\) held fixed, \eqref{eq:disk} gives
\[
 \left.\frac{\dd}{\dd D}\int_{U_{q(D)}} h\,\dd A\right|_{D_0}
 =\av{\ee^{\ii k\theta}J(D_0,\theta)}
 =q'(D_0)\delta_{k0}\qquad(k\ge0).
\]
This justifies the pointwise equality in \eqref{smgeo:canonical}
since \(J\) is real.

On the upper arc \(t=T_{q(D)}(Y)\), so
\[
 q'(D)=J
 =Y_\theta(q'\partial_q T_q+Y_D\partial_e T_q)
   -Y_D Y_\theta\partial_e T_q
 =d(e)q'(D)\partial_q T_q .
\]
Consequently
\begin{equation}
 \left.\partial_q T_q(e)\right|_e
 =\frac{1}{\sqrt{(e-a(q))(b(q)-e)}} .
 \label{smgeo:speed}
\end{equation}
Both the energy band and each time slice expand, giving
\(\overline{U_{q_1}}\subset U_{q_2}\) for \(0<q_1<q_2\).
The disks shrink to the origin by \eqref{smgeo:map}. Integrating
\eqref{smgeo:speed} at \(e=e_*\) from \(q=0\) therefore gives
\eqref{eq:clock}. The real times on nondegenerate regular orbits are
\[
 0<|t|<t_{\max},\qquad
 t_{\max}=\lim_{q\uparrow q_{\max}}T_q(e_*),\qquad
 q_{\max}=\lim_{D\uparrow D_{\max}}q(D).
\]
Appendix~\ref{app:edge-contact} determines when \(t_{\max}\) is
finite for a single analytic branch with lower threshold zero.

\section{Quantization in the thermal Hilbert space}
\label{app:quantization}

\subsection{A return at fixed limiting free energy}\label{app:return}

The lattice restriction in section~\ref{sec:regular} violates
\eqref{eq:echo} on a regular disk. For \(\Lambda\) copies of the
two-level system, the projector onto energies in \(8\mathbb Z\)
gives
\[
 \frac{Z_\Lambda^{\rm cut}(s)}{(1+8\ee^{-s})^\Lambda}
 =\frac18\sum_{r=0}^7
 \left(\frac{1+8\ee^{-s+2\pi\ii r/8}}{1+8\ee^{-s}}\right)^\Lambda
 =\frac18+O(\ee^{-c_1\Lambda}).
\]
For \(r\ne0\) the base has modulus strictly below one on each
compact real interval and hence in a complex neighborhood.
The normalized log partition functions therefore have the same
holomorphic limit. Yet \(\ee^{-\ii\pi E/4}=1\) on the restricted
spectrum, so the packet returns to site zero at \(t=\pi/4\).

At \(\beta=\log8\) the unrestricted one-copy amplitudes in the
ground and symmetric excited directions are proportional to
\((1,\ee^{-w})\). In the initial direction and its orthogonal
complement their ratio becomes
\(\zeta=(1-\ee^{-w})/(1+\ee^{-w})=\tanh(w/2)\).
In the symmetric product, \(H\) connects adjacent occupations
\(n,n+1\) of the orthogonal direction with matrix element of
modulus \(\sqrt{(n+1)(\Lambda-n)}/2\). Thus \(n\) is the Krylov
index, and
\[
 n\sim\operatorname{Binomial}\!\left(\Lambda,
                 \frac{|\zeta|^2}{1+|\zeta|^2}\right),
 \qquad K_\beta^{\rm full}(t)=\Lambda\sin^2(t/2).
\]
The one-copy metric gives
\(\dd A=\dd^2\zeta/[\pi(1+|\zeta|^2)^2]\).
Since \(w=2\operatorname{artanh}\zeta\) is univalent for
\(|\zeta|<1\), the harmonic mean-value property on concentric
circles gives a regular disk through \(\ii\pi/4\) at radius
\(\tan(\pi/8)\). Its scaled area in the common limiting metric
is \(\sin^2(\pi/8)\).

The orbit of scaled area \(9/64\) lies strictly inside this disk.
The local holomorphic convergence above gives convergence of the
inverse functions \(X_\Lambda\) on its energy band. The two
equations \eqref{eq:center} have a nonsingular Jacobian there:
\(\av{X'(Y)}<0\) and the area increases strictly with the
half-width by \eqref{smgeo:action}. Thus the restricted system
also has a regular disk of \emph{exactly} this area for large
\(\Lambda\). This step uses no estimate on distant overlaps.

\subsection{Uniform orbit coordinates}\label{sm:stability}

For the remaining estimates fix \(0<Q<Q_+\) in the regular
range and impose the hypotheses of section~\ref{sec:regular}
near \(\overline{U_{Q_+}}\). To compare all the orbits used in
\eqref{eq:loop}, including the lowest sites, put
\[
 u=\sqrt q\,\ee^{\ii\theta},\qquad
 F(u)=f_{q,\Lambda}(\ee^{\ii\theta}),\quad F(0)=0,\qquad
 s_u=\beta+2\Re F(u),\quad \rho(u)=\phi_\Lambda''(s_u).
\]
We show that \(F\) converges smoothly on \(|u|^2\le Q_+\) and that
\begin{equation}\label{sm:jac}
 \rho(u)\det DF(u)=1,\qquad
 F(u)=\frac{u}{\sqrt{\rho(0)}}+O(|u|^2).
\end{equation}
Off the origin the Jacobian follows from \eqref{smgeo:canonical}.
Since \(\phi''>0\), analytic inversion gives \(X_\Lambda\to X\)
on a common complex neighborhood of the energy bands.
For \(q>0\) the centering and area equations are nonsingular:
\(\av{X'(Y)}<0\) and \(q'(D)>0\) by \eqref{smgeo:action},
where \(D=2B\). On compact annuli the center and width thus
converge with all derivatives. A common strip of analyticity in
\(\theta\) gives exponential decay in \eqref{smgeo:map}, hence
smooth convergence of the maps across the circle.

Near zero, changing \(D\) to \(-D\) shifts \(\theta\) by \(\pi\).
The center is even in \(D\) and \(X'_\Lambda(e_\Lambda(0))
=-1/(2\rho(0))\). The first mode gives
\[
 f_{D,\Lambda}(z)=\frac{Dz}{2\rho(0)}+O(D^2),\qquad
 q=\frac{D^2}{4\rho(0)}+O(D^4).
\]
In the Taylor series of \(X_\Lambda(A-D\cos\theta)\) the
\(k\)th mode first occurs at order at least \(|k|\), and only
powers of that parity contribute. Thus each positive mode of
\eqref{smgeo:map} is \(u^k\) times an analytic function of
\(|u|^2\), with the series converging on a common neighborhood.
This proves \eqref{sm:jac} also at zero. The limiting map is an
embedding by nesting. Compactness and smooth convergence give
uniform bi-Lipschitz bounds, so \(j_\Lambda(w)=|F^{-1}(w)|^2\)
converges locally smoothly to \(j(w)\), with
\(\nabla j_\Lambda=O(|w|)\) near zero.

\subsection{Radial phase of the normalized packets}\label{app:phase-choice}

For neighboring orbits in \eqref{eq:loop} we need a common choice
of phase with \(\langle\widetilde\psi_q|\partial_q
\widetilde\psi_q\rangle=0\). For real analytic data
\(b=\sum b_k\ee^{\ii k\theta}\) write
\(\mathcal H b(z)=b_0+2\sum_{k\ge1}b_k z^k\). Set
\[
 G_q=\mathcal H[\phi_\Lambda(s_u)/2],\qquad
 \Psi(u)=\ee^{-\Lambda G_q(\ee^{\ii\theta})}V_\Lambda(F(u)).
\]
Then \(a=\ee^{\Lambda G_q}\) is the normalizer of \eqref{eq:gauge}
and \(\Psi(u)=\widetilde\psi_q(\theta)\). For the negative Berry
connection per unit \(\Lambda\), \(\alpha=-\ii\langle\Psi|\dd\Psi\rangle/\Lambda\),
\eqref{eq:disk}, \eqref{eq:prequantum} and \eqref{sm:jac} give
\[
 \alpha_\theta=q,\qquad
 \dd\alpha=2\rho\,\dd x\wedge\dd t=\dd q\wedge\dd\theta
 \quad\Longrightarrow\quad \partial_\theta\alpha_q=0 .
\]
At \(\theta=0\) the energy components are real by reflection
symmetry. Normalization then gives \(\alpha_q=0\) there, hence
\(\alpha=q\,\dd\theta\) everywhere.

The same holomorphic extension fixes the weight in \eqref{eq:loop}:
\[
 \gamma_q(\theta)=\frac{g_q(\theta)}q
 =\rho(u)\left|\frac{f'_{q,\Lambda}(\ee^{\ii\theta})}{\sqrt q}\right|^2,
 \qquad \chi_q=\exp\mathcal H[(\log\gamma_q)/4].
\]
The mode \(k-1\) in \(f'_{q,\Lambda}/\sqrt q\) is \(u^{k-1}\)
times an analytic function of \(|u|^2\). Thus \(\gamma_q\) extends
smoothly with value one at zero and stays positive. Selecting
nonnegative modes preserves the convergent expansion in
\(u,\bar u\), so \(G_q,\chi_q\) on the circle are smooth in \(u\)
with uniformly bounded derivatives and \(\chi_0=1\).

\subsection{Uniform Gram estimates}\label{app:gram}

To sum the errors in \eqref{eq:loop} we need rapid decay in
\(|m-n|\) and convergence to the identity along every fixed
diagonal, both uniform on \(0\le m,n\le\Lambda Q\). Write
\(u=r\ee^{\ii\theta}\), \(v=s\ee^{\ii\eta}\),
\(r^2=n/\Lambda,\ s^2=m/\Lambda\), with \(s\) now a radius.
Near \(u=v\), write
\(k(u,v)=\langle\Psi(v)|\Psi(u)\rangle=\ee^{\Lambda L(u,v)}\).
By \eqref{eq:overlap}, the smooth branch with \(L(u,u)=0\) is
\[
 L(u,v)=\phi_\Lambda(\beta+F(u)+\overline{F(v)})-
 G_q(\ee^{\ii\theta})-\overline{G_{|v|^2}(\ee^{\ii\eta})},
 \qquad q=|u|^2 .
\]
Taylor expansion with uniformly bounded derivatives gives
\begin{equation}
 \begin{aligned}
 \Re L(u,v)&=-\tfrac12\rho(u)|DF(u)(v-u)|^2+O(|u-v|^3),\\
 L(u,v)-L_0(u,v)&=O(|u-v|^2),
 \quad L_0=u\bar v-\frac{|u|^2+|v|^2}{2}.
 \end{aligned}
 \label{sm:log}
\end{equation}
Indeed the thermal metric fixes \(\Re L\) to second order, while
\(\alpha=\Im(\bar u\,\dd u)\) fixes the same linear phase as
\(L_0\). Together with \eqref{eq:echo} and the bi-Lipschitz bound
this gives \(|k(u,v)|\le C\ee^{-c\Lambda|u-v|^2}\) on the disk.

\paragraph{Decay in the site difference.}
Simultaneous rotation \(X=\partial_\theta+\partial_\eta\)
annihilates \(L_0\) and
preserves the quadratic vanishing of \(L-L_0\) along \(u=v\).
Thus for \(p\ge1\), near the diagonal,
\[
 X^p L=O(|u-v|^2),\qquad
 |X^p k|\le C_p(1+\Lambda|u-v|^2)^p\ee^{-c\Lambda|u-v|^2}
 \le C'_p\ee^{-c'\Lambda|u-v|^2}.
\]
In the angular integral
\[
 \langle v_m|v_n\rangle
 =c_mc_n\int\!\!\int\ee^{\ii m\eta-\ii n\theta}
 \overline{\chi_{s^2}(\ee^{\ii\eta})}\chi_{r^2}(\ee^{\ii\theta})
 k(u,v)\,\frac{\dd\theta\,\dd\eta}{(2\pi)^2},
\]
insert a smooth cutoff in \(|u-v|^2\), invariant under \(X\).
The complement is exponentially small by \eqref{eq:echo}.
For \(m\ne n\), integrate by parts \(p\) times: each step gains
\(1/|m-n|\) and all amplitude derivatives are bounded.
For \(m=n\) use the undifferentiated Gaussian. Thus
\begin{equation}
 |\langle v_m|v_n\rangle|\le
 \frac{C_p}{(1+|n-m|)^p}
 \frac{(1+n)^{1/4}(1+m)^{1/4}}{\sqrt{1+\sqrt{nm}}}
 \ee^{-c(\sqrt n-\sqrt m)^2}+O(\ee^{-c'\Lambda}).
 \label{sm:decay}
\end{equation}
Indeed \(c_n\le C(1+n)^{1/4}\) by Stirling's formula, and
\begin{align*}
 \Lambda|u-v|^2&=(\sqrt n-\sqrt m)^2+
                  2\sqrt{nm}\big(1-\cos(\eta-\theta)\big),\\
 \av{\ee^{-2c\sqrt{nm}(1-\cos\theta)}}&\le\frac C{\sqrt{1+\sqrt{nm}}}.
\end{align*}
For comparable indices the denominator absorbs the two powers
of \(1+n,1+m\); otherwise the exponential does, even at site zero.

\paragraph{Growing indices.}
Fix \(k=m-n\) and first let \(n\to\infty\), allowing
\(n/\Lambda\) to tend to zero. We expand about \(s=r,\eta=\theta\).
With subscripts denoting derivatives in the second argument of
\(L\), the connection and metric give
\[
 L_s=0,\qquad L_\eta=-\ii r^2,\qquad
 L_{\eta\eta}=-r^2\gamma_q(\theta).
\]
The angular connection is constant, so \(\Im L_{\eta\eta}=0\).
For \(s\asymp r\), angular derivatives of \(v\) are \(O(r)\).
A lone factor \(\partial_\eta^3v\) in the chain rule multiplies
a Cartesian first derivative of \(L\), itself \(O(r)\) by
\eqref{sm:log}. Hence
\[
 L_{ss}=O(1),\quad L_{s\eta}=O(r),\quad L_{\eta\eta\eta}=O(r^2).
\]
With \(s-r=O_k(r/n)\), \(\delta=\eta-\theta=h/\sqrt n\),
\[
 \Lambda L(u,v)+\ii m\delta
 =\ii(m-n)\delta-\tfrac12\gamma_q(\theta)h^2
      +O_k((1+|h|^3)/\sqrt n)
\]
for bounded \(h\). The Gaussian bound gives an integrable majorant on
\(|h|\le\pi\sqrt n\). Since \(c_nc_m/\sqrt{2\pi n}\to1\)
and \(|\chi_q|^2=\sqrt{\gamma_q}\), integration in \(h\) leaves
\(\langle v_{n+k}|v_n\rangle=\av{\ee^{\ii k\theta}}+o(1)
=\delta_{k0}+o(1)\).

\paragraph{Bounded indices.}
For fixed \(m,n\) the angular peak does not narrow with
\(\Lambda\). Instead we expand at the origin. The homogeneous
quadratic term of \(L\) at \(u=v=0\) is \(L_0\): the metric fixes the
real part by \eqref{sm:jac}. The imaginary difference is
antisymmetric in \(u,v\), whereas a quadratic polynomial
vanishing to second order on the diagonal depends only on
\(u-v\) and is symmetric. Since \(\Lambda(|u|+|v|)^3=O(\Lambda^{-1/2})\)
and both amplitudes tend to one, the limiting integral is
\[
 c_m c_n\ee^{-(m+n)/2}
 \int\!\!\int\ee^{\sqrt{mn}\exp(\ii(\theta-\eta))}
       \ee^{\ii m\eta-\ii n\theta}
       \frac{\dd\theta\,\dd\eta}{(2\pi)^2}
 =\delta_{mn}.
\]
Only the power \(n=m\) in the exponential survives, and then
\(c_n^2\ee^{-n}n^n/n!=1\), including site zero. Every sequence
on a fixed diagonal has a subsequence with \(n\) constant or
\(n\to\infty\), so the convergence is uniform.

\subsection{Orthogonalization on the regular block}\label{app:orthogonalization}

To sum the diagonal errors, including the factor \(m-n\) that
appears in a commutator with \(N\), use the larger
of the maximal row and column sums of \((1+|m-n|)^p|M_{mn}|\)
as \(\norm M_p\). This submultiplicative norm dominates the
operator norm. With \(G_{mn}=\langle v_m|v_n\rangle\), the bound
\eqref{sm:decay} at exponent \(p+2\) gives, for fixed \(L\ge1\),
\[
 \norm{G-1}_p\le
 \sum_{|k|\le L}(1+|k|)^p
 \sup_n |G_{n+k,n}-\delta_{k0}|+O_p(L^{-1})+o(1).
\]
Taking \(\Lambda\to\infty\) and then \(L\to\infty\) gives
\(\norm{G-1}_p=o(1)\) for each \(p\ge0\).
Independence and triangularity imply that the chain reaches the
largest index in the block, even for a finite spectrum.

Write \(v_n=\sum_{m\le n}(-1)^m\ket{K_m}R_{mn}\).
By \eqref{eq:zero}, for \(n\ge1\) the diagonal is
\[
 R_{nn}=\frac{c_n\chi_q(0)}{a(0)}
       \frac{f'_{q,\Lambda}(0)^n}{n!}\,b_1\cdots b_n>0 .
\]
Thus \(R\) is the upper Cholesky factor of \(G\). If \(\Pi\) keeps the strict upper triangle
and half the diagonal, the equation for \(R=1+D_0\) is
\[
 D_0=\Pi(G-1-D_0^\dagger D_0).
\]
The right side is a contraction on the ball of radius \(2\norm{G-1}_p\)
for large \(\Lambda\); \(\norm{\Pi M}_p\le\norm M_p\).
Uniqueness of the factor and the Neumann series for \(R^{-1}\)
then give
\begin{equation}
 \norm{R-1}_p+\norm{R^{-1}-1}_p=o(1).
 \label{sm:weighted}
\end{equation}
In particular, \(\|v_n-(-1)^n\ket{K_n}\|\le\norm{R-1}_0=o(1)\)
uniformly on the block, proving \eqref{eq:loop}.

\subsection{Localization from the inner tail}\label{app:inner-tail}

For \eqref{eq:concentration} it suffices to control the second
moment on the regular block. Let \(P\) project onto this block,
and take \(w=F(u_0)\), \(J=\Lambda|u_0|^2\le\Lambda Q\). Integrating
the Gaussian overlap as in \eqref{sm:decay} gives
\[
 |\langle v_n|\psi_w\rangle|
 \le\frac{C(1+n)^{1/4}\ee^{-c(\sqrt n-\sqrt J)^2}}
          {\sqrt{1+\sqrt{nJ}}}
 \le C'(1+n)^{-1/4}\ee^{-c'(\sqrt n-\sqrt J)^2}.
\]
For \(J\ge1\), the square is bounded by
\(CJ^{-1/2}\ee^{-c(n-J)^2/J}\) on \(J/2\le n\le2J\) and is
exponentially small in \(n+J\) elsewhere. To pass to the signed
Krylov amplitudes apply \(R^{-\dagger}\) with the weight
\(D_J=\operatorname{diag}(1+|n-J|)\). Since
\((1+|m-J|)/(1+|n-J|)\le1+|m-n|\), \eqref{sm:weighted} gives
\(\|D_J R^{-\dagger}D_J^{-1}\|_{\rm op}\le\|R^{-1}\|_1=O(1)\).
Thus, also for \(J<1\),
\[
 \sum_{n\le\Lambda Q}(n-J)^2|\langle K_n|\psi_w\rangle|^2
 \le C\sum_{n\le\Lambda Q}(1+|n-J|)^2|\langle v_n|\psi_w\rangle|^2
 = O(1+J).
\]
Since only this block contributes to \(\E_w(J-n)_+\),
Cauchy--Schwarz and \eqref{eq:deficit-tail} give
\eqref{eq:concentration} and
\(0\le j_\Lambda(w)-\mathcal K_\Lambda(w)/\Lambda
 \le C\sqrt{1+J}/\Lambda\).
In particular, for \(J/\Lambda\le Q_0<Q\),
\(\|(1-P)\psi_w\|^2\le\E_w|n-J|/[\Lambda(Q-Q_0)]\to0\).

\subsection{Constant complexity on a trial boundary}\label{app:boundary}

For a harmonic disk the constant limit follows from \eqref{eq:convergence}.
Conversely, let \(q_0=\sup\{q:\overline{U_q}\subset U\}\) for the
trial domain in \eqref{eq:iff}. Before contact both band endpoints
stay in the compact interior interval \(e(\Re\overline U)\).
The widths are bounded, so \(0<q_0<\infty\); neither endpoint
can obstruct continuation past \(q_0\) by \eqref{smgeo:action}.
By continuity \(\overline{U_{q_0}}\subseteq\overline U\) and the
boundaries meet. The packet assumptions therefore hold on a slightly
larger disk. By \eqref{eq:convergence}, the limit on a boundary
arc about any contact is \(j\), and at contact it is \(q_0\).
If the limit is constant on \(\partial U\), locally
\[
 w\in\partial U \quad\Longrightarrow\quad j(w)=q_0
 \quad\Longrightarrow\quad w\in\partial U_{q_0}.
\]
The contact set is nonempty, open and closed in \(\partial U\).
The two Jordan curves coincide, giving \(q_0=\int_U\dd A\).

\subsection{Uniform Lanczos coefficients}\label{app:energy}

For \eqref{eq:lanc} set \(M_{mn}=\langle v_m|H/\Lambda|v_n\rangle\).
Near \(u=v\) the insertion multiplies \(k(u,v)\) by
\(-\phi'_\Lambda(\beta+F(u)+\overline{F(v)})\), whose derivatives
are uniformly bounded. For separated packets write
\(w=F(u)\), \(w'=F(v)\). Since \(HV_\Lambda=-\partial_w V_\Lambda\),
Cauchy's estimate gives
\[
 \frac{|\langle V_\Lambda(w')|H/\Lambda|V_\Lambda(w)\rangle|}
      {\norm{V_\Lambda(w')}\norm{V_\Lambda(w)}}
 \le\sup_{|z-w|=1/\Lambda}
 |\langle\psi_{w'}|\psi_z\rangle|
 \frac{\norm{V_\Lambda(z)}}{\norm{V_\Lambda(w)}} .
\]
The norm ratio stays bounded by \eqref{eq:thermal-norm}, while
\eqref{eq:echo} suppresses the overlap exponentially.
Thus \eqref{sm:decay} applies to \(M\). On a fixed diagonal the
insertion tends uniformly on bounded rescaled arcs to the orbit
energy \(A(q)-2B(q)\cos\theta\), \(q=n/\Lambda\); for bounded
indices it tends to \(A(0)=e_*\). Hence
\[
 \langle v_{n+k}|H/\Lambda|v_n\rangle
 =A(q)\delta_{k0}-B(q)(\delta_{k1}+\delta_{k,-1})+o(1).
\]
Since \(\norm M_p=O(1)\), the signed Krylov matrix is \(R^{-\dagger}MR^{-1}=M+o(1)\) in the same norm by
\eqref{sm:weighted}. Removing \((-1)^n\) reverses the
off-diagonal signs. Enlarging \(Q\) slightly to include the last
link gives
\begin{equation}
 \sup_{0\le n\le \Lambda Q}
 \left(\left|a_n/\Lambda-A(n/\Lambda)\right|
       +\left|b_{n+1}/\Lambda-B(n/\Lambda)\right|\right)\longrightarrow0 .
 \label{sm:lanczos}
\end{equation}

\subsection{Energy transition amplitudes}\label{app:energy-amplitudes}

The transition in \eqref{eq:wave} requires off-diagonal spectral
measures as well as the law \eqref{eq:arcsine}. For fixed \(j,k\)
and \(n/\Lambda\to q>0\), a path of length \(j\) in \eqref{eq:chain}
uses only links within \(j\) sites. By \eqref{sm:lanczos},
\[
 \bra{K_{n+k}}(H/\Lambda)^j\ket{K_n}
 \longrightarrow [z^k]\big(A+B(z+z^{-1})\big)^j .
\]
Here \([z^k]\) extracts a Laurent coefficient. To use positivity,
first take the spectral measures of the four vectors
\(\ket{K_n}+\ii^r\ket{K_{n+k}}\), \(r=0,1,2,3\). Their moments
converge to those of the pushforward under \(e=A+2B\cos\vartheta\) of
\[
 |1+\ii^r\ee^{\ii k\vartheta}|^2\,\frac{\dd\vartheta}{2\pi}.
\]
The second moments give tightness and the higher even moments
give uniform integrability of each fixed power. Compact support of
the limiting laws thus fixes every subsequential limit. Polarizing
the four weak limits gives,
for bounded continuous \(g\),
\begin{equation}\label{eq:spectral-harmonic}
 \bra{K_{n+k}}g(H/\Lambda)\ket{K_n}\longrightarrow
 \int_0^{2\pi}g(A+2B\cos\vartheta)\ee^{-\ii k\vartheta}
 \frac{\dd\vartheta}{2\pi}.
\end{equation}
The transition amplitude \eqref{eq:wave} follows by taking
\(g(y)=\exp[-\ii\lambda(y-A)/(2B)]\).

\subsection{Angular matrix elements of the thermal probes}\label{app:angular}

For \eqref{eq:fourier} we need the coefficient of each angular mode
and a summable bound on their errors. For \(h\) smooth near the
larger closed disk, \eqref{sm:jac} turns \eqref{eq:operator} into
\[
 T_\Lambda(h)=\Lambda\int_{|y|^2<Q_+}h(F(y))\ket{\Psi(y)}\bra{\Psi(y)}
                              \frac{\dd^2y}{\pi}.
\]
Let \((\mathcal B\psi)(y)=\langle\Psi(y)|\psi\rangle\) in
\(L^2(\Lambda\dd^2y/\pi)\). The kernel of
\(\mathcal B\mathcal B^\dagger\) has absolute row and column
integrals bounded by
\(C\Lambda\int_{\mathbb C}\ee^{-c\Lambda|z|^2}\difarea=C/c\).
The Schur test therefore bounds \(\mathcal B\) and
\(T_\Lambda(h)=\mathcal B^\dagger(h\circ F)\mathcal B\)
uniformly. The packet matrix elements satisfy
\begin{equation}
 \Lambda\int_{|y|^2<Q_+} k(u,y) k(y,v)h(F(y))\frac{\dd^2y}{\pi}
 =h(F(u))k(u,v)+O(\Lambda^{-1/2}\ee^{-c\Lambda|u-v|^2})
 \label{sm:compose}
\end{equation}
on the smaller disk, for some \(c>0\).
To see why the leading coefficient is one, set
\(z=\sqrt{\Lambda\rho(u)}(F(y)-F(u))\) and
\(z'=\sqrt{\Lambda\rho(u)}(F(v)-F(u))\).
By \eqref{sm:jac}, \(\Lambda\dd^2y=\rho(y)\dd^2z/\rho(u)\).
Up to endpoint phases, the quadratic approximation to the normalized
kernel obeys
\[
 k_0(z,z')=\exp(z\bar z'-|z|^2/2-|z'|^2/2),\qquad
 \int_{\mathbb C} k_0(0,z)k_0(z,z')\,\difarea=k_0(0,z').
\]
The integral follows by angular averaging of \(\ee^{z\bar z'}\).
In the expansion of \(\phi_\Lambda\) the mixed quadratic term is
\(z\bar z'\) after multiplication by \(\Lambda\); the pure terms leave only phase differences after
normalization, so the intermediate phase cancels. The exponent error is bounded by
\(C\Lambda^{-1/2}(|z|+|z'|)^3\); interpolating the two exponents on a small fixed
physical neighborhood preserves the Gaussian bound on their product.
The area density and test change by \(O(\Lambda^{-1/2}|z|)\).
Integrating these errors, and absorbing polynomial factors by slightly
decreasing \(c\), proves \eqref{sm:compose}; the complement is
exponentially small. At \(u=v\) this gives the packet limit
in \eqref{eq:fourier}.

The pointwise error in \eqref{sm:compose} controls each fixed
diagonal after angular integration, but does not by itself give
summable decay in \(|n-m|\). For that, rotate \(u,v,y\)
simultaneously. The domain and measure of integration are
invariant. With both pairs cut off near their diagonals, each
differentiated integrand is bounded by
\(C_p\exp[-c\Lambda(|u-y|^2+|y-v|^2)]\), as in
\eqref{sm:decay}. On the complement the original integrand is
exponentially small. Thus the matrices of the probe in the
vectors \(v_n\) are bounded in every weighted norm.
In \eqref{sm:compose} the error after angular integration is
\(O(\Lambda^{-1/2})\) by the Gaussian integral in \eqref{sm:decay}.
The leading kernel inserts \(h(F(u))\) into the fixed-diagonal
calculation of appendix~\ref{app:gram}. Conjugation by the inverse
triangular factor changes the matrix by \(o(1)\) in each weighted
norm by \eqref{sm:weighted}.

Restoring the signs of the Krylov vectors replaces
\(\ee^{\ii k\theta}\) by
\((-1)^k\ee^{\ii k\theta}=\ee^{-\ii k\vartheta}\).
Let
\(\widehat h_k(q)\) be the Fourier coefficient in \eqref{eq:fourier},
with \(w(0,\vartheta)=0\). These coefficients decay faster than
any power of \(|k|\), uniformly in \(q\), by smoothness of the
chart. Summing the diagonals as in appendix~\ref{app:orthogonalization}
gives, for each fixed \(p\),
\begin{equation}
 \left\|P T_\Lambda(h)P-
  \big[\widehat h_{m-n}(n/\Lambda)\big]_{\text{row }m,\,\text{column }n}\right\|_p=o(1).
 \label{sm:angular}
\end{equation}
At bounded indices the limiting coefficient is \(h(0)\) for
\(k=0\) and zero otherwise, by smooth convergence of the charts
through the origin. In particular \(S=P T_\Lambda(1)P=P+o(1)\)
in operator norm. Conjugating the compressed probes by \(S^{-1/2}\)
on \(\operatorname{ran}P\) gives an exact positive operator-valued
measure with the same leading limits.

\subsection{The generator of angular translations}\label{app:rotation}

Let \(\mathcal R_\varphi\) send \((q,\vartheta)\) to
\((q,\vartheta+\varphi)\). In the limiting \(u\)-chart this is
\(u\mapsto\ee^{-\ii\varphi}u\), smooth even at zero. The
\(k\)th coefficients of \(j\), \(h\circ\mathcal R_\varphi\) and
\(\partial_\vartheta h\) are \(q\delta_{k0}\),
\(\ee^{\ii k\varphi}\widehat h_k\) and \(\ii k\widehat h_k\),
respectively. Thus \eqref{sm:angular} gives \eqref{eq:comm} and,
in operator norm,
\begin{equation}\label{sm:rot}
 P(R_\varphi^\dagger T_\Lambda(h)R_\varphi-T_\Lambda(h\circ\mathcal R_\varphi))P=o(1).
\end{equation}
The estimate is uniform in \(\varphi\): translated tests have
uniformly bounded derivatives and conjugation multiplies each
diagonal by a phase. For the commutator, taken as a form on the
block, the factor \(m-n\) costs one power of the weight:
\(\norm{[N,E]}_{\rm op}\le\norm E_1=o(1)\) for the error matrix
\(E\) of \eqref{sm:angular}.

For a packet with \(j(w)<Q\), \(\|(1-P)\psi_w\|=o(1)\) by
appendix~\ref{app:inner-tail}. Since \([R_\varphi,P]=0\) and
the probes are bounded, removing both projections in the
expectation of \eqref{sm:rot} costs \(o(1)\). Applying
\eqref{sm:compose} to the translated test proves \eqref{eq:rotation}.

\subsection{Phase from adjacent sites}
\label{sm:shift}

Fix a packet at \(w=w(q,\vartheta)\) with \(0<q<Q<Q_+\).
Let \(S_+\ket{K_n}=\ket{K_{n+1}}\) and choose a smooth
cutoff \(\chi\) supported in \((0,Q)\), equal to one near \(q\).
The function \(h=\chi(j)\ee^{\ii\vartheta}\) extends smoothly
by zero at the origin. Its only angular mode is \(k=1\), so
\eqref{sm:angular} gives
\[
 P T_\Lambda(h)P=P S_+\chi(N/\Lambda)P+o_{\rm op}(1).
\]
By \eqref{eq:convergence}, both \(P\) and \(\chi(N/\Lambda)\)
act as the identity on \(\psi_w\) up to \(o(1)\) in norm.
Taking expectations and using \eqref{eq:fourier} gives
\(\langle S_+\rangle_w\to\ee^{\ii\vartheta}\).
Since \(S_+\) is a contraction,
\[
 \norm{(S_+-\ee^{\ii\vartheta})\psi_w}^2
 \le2-2\Re\big(\ee^{-\ii\vartheta}\langle S_+\rangle_w\big)\to0 .
\]
The same argument for \(S_+^\dagger\) gives the conjugate of
\eqref{eq:angle-readout}. As \(R_\varphi^\dagger S_+R_\varphi
=\ee^{\ii\varphi}S_+\), both estimates hold in the rotated
packet with angle \(\vartheta+\varphi\).

\subsection{Energy concentration after rotation}\label{app:rotated-energy}

For \eqref{eq:rotate-energy} we must control the energy of
\(\psi=R_\varphi\psi_w\) without a moment bound outside the regular block.
Project it to \(|n/\Lambda-j_\Lambda(w)|\le\Lambda^{-1/4}\),
calling the result \(\xi\). Rotations preserve the site probabilities,
so \eqref{eq:concentration} gives
\[
 \norm{\psi-\xi}^2\le\Lambda^{-3/4}\E_w|n-J|=O(\Lambda^{-1/4}),
 \qquad J=\Lambda j_\Lambda(w).
\]
Since \(j_\Lambda(w)\to q\), the window and both adjacent links
lie in the regular block. By tridiagonality, the norm error in
freezing its coefficients is at most the maximal diagonal error
plus twice the maximal link error. Thus \eqref{sm:lanczos}
and the shift estimates give
\[
 \frac H\Lambda\xi
 =\big[A(q)+B(q)(S_++S_+^\dagger)\big]\xi+o(1)
 =e_\varphi\xi+o(1),\qquad
 e_\varphi=A(q)+2B(q)\cos(\vartheta+\varphi).
\]
For every fixed \(\epsilon>0\),
\[
 \norm{\mathbf1_{\{|H/\Lambda-e_\varphi|>\epsilon\}}\psi}
 \le\norm{\psi-\xi}
 +\epsilon^{-1}\norm{(H/\Lambda-e_\varphi)\xi}\to0 .
\]

\section{Continuation at the lower endpoint}\label{app:edges}

\subsection{Spectral assumptions for the upper bound and localization}\label{app:edge-inputs}

The upper bound \eqref{eq:edge-upper} uses only real temperatures.
Measure energy from the lower edge and assume
\(Z_\Lambda(s)<\infty\) for \(s>0\) and all
sufficiently large \(\Lambda\). Let \(\phi_\Lambda\) in \eqref{eq:thermal-potential}
converge pointwise there to a finite \(\phi\), with \(C^2\)
convergence near \(\beta\), \(\phi''(\beta)>0\) and
\(e_*=-\phi'(\beta)>0\). Away from \(\beta\) we allow first-order
transitions. For each \(e>0\) assume a unique minimizing inverse
temperature \(s(e)\) in the definition of the convex potential
\begin{equation}\label{eq:edge-potential}
 V(e)=\beta e-\inf_{s>0}\{\phi(s)+se\},
 \qquad V'(e)=\beta-s(e).
\end{equation}
We include \(s(e)=0\) if the infimum is approached as \(s\downarrow0\).
The formula for \(V'\) follows by bounding the difference quotient
with the minimizers at its endpoints. At a kink of \(\phi\),
the same inverse temperature minimizes
\(\phi(s)+se\) throughout the latent heat interval, even if the
spectrum has a gap there. We assume \(s(e)\) is continuous, nonincreasing and
piecewise smooth on \(e>0\), tends to zero at infinity, and is
strictly decreasing and analytic near \(e_*\). Piecewise smoothness
is understood locally on \(e>0\), with finite one-sided limits
of the first derivative at junctions.
In particular \(F=V'=\beta-s\) is nondecreasing, and \(V\)
has its unique minimum \(V(e_*)=0\).

For localization \eqref{eq:edge-packet} we impose two further bounds on
the thermal law \(\mu_\Lambda\) of \(e=E/\Lambda\). The first
controls polynomials throughout the energy band \([a,b]\) of
each action \(0<q<q(t)\):
\begin{equation}\label{eq:edge-norm}
 \sup_{\substack{\deg P<\Lambda q\\ \norm{P}_{L^2(\mu_\Lambda)}\le1}}
 |P(x)|\le\exp\{\Lambda[V(x)/2+o(1)]\},
 \qquad a\le x\le b ,
\end{equation}
with \(o(1)\) uniform in \(x\). The second is local: near \(e_*\)
we require a density \(w_\Lambda\) of \(\mu_\Lambda\) extending
holomorphically to a fixed complex neighborhood, with
\[
 \abs{w_\Lambda(z)}\le\exp\{\Lambda[-\Re V(z)+o(1)]\}
\]
locally uniformly there. Here \(V\) denotes the analytic continuation
of \eqref{eq:edge-potential} from \(e_*\).

\subsection{The continued energy band}\label{app:edge-band}

For each \(q>0\) we need a unique pair of endpoints, even if
the lower one is pinned to zero. With \(Y=a+(b-a)\sin^2(\theta/2)\)
the two cases take the form
\begin{equation}\label{eq:edge-system}
 \boxed{\begin{gathered}
 a\ge0,\qquad \kappa=\av{F(Y)}\ge0,\qquad a\kappa=0,\\
 2q=\av{(Y-a)F(Y)}.
 \end{gathered}}
\end{equation}
At fixed width, the mean of \(F\) increases strictly with \(a\)
whenever \(a<e_*<b\), since \(F\) increases strictly near its
unique zero. At \(a=0\) use the one-sided limit of the mean,
possibly \(-\infty\), by monotone convergence. A nonnegative
limit selects \(a=0\); otherwise the mean must vanish at a
unique \(a>0\) since it is positive at \(a=e_*\). In either case
\(a<e_*<b\). Once pinned, the band stays pinned since increasing
\(b\) at \(a=0\) increases the mean.

The width parametrizes \(q\) monotonically. Set \(A=(a+b)/2\),
\(\ell=(b-a)/2\) and \(\xi=-\cos\theta\), so \(Y=A+\ell\xi\).
On the free branch differentiate \(\av{F(Y)}=0\) and
\(2q=\ell\av{\xi F(Y)}\) with respect to \(\ell\):
\[
 A'=-\frac{\av{\xi F'(Y)}}{\av{F'(Y)}},\qquad
 2q'=\av{\xi F(Y)}+
 \ell\left(\av{\xi^2F'(Y)}-\frac{\av{\xi F'(Y)}^2}{\av{F'(Y)}}\right)>0 .
\]
The first term is a strictly positive covariance. The bracket is
\(\av{(\xi+A')^2 F'(Y)}\ge0\), and \(|A'|<1\).
On the pinned branch
\(2b\,\dd q/\dd b=2q+\av{Y^2F'(Y)}>0\).
At first contact \(a=0\) and \(\av{s(Y)}=\beta\). Indeed,
near any finite contact width \(s(Y)\le s(c\sin^2(\theta/2))\)
for some fixed \(c>0\). This majorant is integrable as soon as
a pinned band exists, so the branches join continuously.
For small widths \(q\to0\), while \(a\to0\) as \(b\to\infty\); a positive limiting
\(a\) would force \(\av{s(Y)}\to0\) on a free band.
Splitting at fixed \(R>0\) gives
\[
 0\le\frac{\av{Y s(Y)}}b\le\frac{\beta R}b+s(R),\qquad
 \frac{2q}b=\frac{\beta(a+b)}{2b}-\frac{\av{Y s(Y)}}b
 \ \longrightarrow\ \frac{\beta}{2}
\]
as \(b\to\infty\) and then \(R\to\infty\), using
\(\av{s(Y)}\le\beta\) and \(a\kappa=0\).
Thus \(q\) ranges over \((0,\infty)\) and \(b\sim4q/\beta\).

\subsection{The crossing time at a pinned endpoint}\label{app:edge-clock}

To extend the clock \eqref{smgeo:speed}, include the atom
\eqref{eq:cold-atom} in the height formula \eqref{smgeo:height}.
For \(a<x<b\) write \(d(x)=\sqrt{(x-a)(b-x)}\); the height is
\begin{equation}\label{eq:edge-height}
 T_q(x)=\frac{d(x)}2
 \left[\av{\frac{F(Y)-F(x)}{Y-x}}+\frac{\kappa}{x-a}\right],
 \qquad T_{q(t)}(e_*)=|t| .
\end{equation}
Appendix~\ref{app:edge-limit} justifies this limit at \(e_*\).
The extra term is integrable at \(a=0\) and preserves the
derivative at fixed energy:
\begin{equation}\label{eq:edge-dt}
 \partial_q T_q(x)=\frac1{d(x)},\qquad a<x<b.
\end{equation}
First put \(h(y)=[F(y)-F(x)]/(y-x)\) and
\(U_F(x)=d(x)\av{h(Y)}/2\). Differentiating at fixed \(x\)
uses \(\partial_b Y=(Y-a)/(b-a)\) and
\(\partial_a Y=(b-Y)/(b-a)\). To eliminate \(h'\) use
\[
 (Y-x)h'(Y)=F'(Y)-h(Y),\qquad
 \av{d(Y)^2 h'(Y)}=\av{(Y-A)h(Y)} ,
\]
where the second identity follows by integrating \(d(y)h'(y)\)
by parts. In particular,
\(2d(x)\partial_b U_F=(x-a)\av{h(Y)}/2
+d(x)^2\av{(Y-a)h'(Y)}/(b-a)\).
Eliminating derivatives of \(h\) gives
\[
 \partial_b U_F=
 \frac{x-a}{2d(x)}\frac{\av{(Y-a)F'(Y)}}{b-a},
 \qquad
 \partial_a U_F=
 -\frac{b-x}{2d(x)}\frac{\av{(b-Y)F'(Y)}}{b-a}.
\]
On the free branch \(T_q=U_F\). Differentiating the centering
and action equations, and using
\(\av{(Y-A)F(Y)}=\av{d(Y)^2 F'(Y)}\), gives
\[
 \begin{aligned}
 \av{(b-Y)F'(Y)}\,\dd a&=-\av{(Y-a)F'(Y)}\,\dd b,\\
 2\dd q&=\av{(Y-a)F'(Y)}\,\dd b=2d(x)\,\dd U_F .
 \end{aligned}
\]
On the pinned branch set \(W(x)=xF(x)\). In the divided
difference of \(W\), the term \(F(Y)\) supplies precisely
\(\kappa=\av{F(Y)}\) after averaging. Hence
\[
 T_q(x)=U_W(x)/x,\qquad
 2\partial_b q=\av{YW'(Y)}/b=2d(x)\,\partial_b T_q(x).
\]
Here \(2q=\av{W(Y)}\), and the formula for \(\partial_b U_W\)
follows from the same integration by parts. Indeed pinning
requires \(s(y)/\sqrt y\) integrable at zero; by monotonicity
\(2\sqrt y\,s(y)\le\int_0^y s(v)\,\dd v/\sqrt v\to0\).
Thus \(W(y)\to0\), and the derivative term
\(y^{3/2}|s'(y)|\) is integrable there by parts. These bounds
also justify differentiating the pinned action in
appendix~\ref{app:edge-band}: one may first truncate near zero,
then pass to the limit uniformly for \(b\) in a compact positive interval.

Split the integrations at junctions of \(F\); the boundary
terms cancel by continuity. If \(x\) is itself a junction,
take the limit from smooth points in the integrated form of
\eqref{eq:edge-dt}, using local boundedness of the divided
differences. At contact the heights agree by dominated
convergence and \(\kappa=0\). For fixed \(x>0\) the height
vanishes on entry into the band: \(d(x)\to0\) and the bracket
in \eqref{eq:edge-height} stays bounded by local Lipschitz
continuity near \(x\) and \(\av{s(Y)}\le\beta\) elsewhere.
This supplies the lower integration limit in \eqref{eq:layer-area}.

At \(e_*\), \eqref{eq:edge-dt} and \(b\sim4q/\beta\) give
\(T_q(e_*)\sim\sqrt{\beta q/e_*}\) as \(q\to\infty\).
Thus the clock increases from zero to infinity and fixes a
unique \(q(t)\) for every \(t\).

\subsection{Finite-time contact}\label{app:edge-contact}

On the single analytic branch in \eqref{eq:edge-cold}, finite
contact time is now equivalent to finite contact width. The
mean of \(s\) at \(a=0\) has weight \(1/(\pi\sqrt{x(b-x)})\),
so the only possible divergence is at \(x=0\). Integrating the
region \(\beta<s<s(x)\) in the opposite order gives
\[
 \int_0^{e_*}\frac{s(x)-\beta}{2\sqrt{x}}\,\dd x
 =\int_\beta^\infty\dd s\int_0^{-\phi'(s)}
           \frac{\dd x}{2\sqrt x}
 =\int_\beta^\infty\sqrt{-\phi'(s)}\,\dd s .
\]
If the integral is finite,
\(\av{s(b\sin^2(\theta/2))}\) decreases to zero as \(b\to\infty\)
by dominated convergence. This mean exceeds \(\beta\) at \(b=e_*\),
so contact occurs at finite width. If the integral diverges,
the lower endpoint stays positive at every finite width,
proving \eqref{eq:edge-cold}.

\subsection{The upper bound from regular disks}\label{app:edge-limit}

To prove \eqref{eq:edge-upper}, we show that the regularized
disk through \(\ii t\) has scaled area tending to \(q(t)\).
Use the continuum of section~\ref{sec:edges}, with density
\(\epsilon_\Lambda=\beta Z_\Lambda(\beta)\ee^{-\Lambda^2}\)
in \(E\). Dropping it before minimizing the unnormalized
projection error gives
\[
 Q_R(t)\le\frac{\widetilde Z_\Lambda(\beta)}{Z_\Lambda(\beta)}
 \widetilde Q_R(t)=(1+\ee^{-\Lambda^2})\widetilde Q_R(t).
\]
At fixed \(s>0\) the relative change in the trace is
\((\beta/s)\exp[-\Lambda^2-\Lambda\phi_\Lambda(s)]\), so the
real-temperature hypotheses persist. At fixed \(\Lambda\) the
mean energy tends to infinity as \(s\downarrow0\), since the
trace diverges while the weight of every bounded energy
interval stays finite. The continuum puts the lower edge at
zero and gives
\[
 -\widetilde\phi_\Lambda'(s)\ge
 \frac{\epsilon_\Lambda}{\Lambda s^2\widetilde Z_\Lambda(\beta)}
 \qquad (s\ge\beta).
\]
Thus \eqref{eq:edge-cold} gives regular disks at every finite time.

Let \(\widetilde s_\Lambda(e)\) invert
\(e=-\widetilde\phi_\Lambda'(s)\). Convexity gives
\(\widetilde\phi_\Lambda'(s)\to\phi'(s)\) at every differentiability
point of \(\phi\). By uniqueness of the minimizer \(s(e)\),
\(\phi'(s)+e\), wherever defined, is negative to its left
and positive to the right. Bracketing \(s(e)\) by such points
gives \(\widetilde s_\Lambda(e)\to s(e)\), even in a latent heat
interval. For \(s(e)=0\) only the upper bound is needed.
The convergence is locally uniform on \(e>0\) by monotonicity
and continuity of the limit, and \(C^1\) near \(e_*\).

Fix \(q>0\) and consider the augmented band.
Since \(a_\Lambda<-\widetilde\phi_\Lambda'(\beta)\to e_*\),
the lower endpoints stay bounded. Divergent upper endpoints
would give \(q/b_\Lambda\to\beta/4\) by the same split at \(R\)
as above, since \(\widetilde s_\Lambda(R)\to s(R)\).
The width cannot collapse since
\(2q\le\beta\av{Y_\Lambda-a_\Lambda}
=\beta(b_\Lambda-a_\Lambda)/2\).
Along a subsequence with converging endpoints, the angular
measures in \eqref{eq:cold-atom} have mass \(\beta\) and their densities converge locally uniformly
off \(\theta=0\). Every weak limit therefore has the stated
form, with \(\kappa=0\) if \(a>0\). Passing to the limit in
\(2q=\av{Y_\Lambda[\beta-\widetilde s_\Lambda(Y_\Lambda)]}\)
gives \eqref{eq:edge-system}, since \(a\kappa=0\). Uniqueness
of the band and of the missing mass gives convergence along
the full sequence.
On the physical line the augmented energy is
\(\widetilde e_{*,\Lambda}=-\widetilde\phi_\Lambda'(\beta)\to e_*\).
In \eqref{smgeo:height} the divided difference converges uniformly
when both arguments are near \(e_*\) by \(C^1\) convergence.
Away from this neighborhood we use weak convergence, with
\(\theta=0\) corresponding to \(Y=a\). Thus
\[
 \widetilde T_{q,\Lambda}(\widetilde e_{*,\Lambda})\longrightarrow
 U_F(e_*)+\frac{d(e_*)\kappa}{2(e_*-a)}
 =T_q(e_*).
\]
For \(t\ne0\), take \(q_-<q(t)<q_+\) with \(q_->0\).
Strict monotonicity places the regularized area
\(\widetilde q_\Lambda(t)\) between \(q_-\) and \(q_+\)
for all large \(\Lambda\). Thus \(\widetilde q_\Lambda(t)\to q(t)\),
also trivially at \(t=0\). Summing the tail comparison and applying
\eqref{eq:loss} gives
\(K_\beta(t)/\Lambda\le(1+\ee^{-\Lambda^2})\widetilde q_\Lambda(t)\),
as required.

\subsection{Polynomial growth off the energy band}\label{app:edge-resolvent}

We verify that the primitive of \(G_u\) in
section~\ref{sec:edges} gives the required harmonic majorant.
Set \(u=q\) and \(F=V'\). In the brackets defining \(G_q\)
the \(z^{-1}\) term vanishes and the \(z^{-2}\)
coefficient is \(\av{YF(Y)}-a\kappa=2q\) by
\eqref{eq:edge-system}. Hence \(G_q(z)=q/z+O(z^{-2})\).
Its period \(2\pi\ii q\) is purely imaginary, so
\(\mathcal H_q(z)=\Re\int^zG_q(\zeta)\,\dd\zeta\) is single-valued
and grows as \(q\log|z|+O(1)\). For \(a<x<b\), the divided
difference after subtraction of \(F(x)\) is locally bounded.
Dominated convergence along \(z=x-\ii v\), \(v\downarrow0\), gives
\[
 G_q(x-\ii0)-\tfrac12 F(x)
 =\frac{\ii d(x)}2
   \left[\av{\frac{F(Y)-F(x)}{Y-x}}+\frac{\kappa}{x-a}\right]
 =\ii T_q(x)
\]
by \eqref{eq:edge-height}. Integrating the real part and
fixing the additive constant gives \(\mathcal H_q=V/2\) on the
band, with the same value on both sides by reflection.

For the maximum principle we also need continuity at the tips.
At a pinned endpoint \(V(0)\) is finite by integrability of \(s\).
Since \(F(Y)\dd\theta\) has finite total
variation, \(G_q(-r)=O(r^{-1/2})\) on the negative axis.
Along the semicircle \(|z|=r\)
the integral of \(|G_q(z)\dd z|\) is \(O(\sqrt r)\):
outside \(r/2<Y<2r\) use \(|z-Y|\ge r/2\); inside, the density
\(|F(Y)|/[\pi d(Y)]\) is \(O(1/r)\) by monotonicity and
\(\int_0^b s(Y)\dd Y/\sqrt Y<\infty\), and the singularity
\(1/|\ee^{\ii\varphi}-Y/r|\) is integrable in the two variables.
These estimates give a common finite limit along all directions.
The same argument applies at a free endpoint, where the density
has only the arcsine singularity.

For \(\deg P<\Lambda q\) and \(\norm{P}_{L^2(\mu_\Lambda)}\le1\),
\(\Lambda^{-1}\log|P|-\mathcal H_q\) is subharmonic outside the band,
tends to \(-\infty\) at infinity and is bounded above by \(o(1)\)
on both lips by \eqref{eq:edge-norm}. The maximum principle
extends the bound to the exterior.

\subsection{Exponential suppression of the inner tail}\label{app:edge-projection}

Fix \(t>0\) and \(0<q<q(t)\). To bound the supremum in
section~\ref{sec:edges}, choose
\(J=[e_*-\delta,e_*+\delta]\subset(a,b)\) in the analytic
neighborhood with \(t-T_q(x)>2\epsilon>0\) throughout \(J\).
For small fixed \(h>0\), tilting either tail gives
\[
 \frac1\Lambda\log\mu_\Lambda\{\pm(e-e_*)\ge\delta\}
 \le\phi_\Lambda(\beta\mp h)\mp he_*-h\delta
 =-h\delta+O(h^2)+o(1).
\]
Cauchy--Schwarz bounds the overlap on \(J^c\) by
\(\sqrt{\mu_\Lambda(J^c)}\), exponentially small.
On \(J\) deform the integral of
\(P(z)\ee^{-\ii\Lambda tz}w_\Lambda(z)\) downwards.
By \eqref{eq:edge-resolvent}, for \(z=x-\ii v\),
\[
 \mathcal H_q(z)-\Re V(z)-tv
 =-V(x)/2-[t-T_q(x)]v+O(v^2).
\]
The expansion is uniform: \(G_q-F/2\) extends across \(J\) by
reflection from its purely imaginary boundary values.
The two spectral bounds therefore give a modulus at most
\(\exp\{\Lambda[-V(x)/2-\epsilon v+o(1)]\}\) for small \(v\).
A fixed downward shift suppresses the horizontal side;
on the vertical sides use \(V(\partial J)>0\). Taking the
supremum and squaring therefore gives
\[
 \pr(n_t<\Lambda q)\le\ee^{-c_q\Lambda},\qquad
 \E(q(t)-n_t/\Lambda)_+
 \le q(t)-q+q\,\ee^{-c_q\Lambda}.
\]
The deficit vanishes on taking \(\Lambda\to\infty\) and then
\(q\uparrow q(t)\). Together with \eqref{eq:edge-upper} this
proves \eqref{eq:edge-packet}; negative times follow by
conjugation.

\subsection{Spectral bounds for a power-law saddle}\label{app:edge-power}

For \(Z_\Lambda(s)=\exp(c\Lambda/s^p)\), \(c>0\),
\(p=D-1\ge1\) integral, both spectral bounds in
appendix~\ref{app:edge-inputs}
follow from the density of \(x=E/\Lambda\). Inverting the
Laplace transform term by term gives the unprepared measure
\(\delta_0+\rho_\Lambda(x)\dd x\), where by residues
\[
 \rho_\Lambda(x)=\sum_{j\ge1}
 \frac{(c\Lambda)^j\Lambda^{pj}x^{pj-1}}{j!\Gamma(pj)}
 =\frac{\Lambda}{2\pi\ii}\oint
       \exp\{\Lambda(sx+c/s^p)\}\,\dd s .
\]
For complex \(x\) near \(e_*\) take the contour
\(s=s_x\ee^{\ii\theta}\),
\(s_x=(pc/x)^{1/(p+1)}\). The exponent per \(\Lambda\),
\(\psi(\theta)=xs_x(\ee^{\ii\theta}+\ee^{-\ii p\theta}/p)\),
satisfies
\[
 \psi'(0)=0,\quad\psi''(0)=-(p+1)xs_x,\quad
 \psi(0)=(1+1/p)xs_x=:\mathcal S(x).
\]
For positive \(x\), \(\Re\psi\) has its unique maximum at zero;
nondegeneracy and \(\psi'(0)=0\) preserve it for nearby complex
\(x\). Since \(V(x)=\beta x+c/\beta^p-\mathcal S(x)\),
\[
 |\rho_\Lambda(x)|\le C\Lambda\ee^{\Lambda\Re\mathcal S(x)},\qquad
 |w_\Lambda(x)|=\frac{\ee^{-\Lambda\beta\Re x}}{Z_\Lambda(\beta)}
 |\rho_\Lambda(x)|\le C\Lambda\ee^{-\Lambda\Re V(x)}.
\]

For real \(x\) on a compact positive interval, Stirling's formula
gives the log of the \(j\)th summand at \(j=\Lambda u\) as
\[
 \Lambda u\left[1+p+\log\frac{c x^p}{p^p u^{p+1}}\right]
 +O(\log\Lambda)
\]
uniformly for \(u\) in compact positive intervals.
The single term nearest \(u=xs_x/p\) therefore gives
\(\log\rho_\Lambda(x)\ge\Lambda\mathcal S(x)-O(\log\Lambda)\).
For \(\deg P<\Lambda q\) and \(\norm{P}_{L^2(\mu_\Lambda)}\le1\),
expansion in normalized Legendre polynomials on a fixed interval
\(J\subset(0,\infty)\) and the lower density bound give
\[
 \sup_J|P|\le\frac{\deg P+1}{\sqrt{|J|}}\norm{P}_{L^2(J,\dd x)}
 \le\exp\{\tfrac{\Lambda}{2}\sup_J V+O(\log\Lambda)\}.
\]
Cover the positive band away from zero by short intervals and take
their lengths to zero after \(\Lambda\to\infty\) to obtain
\eqref{eq:edge-norm}. If \(a=0\), extrapolate from
\([\delta,\sqrt\delta]\) to \([0,\delta]\) using the Chebyshev
bound. The added cost in \(\Lambda^{-1}\log|P|\) is at most
\(q\operatorname{arcosh}(1+2\delta/(\sqrt\delta-\delta))
=O_q(\delta^{1/4})\). Continuity of \(V\) at zero finishes the proof.

\section{Large deviations of the late-time packet}\label{app:deviations}

\subsection{The joint limit for gamma mixtures}\label{app:joint-rate}

Set \(\tau=|t|/\beta\) and \(u=\beta E\), \(E\sim\mu_\beta\).
For the JT disk and the isolated BTZ saddle, \(n_t/\tau^2\)
converges in law to \(u\) at fixed \(\Lambda\)
\cite[Sec.~3.4]{LiSpectral}. To compare their tails as both
\(\tau\) and \(\Lambda\) grow, suppose \(u\) has law
\[
 \mu=\int\gamma_\alpha\,\pi_\Lambda(\dd\alpha),\qquad
 \dd\gamma_\alpha=\frac{u^{\alpha-1}\ee^{-u}}{\Gamma(\alpha)}\,\dd u
 \quad(\alpha\ge1),\qquad \gamma_0=\delta_0 .
\]
Here \(\pi_\Lambda\) is a probability measure on
\(\{0\}\cup[1,\infty)\). Define
\[
 L(h)=\lim_{\Lambda\to\infty}\Lambda^{-1}\log\E\ee^{hu},
 \qquad \mathcal J(y)=\sup_{h<1}\{hy-L(h)\}.
\]
Assume \(L\) is finite and differentiable for \(h<1\), with
\(L'\) strictly increasing onto \((0,\infty)\).
Then \(n_t/(\Lambda\tau^2)\) and \(u/\Lambda\) have the same
large-deviation rate at speed \(\Lambda\). For
\(R=\lceil\Lambda\tau^2 y\rceil\), along any sequence with
\(\Lambda,\tau\to\infty\),
\begin{equation}\label{eq:tail-ldp}
 -\frac1\Lambda\log
 \begin{cases}
  \pr(n_t<R),&0<y<L'(0),\\
  \pr(n_t\ge R),&y>L'(0)
 \end{cases}
 \ \longrightarrow\ \mathcal J(y),
 \qquad
 \frac{K_\beta(t)}{\Lambda\tau^2}\longrightarrow L'(0).
\end{equation}
Since \(L(h)=\phi(\beta(1-h))\), the mean coefficient is
\(L'(0)=\beta e_*\), as in section~\ref{sec:edges}. Substituting
\(s=\beta(1-h)\) in the supremum gives \(\mathcal J(y)=V(y/\beta)\)
in \eqref{eq:edge-potential}. On a smooth branch the optimizer
has \(s=s(y/\beta)\), so
\[
 \mathcal J(y)=(\beta-s)y/\beta-\phi(s)
 =\lim_{\Lambda\to\infty}\Lambda^{-1}D(\mu_s\Vert\mu_\beta).
\]

\entry{Power-law saddles}
For \(\bar y=\beta e_*>0\), consider
\[
 \frac{Z_\Lambda(s)}{Z_\Lambda(\beta)}
 =\left(\frac{\beta}{s}\right)^\nu
 \exp\!\left\{\frac{\Lambda\bar y}{p}
 \left[\left(\frac{\beta}{s}\right)^p-1\right]\right\},
 \qquad p\ge1,\quad \nu=0\ \text{or}\ \nu\ge1.
\]
Expansion gives a Poisson mixture (shape zero denotes the atom):
\[
 J\sim\operatorname{Poisson}(\Lambda\bar y/p),\qquad
 u\mid J\sim\operatorname{Gamma}(\nu+pJ,1),\qquad
 L'(h)=\frac{\bar y}{(1-h)^{p+1}} .
\]
The maximizing tilt \(h=1-(\bar y/y)^{1/(p+1)}\) gives
\begin{equation}\label{eq:edge-rate}
 \mathcal J(y)=y-\frac{p+1}{p}\bar y^{1/(p+1)}y^{p/(p+1)}
                  +\frac{\bar y}{p}.
\end{equation}
For the JT disk and the isolated BTZ saddle \(p=1\). At the same
\(\bar y\) they therefore have the same rate
\((\sqrt y-\sqrt{\bar y})^2\), despite different weights near zero.

\subsection{A tail bound from the individual chains}

Let \(g(u)=\ee^{-\ii\tau u}\) and \(P_R=1-\Pi_R\) project onto
polynomials of degree \(<R\). In the variational formula of
section~\ref{sec:edges}, using a separate polynomial for each
gamma component can only decrease \(Q_R=\pr(n_t\ge R)\):
\[
 Q_R=\inf_{\deg P<R}\norm{g-P}_\mu^2
 \ge\int\inf_{\deg P<R}\norm{g-P}_{\gamma_\alpha}^2\,
                   \pi_\Lambda(\dd\alpha)=\pr(N'\ge R).
\]

Here \(N'\) is the Krylov number measured in a component drawn
from \(\pi_\Lambda\). Squaring the Laguerre amplitudes of
section~\ref{sec:disks} at \(w=\ii t\) gives
\[
 \pr(N'=k\mid\alpha)=\frac{(\alpha)_k}{k!}
 \frac{\tau^{2k}}{(1+\tau^2)^{k+\alpha}}
 \quad(\alpha>0),\qquad
 \pr(N'=0\mid\alpha=0)=1 .
\]
With \((\alpha)_k=\Gamma(\alpha+k)/\Gamma(\alpha)\), the binomial
series gives
\[
 \E\ee^{hN'/\tau^2}
 =\int(1-h_\tau)^{-\alpha}\pi_\Lambda(\dd\alpha)
   =\E\ee^{h_\tau u},\qquad h_\tau=\tau^2(\ee^{h/\tau^2}-1).
\]
For fixed \(h<1\), \(h_\tau<1\) eventually and \(h_\tau\to h\).
Convexity makes convergence to \(L\) locally uniform. Thus for either
\(X=N'/(\Lambda\tau^2)\) or \(X=u/\Lambda\),
\[
 L_\Lambda(h):=\Lambda^{-1}\log\E\ee^{\Lambda hX}\to L(h).
\]
At \(y=L'(h)\), tilt by
\(\dd\pr_h/\dd\pr=\exp\{\Lambda(hX-L_\Lambda(h))\}\).
For \(\epsilon>0\) and small \(\delta>0\),
\[
 \limsup\Lambda^{-1}\log\pr_h(\pm(X-y)>\epsilon)
 \le L(h\pm\delta)-L(h)\mp\delta y-\delta\epsilon<0 .
\]
Undoing the tilt on \(|X-y|\le\epsilon\) gives the lower logarithmic
bound \(-\mathcal J(y)-|h|\epsilon\). For a one-sided tail of
\(X\), tilt instead to a point \(y'\) strictly inside the tail
and take \(\epsilon<|y'-y|\). After the joint limit let
\(\epsilon\downarrow0\), then \(y'\to y\). By continuity of
\(\mathcal J\) on \(y>0\), this matches the Chernoff upper bound
\(-\mathcal J(y)\) for either strict or weak inequalities.
Since \(Q_R\ge\pr(N'\ge R)\), the right tail of \(n_t\) is bounded
from below and its left tail from above on this exponential scale.

\subsection{One polynomial for the full mixture}

The reverse bounds require a single polynomial. Its overlap with
\(g\) controls \(1-Q_R=\norm{P_R g}_\mu^2\), its error controls
\(Q_R\). To approximate \(g\) below the energy cutoff \(\Lambda y\),
write \(u=|\mathbf x|^2\), \(\mathbf x\in\mathbb R^2\), and smooth
the indicator of a smaller disk, \(0<r<\sqrt y\):
\[
 H_{a,r}(u)=\frac a\pi\int_{|v|\le r\sqrt\Lambda}
                \ee^{-a|\mathbf x-v|^2}\,\dd^2v,\qquad 0\le H_{a,r}\le1.
\]
For any \(C>0\) we can fix \(a\) large enough that
\begin{equation}\label{eq:common-approx}
 \inf_{\deg P<R}\norm{gH_{a,r}-P}_\mu\le\ee^{-C\Lambda}
\end{equation}
for all sufficiently large \(\Lambda,\tau\), with no restriction
on their relative size.

\entry{Continuous spectrum}
Choose \(\dd\lambda_c=c\ee^{-cu}\dd u\) with \(r^2/y<c<1\). Since
\(\Gamma(\alpha)\ge x^{\alpha-1}\ee^{-x-1}\) for \(\alpha\ge1\)
by integrating on \([x,x+1]\), taking \(x=(1-c)u\) gives
\[
 \frac{\dd\gamma_\alpha}{\dd\lambda_c}
 \le \frac{\ee(1-c)}c(1-c)^{-\alpha}.
\]
Since \(\int(1-c)^{-\alpha}\pi_\Lambda(\dd\alpha)=\E\ee^{cu}\),
\[
 \norm{f}_{L^2(\mu|_{u>0})}
 \le\exp\{\Lambda[L(c)/2+o(1)]\}\norm{f}_{L^2(\lambda_c)} .
\]
Let \(b_k\) be the coefficients of \(gH_{a,r}\) in the orthonormal
basis \(L_k(cu)\) of \(L^2(\lambda_c)\). Insert
\(\sum_{k\ge0}L_k(cu)z^k=(1-z)^{-1}\exp[-cuz/(1-z)]\)
and integrate against the planar Gaussian
\((c/\pi)\ee^{-c|\mathbf x|^2}\dd^2\mathbf x\). This gives
\[
 \sum_{k\ge0}b_kz^k
 =\frac a\pi\int_{|v|\le r\sqrt\Lambda}\frac c{D(z)}
 \exp\!\left\{|v|^2\left[-a+a^2\frac{1-z}{D(z)}\right]\right\}\dd^2v,
 \qquad D(z)=c+(a+\ii\tau)(1-z).
\]
To gain a factor \(\rho^{-R}\le\ee^{-\lambda y\Lambda}\), take
\(\rho=\ee^{\lambda/\tau^2}\) with \(\lambda=ac\eta\),
\(0<\eta<1-r^2/(cy)\). The only zero of \(D\) lies outside
\(|z|\le\rho\) for large \(\tau\), since
\[
 \Delta=|c+a+\ii\tau|^2-\rho^2|a+\ii\tau|^2
 \longrightarrow c^2+2ac-2\lambda>0.
\]
The map \(w=(1-z)/D(z)\) takes \(|z|\le\rho\) to the disk
\(|1-(a+c+\ii\tau)w|\le\rho|1-(a+\ii\tau)w|\).
Completing the square gives
\[
 B_\rho=-a+a^2\max\Re w
 =-a+a^2\frac{c+a(1-\rho^2)+\rho c}{\Delta}.
\]
The angular mean of \(|D|^{-2}\) on the circle is \(1/\Delta\).
Using this mean instead of the maximum avoids a prefactor growing
with \(\tau\). Parseval's identity thus gives
\[
 M_\rho=\left(\sum_{k\ge0}\rho^{2k}|b_k|^2\right)^{1/2}
 \le\frac{car^2\Lambda}{\sqrt\Delta}
     \exp\{\Lambda r^2\max(B_\rho,0)\}.
\]

\entry{Atom at zero}
Truncation at \(P_0=\sum_{k<R}b_kL_k(cu)\) costs at most
\(\rho^{-R}M_\rho\) in \(L^2(\lambda_c)\), which does not control
the atom in the BTZ spectrum. Set
\[
 b=H_{a,r}(0)-P_0(0),\qquad
 P=P_0+\frac bR\sum_{k<R}L_k(cu).
\]
Since \(L_k(0)=1\), \(P(0)=H_{a,r}(0)\). Evaluating the generating
function at \(z=1\) gives \(\sum_k b_k=H_{a,r}(0)\), so
orthonormality and Cauchy--Schwarz yield
\[
 \norm{P-P_0}_{L^2(\lambda_c)}
 =\frac{|\sum_{k\ge R} b_k|}{\sqrt R}
 \le\frac{\rho^{-R}M_\rho}{\sqrt{R(1-\rho^{-2})}},\qquad
 R(1-\rho^{-2})\sim 2\lambda y\Lambda .
\]
Combining both errors in the mixture norm gives
\[
 \limsup_{\Lambda,\tau\to\infty}
 \frac1\Lambda\log\norm{gH_{a,r}-P}_\mu
 \le\frac{L(c)}2-\lambda y+
 r^2\max\left(0,\frac{a(2\lambda-c^2)}{c^2+2ac-2\lambda}\right).
\]
Dividing the right side by \(a\) and sending \(a\to\infty\) gives
\(\eta[-cy+r^2/(1-\eta)]<0\), proving \eqref{eq:common-approx}.

\subsection{Matching the two tail rates}

For \(0<\epsilon<r\) put \(y_-=(r-\epsilon)^2\). A Gaussian
displacement of length below \(\epsilon\sqrt\Lambda\) keeps
every point with \(u\le\Lambda y_-\) inside the cutoff. Hence
\(H_{a,r}\ge1-\ee^{-a\Lambda\epsilon^2}\) there.

For \(0<y<L'(0)\) put \(M=\int H_{a,r}\,\dd\mu\). Using the
trial polynomial of \eqref{eq:common-approx} and \(H_{a,r}^2\le H_{a,r}\),
\[
 \sqrt{1-Q_R}\ge\frac{|\langle P,g\rangle|}{\norm{P}_\mu}
 \ge\frac{M-\ee^{-C\Lambda}}{\sqrt M+\ee^{-C\Lambda}},
 \qquad
 M\ge(1-\ee^{-a\Lambda\epsilon^2})
       \pr(u/\Lambda\le y_-).
\]
Choose \(C>\mathcal J(y_-)\). Then
\(\ee^{-C\Lambda}=o(M)\), so the first inequality gives
\(1-Q_R\ge(1-o(1))M\). Taking \(y_-\uparrow y\)
after the joint limit yields the matching left-tail bound.

For \(y>L'(0)\) choose \(y_->L'(0)\). Then
\[
 \sqrt{Q_R}\le\norm{1-H_{a,r}}_\mu+\ee^{-C\Lambda}
 \le\sqrt{\pr(u/\Lambda>y_-)}
      +\ee^{-a\Lambda\epsilon^2}+\ee^{-C\Lambda}.
\]
Choose \(C\) and then \(a\) so that \eqref{eq:common-approx} holds
and \(\min(C,a\epsilon^2)>\mathcal J(y_-)/2\).
Sending \(y_-\uparrow y\) gives the matching
right-tail bound.

These tails give the full large-deviation principle on \([0,\infty)\).
Indeed, \(\mathcal J\) increases strictly away from its minimum
at \(L'(0)\), so subtracting nested tails gives the interval
bounds on either side. Neighborhoods of the minimum have probability
tending to one, and \(\mathcal J(0)=\lim_{y\downarrow0}\mathcal J(y)\)
by convexity and lower semicontinuity. Since \(\mathcal J(y)\to\infty\)
as \(y\to\infty\), the right tail gives exponential tightness.

\subsection{Convergence of the mean}

The large-deviation principle controls bounded observables.
To sum the tails of \(n_t\), take \(0<\delta<1\).
For any \(u\ge0\) with \(\E\ee^{\delta u}<\infty\), the vector
\(\Pi_j\ee^{-wu}\) in the spectral representation vanishes to
order at least \(j\) at \(w=0\) by \eqref{eq:zeros}. Its squared
norm is at most \(\E\ee^{\delta u}\) for \(\Re w>-\delta/2\).
Schwarz's lemma in \(w/(w+\delta)\), evaluated at \(w=\ii\tau\),
therefore gives \cite[Sec.~2.2]{LiSpectral}
\begin{equation}\label{eq:half-plane-tail}
 Q_j\le \E\ee^{\delta u}
       \left(\frac{\tau^2}{\tau^2+\delta^2}\right)^j .
\end{equation}
For \(R=\lceil\Lambda\tau^2y\rceil\) the geometric sum satisfies
\[
 \frac1{\Lambda\tau^2}\sum_{j\ge R}Q_j
 \le\frac{1+\delta^2/\tau^2}{\Lambda\delta^2}
 \E\ee^{\delta u}\,(1+\delta^2/\tau^2)^{-R}
 =\exp\{\Lambda[L(\delta)-\delta^2y+o(1)]\}.
\]
For fixed \(y>\max\{L'(0),L(\delta)/\delta^2\}\) this decays
exponentially. The remaining sum is the mean of
\(\min(n_t,R-1)/(\Lambda\tau^2)\), which tends to \(L'(0)\)
by concentration and boundedness. This proves the mean limit
in \eqref{eq:tail-ldp}.

\section{Modular evolution and entanglement spectra}\label{app:modular}\label{sec:modular}
\subsection{Growth coefficients from the R\'enyi curve}\label{app:mod-coefficients}

On the support of a regulated reduced state \(\rho\), take
\(H_{\rm mod}=-\log\rho\), \(R(z)=\Tr\rho^z\).
The canonical purification is the TFD \eqref{eq:TFD} at
\(\beta=1\). In the eigenbasis \(\rho\ket j=p_j\ket j\),
\begin{equation}\label{eq:mod-evolution}
 \begin{gathered}
  \ket{\Omega(u)}=\ee^{-\ii uH_{{\rm mod},R}}\ket{\Omega(0)}
  =\sum_j p_j^{1/2+\ii u}\ket{\bar j}_L\ket{j}_R,\\
  \langle\Omega(0)|\Omega(u)\rangle=R(1+\ii u).
 \end{gathered}
\end{equation}
The difference of the two modular Hamiltonians would annihilate
the state. For one-sided evolution the spectral measure and the
potential \eqref{eq:thermal-potential} are
\[
 \mu=\sum_j p_j\delta_{-\log p_j},\qquad
 \Phi_\Lambda(\alpha)=\frac{\log R_\Lambda(\alpha)}{\Lambda}
 =\frac{1-\alpha}{\Lambda}S_\alpha ,
\]
where \(S_\alpha\) is the R\'enyi entropy of order \(\alpha\).
The exact trace on a real interval determines the return amplitude
by analytic continuation. Its leading logarithm fixes the disks,
but need not determine whether \eqref{eq:echo} holds.

Assume locally uniform holomorphic convergence of \(\Phi_\Lambda\) to \(\Phi\)
near each compact interval of \(\alpha>0\), with \(\Phi''>0\).
The limiting scaled modular energy \(Y(\alpha)=-\Phi'(\alpha)\)
is assumed to satisfy
\begin{equation}\label{eq:mod-endpoints}
 Y(0+)=\infty,\qquad Y(\infty)=m<\infty,\qquad
 \int_1^\infty\sqrt{Y(\alpha)-m}\,\dd\alpha=\infty .
\end{equation}
After subtracting \(m\), \eqref{eq:edge-cold} ensures that regular
disks reach every fixed modular time.
For each compact \(J\subset(0,\infty)\) and \(0<\epsilon<T\)
we further require constants \(C,c>0\) such that
\begin{equation}\label{eq:mod-separation}
 \sup_{\alpha\in J,\ \epsilon\le |u|\le T}
 \frac{|R_\Lambda(\alpha+\ii u)|}{R_\Lambda(\alpha)}
 \le C\ee^{-c\Lambda} .
\end{equation}
To verify \eqref{eq:echo}, put
\(\alpha=(s_v+s_w)/2\), \(u=\Im(w-v)\) in \eqref{eq:overlap}:
\[
 |\langle\psi_v|\psi_w\rangle|=
 \frac{|R_\Lambda(\alpha+\ii u)|}{R_\Lambda(\alpha)}
 \frac{R_\Lambda(\alpha)}{\sqrt{R_\Lambda(s_v)R_\Lambda(s_w)}} .
\]
Both factors are at most one. The first is exponentially small
for separated times, the second for separated real indices by
strict convexity of \(\Phi\).

At \(\alpha=1\), differentiation gives the von Neumann entropy
\(S_1=-\Lambda\Phi_\Lambda'(1)\) and capacity of entanglement
\(C_{\rm ent}=\Var_\rho(H_{\rm mod})=\Lambda\Phi_\Lambda''(1)\).
For the min-entropy \(S_\infty=-\log p_{\max}\), use
\[
 p_{\max}^\alpha\le R_\Lambda(\alpha)\le p_{\max}^{\alpha-1}
 \quad\Longrightarrow\quad
 -\frac{\Phi_\Lambda(\alpha)}{\alpha}\le
 \frac{S_\infty}{\Lambda}\le
 -\frac{\Phi_\Lambda(\alpha)}{\alpha-1},\qquad \alpha>1.
\]
Taking \(\Lambda\to\infty\) and then \(\alpha\to\infty\) squeezes
both bounds to \(m\), since \(-\Phi'(\alpha)\to m\).

Let \(K_{\rm mod}(u)=\E n_u\) for the measured Krylov number \(n_u\).
At fixed \(u\), \eqref{eq:convergence} gives
\(k(u)=\lim_{\Lambda\to\infty}K_{\rm mod}(u)/\Lambda=j(\ii u)\).
The small-orbit limit of \eqref{eq:clock} and the large-orbit law
of section~\ref{sec:edges} with \(e_*=Y(1)-m\) now give
\begin{equation}\label{eq:mod-coeff}
 \begin{aligned}
 c_0&=\lim_{u\to0}k(u)/u^2=\Phi''(1)
 =\lim_{\Lambda\to\infty}\frac{C_{\rm ent}}{\Lambda},\\
 c_\infty&=\lim_{|u|\to\infty}k(u)/u^2=Y(1)-m
 =\lim_{\Lambda\to\infty}\frac{S_1-S_\infty}{\Lambda}.
 \end{aligned}
\end{equation}
In particular \(c_0-c_\infty=m\) precisely when
\(C_{\rm ent}=S_1+o(\Lambda)\).

\subsection{Late times at fixed regulator}\label{app:mod-fixed}

Reversing the limits removes the quadratic term, even at infinite
rank. Suppose \(R(1-a)<\infty\) for some \(0<a<1\). Truncating
\eqref{eq:mod-evolution} at \(j=L\) costs squared norm
\(\sum_{j>L}p_j\), uniformly in \(u\), so the orbit has compact
closure. It lies in the cyclic space (appendix~\ref{app:area}),
where \(\Pi_r\to0\) strongly. Convergence is uniform on the closure:
\[
 Q_r(u)=\pr(n_u\ge r)=\norm{\Pi_r\ket{\Omega(u)}}^2,\qquad
 \lim_{r\to\infty}\sup_u Q_r(u)=0 .
\]
For the unbounded mean, shift to \(y=H_{\rm mod}-S_\infty\ge0\),
with \(M_a=\langle\ee^{ay}\rangle=\ee^{-aS_\infty}R(1-a)\).
Equation~\eqref{eq:half-plane-tail} and the tail sum give, for \(u\ne0\),
\begin{equation}\label{eq:mod-half}
 Q_r(u)\le M_a(1+a^2/u^2)^{-r},\qquad
 \frac{K_{\rm mod}(u)}{u^2}
 =\int_0^\infty Q_{\lfloor vu^2\rfloor+1}(u)\,\dd v .
\end{equation}
For \(v>0\) and \(|u|\ge1\) the integrand is bounded by
\(M_a(1+a^2/u^2)^{-vu^2}\le M_a(1+a^2)^{-v}\) and tends to zero.
Dominated convergence gives \(K_{\rm mod}(u)/u^2\to0\).

\subsection{The vacuum ball on the Einstein branch}\label{app:mod-ball}

For a CFT vacuum reduced to a ball, the conformal map to
hyperbolic space turns modular evolution into thermal evolution
\cite{CHM}. The black hole inverse temperature is then
\(\alpha\) times its value at \(\alpha=1\).
Take \(\Lambda\) to be the leading contribution to \(S_1\). In
spacetime dimension \(d>2\), let \(x\) be the horizon radius
in AdS units and \(x_0\) its zero-temperature limit.
On the Einstein branch \cite{Hung},
\begin{equation}\label{eq:mod-ball}
 x(z)=\frac{1}{dz}+\sqrt{x_0^2+\frac{1}{d^2z^2}},\qquad
 x_0=\sqrt{1-\frac2d},\qquad
 \Phi(z)=\frac z2\big[x(z)^d+x(z)^{d-2}-2\big].
\end{equation}
We assume that this branch dominates for all positive indices;
a transition to a hairy black hole can change the R\'enyi
curve \cite{BMM}. The radius satisfies \(dz(x^2-x_0^2)=2x\).
Differentiating \eqref{eq:mod-ball} with this constraint yields
\[
 Y(\alpha)=1+\tfrac{d-1}{2}g(x(\alpha)),\qquad
 g(x)=x^d-x^{d-2},\qquad g'(x)=d x^{d-3}(x^2-x_0^2).
\]
Thus \(Y(0+)=\infty\) and \(\Phi''>0\). Using \(x(1)=1\),
\(x'(1)=-1/(d-1)\) and \(x(\alpha)-x_0\sim1/(d\alpha)\) gives
\[
 Y(1)=\Phi''(1)=1,\qquad
 m=1-\frac{d-1}{d}x_0^{d-2},\qquad
 Y(\alpha)-m\sim\frac{1-m}{2\alpha^2}.
\]
The cold-end integral in \eqref{eq:mod-endpoints} therefore
diverges logarithmically. Subject to \eqref{eq:mod-separation},
\begin{equation}\label{eq:mod-ball-result}
 c_0=1,\qquad c_\infty=\frac{d-1}{d}x_0^{d-2},\qquad
 c_0-c_\infty=\lim_{\Lambda\to\infty}\frac{S_\infty}{\Lambda}.
\end{equation}
For \(d=2\), \(\Phi(z)=(z^{-1}-z)/2\) gives \(c_0=1\), \(c_\infty=1/2\).

\subsection{A Fisher-zero criterion for suppressed returns}\label{app:ball-representation}

For the ball, \eqref{eq:mod-separation} follows if \(R_\Lambda\)
has \(o(\Lambda)\) zeros, counted with multiplicity, on every
compact subset of \(\Re z>0\). No choice of dominant saddle at
complex temperature is needed.

\entry{Trace bound}
Suppose \(\Phi\) extends holomorphically to the right half-plane,
as in \eqref{eq:mod-ball}. Put \(v_\Lambda=\Lambda^{-1}\log|R_\Lambda|\).
The functions \(v_\Lambda\) are subharmonic, bounded above locally
uniformly by \(\Phi_\Lambda(\Re z)\), with \(v_\Lambda(1)=0\).
By subharmonic compactness every subsequence has a further
\(L^1_{\rm loc}\) limit \(v\). The zero count implies
\[
 \Delta v_\Lambda=\frac{2\pi}{\Lambda}
 \sum_{\zeta:R_\Lambda(\zeta)=0}
 \operatorname{ord}_\zeta(R_\Lambda)\,\delta_\zeta
 \longrightarrow0 .
\]
Thus \(v\) is harmonic. Local holomorphic convergence identifies
it with \(\Re\Phi\) near the positive axis and hence throughout
the half-plane. Uniqueness gives \(L^1_{\rm loc}\) convergence
of the full sequence.
For any compact \(J\) with closed \(r\)-neighborhood \(J_r\) in that domain,
the submean inequality gives
\[
 \sup_J(v_\Lambda-\Re\Phi)
 \le \frac{\|v_\Lambda-\Re\Phi\|_{L^1(J_r)}}{\pi r^2}=o(1).
\]

\entry{Strict decay for the ball}
To bound \(\Phi(\alpha)-\Re\Phi(\alpha+\ii u)\), remove the affine
terms of \eqref{eq:mod-ball}. For \(d>2\) let \(s_0=x_0^{d-1}\),
\(\kappa=(1-m)/2\) and \(\Psi(z)=\Phi(z)+mz-s_0\). Then
\begin{equation}\label{eq:mod-laplace}
 \Psi(z)=\int_0^\infty \ee^{-zy}h(y)\,\dd y,\qquad h(y)\ge\kappa .
\end{equation}
To prove this, write \(b=(dx_0)^{-1}\), so that
\(x-x_0=1/(dz)+x_0(\sqrt{1+b^2/z^2}-1)\). Expand the exponential of
\[
 \frac12\log(1+b^2/z^2)
 =\int_0^\infty\ee^{-zy}\frac{1-\cos by}{y}\,\dd y .
\]
All nonconstant terms are Laplace transforms of convolutions of
nonnegative densities. Thus \(x-x_0\) has Laplace density at least
\(1/d\). By the formula for \(Y\),
\(-\Psi'=\tfrac{d-1}{2}[g(x)-g(x_0)]\).
From \(g'\), the polynomial \(g(x_0+v)-g(x_0)\) has nonnegative coefficients
and starts at \(d x_0^{d-2}v^2\). Convolving the lower bound
\(1/d\) with itself gives \(y/d^2\), so the Laplace density
of \(-\Psi'\) is at least
\(\tfrac{d-1}{2}d x_0^{d-2}y/d^2=\kappa y\). Integrating from
infinity gives \eqref{eq:mod-laplace}, since \(\Psi(+\infty)=0\).
In particular,
\[
 \Phi(\alpha)-\Re\Phi(\alpha+\ii u)
 =\int_0^\infty \ee^{-\alpha y}(1-\cos uy)h(y)\,\dd y
 \ge \frac{\kappa u^2}{\alpha(\alpha^2+u^2)},
\]
and for \(d=2\) the same inequality follows directly from
\(\Phi(z)=(z^{-1}-z)/2\). The submean bound thus yields
\begin{equation}\label{eq:mod-echo-bound}
 \frac1\Lambda\log\frac{|R_\Lambda(\alpha+\ii u)|}{R_\Lambda(\alpha)}
 \le -\frac{(1-m)u^2}{2\alpha(\alpha^2+u^2)}+o(1)
\end{equation}
locally uniformly for \(\alpha>0\) and real \(u\), proving
\eqref{eq:mod-separation}.

\subsection{Near returns at fixed distinct gaps}\label{app:common-gaps}

Changing only the multiplicities of a finite spectrum can invalidate
\eqref{eq:mod-separation} without changing the distinct modular gaps
or the leading R\'enyi curve. Both spectra below have
\(\log R_\Lambda=\Lambda\Phi+O(\ee^{-c_J\Lambda})\) near every
compact interval \(J\subset(0,\infty)\), with \(\Phi\) given
by \eqref{eq:mod-ball} for \(d>2\). The first satisfies
\eqref{eq:mod-separation}. In the second, the weight concentrates
on a sublattice of spacing \(H\), giving near returns at multiples
of \(2\pi/H\) and
\begin{equation}\label{eq:mod-sparse}
 \lim_{|u|\to\infty}\limsup_{\Lambda\to\infty}
 \frac{K_{\rm mod}(u)}{\Lambda u^2}=0 .
\end{equation}

\entry{Common mesh}
The reference measure and its Laplace transform are
\begin{equation}
 \begin{aligned}
 \dd\nu_\Lambda&=\ee^{\Lambda s_0}
 [\delta_0(\dd y)+J_\Lambda(y)\,\dd y],\qquad
 J_\Lambda=\sum_{n\ge1}\frac{\Lambda^n}{n!}h^{*n},\\
 A_\Lambda(z)&=\ee^{\Lambda[s_0+\Psi(z)]},\qquad
 A_\Lambda(z)/A_\Lambda(1)^z=\ee^{\Lambda\Phi(z)} .
 \end{aligned}
\end{equation}
Take \(0<c<s_0\), \(H>0\), \(\ell=H/\lceil\ee^{c\Lambda}\rceil\).
For each spectrum use all nodes \(y_j=j\ell\le\Lambda^2\),
\(j\ge0\), with positive integer multiplicities \(d_j\).
The Schmidt probabilities are \(p_j=\ee^{-y_j}/Z(1)\), repeated
\(d_j\) times. In these shifted energies,
\[
 Z(z)=\sum_j d_j\ee^{-zy_j},\qquad
 R_\Lambda(z)=Z(z)/Z(1)^z,\qquad S_\infty=\log Z(1).
\]
Both rays therefore have the same least exact period \(2\pi/\ell\).

\entry{Fine spectrum}
Round the mass of each cell
\([y_j,y_j+\ell)\) to the nearest positive integer. Uniformly
on compact subsets of \(\alpha=\Re z>0\), the cell, rounding and
truncation errors obey
\[
 \frac{|Z(z)-A_\Lambda(z)|}{A_\Lambda(\alpha)}
 \lesssim \ell+\ell^{-1}\ee^{-\Lambda s_0}
 +\ee^{-\alpha\Lambda^2/2}
 \frac{A_\Lambda(\alpha/2)}{A_\Lambda(\alpha)} .
\]
The three terms come from \(|\ee^{z(y-y_j)}-1|\), the geometric
sum of the rounding errors and the discarded tail. All are
exponentially small. Around each compact interval
on the positive real axis, choose a complex neighborhood so narrow that
\(\Psi(\alpha)-\Re\Psi(z)\) is smaller than the error exponent.
This gives exponentially accurate relative convergence there.
For \(\epsilon\le|\Im z|\le T\), \eqref{eq:mod-laplace} makes
\(|A_\Lambda(z)|/A_\Lambda(\alpha)\) exponentially small.
The same error bound then gives \eqref{eq:mod-separation}.

\entry{Coarse sublattice}
On \(H\mathbb Z\), round the mass \(\ee^{\Lambda s_0}\)
at zero and the samples \(\ee^{\Lambda s_0}H J_\Lambda(jH)\)
for \(j\ge1\). Give every remaining fine node one state.
Sampling now produces shifted copies of the transform at
\(z_k=z+2\pi\ii k/H\). To estimate their sum we subtract the
endpoint value of the density before applying Poisson summation.
Since \(\Psi(z)=\kappa/z+O(z^{-2})\) at infinity,
\(J_\Lambda(0)=\Lambda\kappa\). Before rounding and cutting off,
Poisson summation gives
\begin{align}
 \frac{Z_{\rm coarse}^{\rm ideal}(z)}{\ee^{\Lambda s_0}}
 &=\ee^{\Lambda\Psi(z)}
 +\Lambda\kappa\left(\frac{H}{\ee^{Hz}-1}-\frac1z\right)
 \notag\\[-2pt]
 &\quad+\sum_{k\ne0}
 \left(\ee^{\Lambda\Psi(z_k)}-1-\frac{\Lambda\kappa}{z_k}\right).
\end{align}
Indeed, sum \(\ee^{-zy}(J_\Lambda(y)-J_\Lambda(0))\) extended
by zero to \(y<0\). It is continuous, with exponential decay after
tilting, by the convolution series above. Its Fourier coefficients
are absolutely summable: the summands are bounded by
\(C(\Lambda+\Lambda^2)|z_k|^{-2}
\exp[\Lambda\max(0,\Re\Psi(z_k))]\).
By \eqref{eq:mod-laplace}, \(\Re\Psi(z)\) exceeds all
\(\max(0,\Re\Psi(z_k))\), \(k\ne0\), by a uniform positive margin
near each compact positive interval. Thus the shifted copies
are exponentially small relative to the leading term. The added
nodes and rounding cost \(O(\ell^{-1})\) in absolute value.
As before, the discarded tail is bounded by the trace at
\(\alpha/2\) times \(\ee^{-\alpha\Lambda^2/2}\). The two log traces
therefore agree to exponential accuracy, as do their derivatives
on a smaller neighborhood.

\entry{Near returns}
In the second spectrum put \(u'=u\bmod(2\pi/H)\).
Only nodes outside \(H\mathbb Z\)
can spoil the return up to phase:
\[
 \inf_{\varphi}\|\Omega(u)-\ee^{\ii\varphi}\Omega(u')\|^2
 \le 4\sum_{y_j\notin H\mathbb Z}d_jp_j
 =O(\ee^{-(s_0-c)\Lambda}).
\]
To pass to the unbounded Krylov number, cap it at \(C\Lambda\).
For fixed \(0<a<1\), the trace estimate at \(1-a\) gives
\(M_a\le\ee^{C_a\Lambda}\). Thus for \(|u|\le T\) and
sufficiently large \(C=C(T)\), \eqref{eq:mod-half} gives
\[
 \E(n_u-C\Lambda)_+
 \le \ee^{C_a\Lambda}\sum_{r>C\Lambda}(1+a^2/T^2)^{-r}
 =o(1).
\]
The capped means differ by at most \(2C\Lambda\) times the norm
error. Thus \(K_{\rm mod}(u)=K_{\rm mod}(u')+o(1)\) at each fixed
\(u\). Applying the same cap with \(T=2\pi/H\) gives
\(K_{\rm mod}(u')=O(\Lambda)\) uniformly in \(u'\), proving
\eqref{eq:mod-sparse}.

\subsection{Packet splitting under bounded modulation}\label{app:mod-split}

A bounded modulation can give an extensive deficit at a
return without changing the late-time quadratic coefficient.
Multiply the fine law \(\mu_\Lambda\) by \(W(\Delta y)\) and
normalize, with \(\Delta>0\) and \(W>0\) continuous and
\(2\pi\)-periodic. Denote the original and modified scaled
complexities by \(k_0\) and \(k_W\) in the limit.

Before modulation impose a floor \(\lceil\ee^{\epsilon\Lambda}\rceil\)
on the fine multiplicities, \(0<\epsilon<s_0-c\). This costs
\(O(\ell^{-1}\ee^{\epsilon\Lambda})\) in the trace on compact
subsets of \(\Re z>0\) and makes the relative rounding error
after modulation uniformly \(o(1)\). By \eqref{eq:mod-separation}
all nonconstant Fourier moments of \(\Delta y\bmod 2\pi\) vanish
in the unmodulated limit, leaving \(\dd\omega=\dd\theta/(2\pi)\).

Each mode shifts \(g_u(y)=\ee^{-\ii uy}\) to \(g_{u+j\Delta}\).
Put \(w_0=\int W\,\dd\omega\) and
\(J_x=\{j\in\mathbb Z:k_0(u+j\Delta)<x\}\).
The limiting scaled position \(X_u\) has tail
\begin{equation}\label{eq:mod-detour}
 \pr(X_u\ge x)=\frac1{w_0}\min_{b_j}
 \int W(\theta)\left|1-\sum_{j\in J_x}b_j\ee^{-\ii j\theta}\right|^2
 \dd\omega .
\end{equation}
Let \(P\) project onto polynomials of degree
\(<\lceil\Lambda x\rceil\) in the original \(L^2(\mu_\Lambda)\).
Away from the values \(k_0(u+j\Delta)\), this projection
separates the shifted packets by \eqref{eq:convergence}:
\[
 P g_{u+j\Delta}=\mathbf1_{J_x}(j)g_{u+j\Delta}+o(1).
\]
The set \(J_x\) is finite since \(k_0(u)\to\infty\) as
\(|u|\to\infty\). If \(B\) is the minimizing sum in
\eqref{eq:mod-detour}, then \(p=P[g_u B(\Delta y)]=g_u B(\Delta y)+o(1)\).
The normal equations read
\[
 \int W(1-B)\ee^{\ii j\theta}\,\dd\omega=0\quad(j\in J_x).
\]
Thus the Fej\'er sums of \(W(1-B)\) contain only modes outside
\(J_x\). Applying \(P\) to each finite sum times \(g_u\) and
using uniform approximation gives \(P[W(\Delta y)(g_u-p)]=o(1)\).
On the polynomial subspace \(P W(\Delta y)P\ge(\min W)P\),
so \(p\) differs from the weighted projection by \(o(1)\).
Haar convergence now gives \eqref{eq:mod-detour}.

At a jump use the left limit, as prescribed by the strict
inequality in \(J_x\). The original best polynomial bounds
the new tails by \((1+o(1))\max W/\min W\) times the old ones,
so uniform integrability gives \(k_W(u)=\E X_u\).

\entry{A single echo}
Take \(W(\theta)=1+\eta\cos\theta\), \(0<\eta<1\).
Before the final rounding the shifted trace is
\[
 Z_W(z)=Z(z)+\tfrac{\eta}{2}
              [Z(z+\ii\Delta)+Z(z-\ii\Delta)] .
\]
Near any compact positive interval, the shifted terms and the
\(O(\ell^{-1})\) rounding error are exponentially small relative
to \(Z(z)\) by \eqref{eq:mod-laplace} and the fine-mesh estimate.
Thus \eqref{eq:center}--\eqref{eq:map} give the same limiting
disks and \(I_{Z_W}(\Delta)/\Lambda\to k_0(\Delta)\).
At \(u=\Delta\), \(J_x=\{-1\}\) for \(0<x<k_0(\Delta)\).
The minimizing coefficient is \(b_{-1}=\eta/2\); above \(k_0(\Delta)\)
the constant mode gives zero error. Thus
\begin{equation}\label{eq:mod-split}
 \frac{n_\Delta}{\Lambda}\ \Longrightarrow\
 \frac{\eta^2}{4}\delta_0+
 \left(1-\frac{\eta^2}{4}\right)\delta_{k_0(\Delta)} .
\end{equation}
The atom at zero accounts for exactly the return probability:
\(\left|\int W(\theta)\ee^{-\ii\theta}\,\dd\omega\right|^2=\eta^2/4\).
Taking the mean and subtracting it from the unchanged action gives
\begin{equation}\label{eq:mod-echo-deficit}
 k_W(\Delta)=\left(1-\frac{\eta^2}{4}\right)k_0(\Delta),
 \qquad
 \lim_{\Lambda\to\infty}\frac{\mathcal D_\Lambda(\ii\Delta)}{\Lambda}
 =\frac{\eta^2}{4}\,k_0(\Delta).
\end{equation}

\entry{Late-time delays}

For general \(W\) and \(x>k_0(u)\), \(0\in J_x\), so
\eqref{eq:mod-detour} gives \(0\le X_u\le k_0(u)\).
For \(u>0\) measure the delay in units of \(\Delta\) by setting
\(D_u=(u-k_0^{-1}(X_u))/\Delta\), using the increasing positive-time
branch. Factor \(W=|O|^2\) on the circle by
\[
 O(z)=\exp\!\left[\frac12\int
 \frac{\ee^{\ii\theta}+z}{\ee^{\ii\theta}-z}
 \log W(\theta)\,\dd\omega\right]=\sum_{j\ge0}a_j z^j.
\]
For noninteger \(s>0\) and \(u>s\Delta\), the event \(D_u>s\)
is \(X_u<k_0(u-s\Delta)\). By evenness and monotonicity on the
positive branch, the indices below this threshold are \(j=-l\)
with \(s<l<2u/\Delta-s\). Multiplication by \(O\) converts
the weighted approximation in \eqref{eq:mod-detour} into the
projection of \(O\) onto the span of \(z^l O\) in \(L^2(\dd\omega)\).
As \(u\to\infty\) these spaces increase to a dense subspace of
\(z^{\lfloor s\rfloor+1}H^2\), since \(O,1/O\) are bounded analytic.
The squared norm of the projection therefore gives
\[
 \lim_{u\to\infty}\pr(D_u>s)=\frac{\sum_{j>s}|a_j|^2}{w_0}.
\]
Since \(\sum_j|a_j|^2=w_0\), the delays are tight. The quadratic
asymptote of \(k_0\) then gives \(X_u/k_0(u)\to1\) in probability
and, by boundedness, in mean. Thus \(k_W(u)/k_0(u)\to1\):
the extensive deficit at the echo does not change \(c_\infty\).

\section{A variational principle for the harmonic disk}\label{app:replicas}

\subsection{An antisymmetric test of the first Krylov sites}\label{app:rep-marginal}

To select the orbit of section~\ref{sec:realpol} without imposing
parallel transport, take \(R\ge2\) copies and at least \(R\)
distinct occupied energies. On each copy an auxiliary clock
records the Taylor order of the preparation:
\[
 \ket{\Xi}=\sum_{k\ge0}\ket{k}_C\ket{\chi_k},\qquad
 \chi(z)=\sum_{k\ge0}\ket{\chi_k}z^k=b(z)V_\Lambda(f(z)).
\]
The common time shift \(f\) and scalar source \(b\) are analytic
on a neighborhood of \(\overline{\D}\), with \(f(0)=0\) and
\(s=\beta+2\Re f(\ee^{\ii\theta})\) in the convergence interval.
Fix the clock phase by \(r=f'(0)>0\); neither \(r\) nor the image
of \(f\) is prescribed. Fourier expansion and Parseval's identity
with \eqref{eq:thermal-norm} give the constraints
\[
 \av{s}=\beta,\qquad \av{s\ee^{-\ii\theta}}=r,\qquad
 \|\Xi\|^2=\av{|b|^2Z_\Lambda(s)/Z_\Lambda(\beta)}=1 .
\]

Measure the total clock number \(Q=\sum_{i=1}^R N_{C,i}\)
and project the systems onto their antisymmetric subspace.
If \(U_\pi\) permutes the systems, then
\[
 \Pi_-=\frac1{R!}\sum_{\pi\in S_R}\operatorname{sgn}(\pi)U_\pi,
 \qquad
 \left\|\Pi_-\bigotimes_{j=1}^R\ket{\chi_{k_j}}\right\|^2
 =\frac1{R!}\det[\langle\chi_{k_i}|\chi_{k_j}\rangle]_{i,j=1}^R .
\]
Repeated readings give equal rows. At the minimum
\(Q_0=0+\cdots+(R-1)=R(R-1)/2\), the \(R!\) permutations give
orthogonal clock records, canceling the factor \(1/R!\). Thus
\begin{align}
 p_R&=\pr(\Pi_-=1,\ Q=Q_0)
 =\det[\langle\chi_i|\chi_j\rangle]_{0\le i,j<R}\notag\\
 &=\frac{\det[\langle H^{i+j}\rangle_\beta]_{0\le i,j<R}}
 {\prod_{k=0}^{R-1}(k!)^2}\,
 |b(0)|^{2R}r^{R(R-1)} .\label{eq:rep-prob}
\end{align}
The factorization follows from the triangular expansion
\(\ket{\chi_k}=[b(0)(-rH)^k/k!+\text{lower powers}]\ket{\Omega_\beta}\).
Since the Gram eigenvalues sum to \(\sum_{k<R}\|\chi_k\|^2\le1\),
their product satisfies \(p_R\le R^{-R}\).

On success the distinct clock records carry the permutation signs.
Up to phase the normalized state is
\[
 (\ket{0}\wedge\cdots\wedge\ket{R-1})_C
 \otimes(\ket{K_0}\wedge\cdots\wedge\ket{K_{R-1}})_{\rm sys},
\]
with normalized wedges, since triangularity fixes the system span.
The one-system marginal is the uniform mixture in
\eqref{eq:filled-disk}, independently of the choice of \(b,f\)
whenever \(p_R>0\). It also determines the Krylov tail:
\[
 Q_R(t)=\pr(n_t\ge R)
 =1-R\bra{\psi_{\ii t}}\rho_R^{\rm out}\ket{\psi_{\ii t}}.
\]

\subsection{The optimal source and its entropy cost}

At fixed \(f\), maximizing \eqref{eq:rep-prob} amounts to
maximizing \(|b(0)|\) subject to the boundary normalization.
For the thermal measures of section~\ref{sec:thermgeom}, put
\(E_s=\langle H\rangle_s\). Their relative entropy is
\[
 D(\mu_\beta\Vert\mu_s)
 =\int\log\frac{\dd\mu_\beta}{\dd\mu_s}\,\dd\mu_\beta
 =(s-\beta)E_\beta+\log[Z_\Lambda(s)/Z_\Lambda(\beta)].
\]
Since \(\av{s}=\beta\), Jensen's formula and concavity of the
logarithm give
\[
 \begin{aligned}
 \log|b(0)|^2+\av{D(\mu_\beta\Vert\mu_s)}
 &\le\av{\log\!\left(|b|^2Z_\Lambda(s)/Z_\Lambda(\beta)\right)}\\
 &\le\log\|\Xi\|^2=0 .
 \end{aligned}
\]
The first inequality is saturated for a
zero-free \(b\) in the disk; the second requires
\(|b|^2=Z_\Lambda(\beta)/Z_\Lambda(s)\) on the circle. These
conditions give \(b=1/a\) up to a phase, recovering the
holomorphic normalization in \eqref{eq:gauge}.
Dropping terms independent of \(f\) from \(-R^{-1}\log p_R\) leaves
\begin{equation}\label{eq:rep-cost}
 \mathcal F(s)=\av{D(\mu_\beta\Vert\mu_s)}
 -(R-1)\log(r/r_0),
\end{equation}
where \(r_0\) is a time unit. The logarithm originates in the
factor \(r^{2Q_0}\) in \eqref{eq:rep-prob}. On a single saddle
with \(\log Z_\Lambda(s)\simeq-I_E(s)\), the relative entropy
term is \(I_E(\beta)-\av{I_E(s)}\), since \(\av{s}=\beta\).

\subsection{The unique interior optimum}\label{app:rep-optimum}

The positive Fourier modes of \(s\) determine \(f\), with
\(r=\av{s\cos\theta}\). Since
\(\partial_s^2\log Z_\Lambda(s)=\Var_s(H)>0\), the cost is
strictly convex. Reflection symmetry then makes any interior
minimum even. For \(\av{\delta s}=\av{\sin\theta\,\delta s}=0\)
the first variation and the stationarity condition are
\[
 \delta\mathcal F=-\av{\left(E_s+\frac{R-1}{r}\cos\theta\right)
 \delta s},\qquad
 E_{s_*}=\Lambda A-\frac{R-1}{r_*}\cos\theta .
\]
Indeed, stationarity leaves only the constant and sine modes
in the parentheses, and evenness excludes the sine. Subtracting
the vanishing first variation at \(s_*\) gives the exact cost gap
\[
 \mathcal F(s)-\mathcal F(s_*)=
 \av{D(\mu_{s_*}\Vert\mu_s)}
 +(R-1)\left[\frac r{r_*}-1-\log\frac r{r_*}\right].
\]
Both terms are nonnegative; their sum vanishes only for \(s=s_*\).

The stationary energy is precisely \eqref{eq:cos} with
\(B=(R-1)/(2\Lambda r_*)\).
Equation~\eqref{eq:map} reconstructs \(f_*\); by
appendix~\ref{app:univalence} it is injective, so \(r_*\) is the
conformal radius. By \eqref{eq:center}, the action in quantum
units equals the total selected reading per copy:
\[
 \Lambda q=\Lambda r_*B=\frac{R-1}{2}=\frac{Q_0}{R}.
\]
Conversely, a regular disk at this \(q\) satisfies stationarity
and maximizes \(p_R\). Thus \(R=2n+1\) selects the quantized
orbit \(\Lambda q=n\). This is the \emph{mean} site of the
output mixture; the outermost site is \(R-1\). At a spectral
edge the interior optimum can cease to exist.

\subsection{The action before postselection}

At the optimum \(\chi=\widetilde W\) in \eqref{eq:gauge}.
Its phase rate is \(\Lambda q\) by \eqref{eq:disk}, and the
orthogonal derivative comes only from the time shift:
\[
 (-\ii\partial_\theta-\Lambda q)\chi
 =-z f_*'(z)(H-E_{s_*})\chi,\qquad z=\ee^{\ii\theta}.
\]
Parseval's identity gives the moments of an individual clock,
without conditioning on the measurement:
\[
 \langle N_C\rangle=\av{\langle\chi|-\ii\partial_\theta\chi\rangle}
 =\Lambda q,\qquad
 \Var(N_C)=\av{\Var_{s_*}(H)|f_*'|^2}.
\]

The same mean follows from energy distributions alone.
On any regular orbit put \(Y=E_s/\Lambda\), \(s=\beta+2X(Y)\).
Adding the two relative entropies cancels the log partition functions:
\[
 D(\mu_s\Vert\mu_\beta)+D(\mu_\beta\Vert\mu_s)
 =(\beta-s)(E_s-E_\beta)
 =-2\Lambda X(Y)(Y-e_\Lambda(0)).
\]
The two identities in \eqref{eq:center} then give
\begin{equation}\label{eq:area-entropy}
 \tfrac12\av{D(\mu_s\Vert\mu_\beta)+D(\mu_\beta\Vert\mu_s)}
 =-\Lambda\av{Y X(Y)}=\Lambda q .
\end{equation}
For a Gibbs trace these are also the quantum relative entropies
of the commuting Gibbs states.

\section{JT and BTZ orbits and the entropy of a Krylov site}\label{app:gravity}

\subsection{Overlap bounds and finite-size corrections for JT and BTZ}\label{app:isolated-trace}

The prefactor in \eqref{eq:models} changes the finite-\(\Lambda\)
spread but not the exponential suppression of returns. The JT
density is \eqref{eq:HH}; for BTZ, termwise Laplace inversion gives
\[
 \ee^{\Lambda\beta/s}\quad\longleftrightarrow\quad
 \delta_0+\sum_{k=1}^{\infty}
 \frac{(\Lambda\beta)^k E^{k-1}}{k!(k-1)!}\mathbf 1_{E>0}\,\dd E .
\]
For either trace, set
\(\sigma=\beta+\Re(w+v)\), \(h=\Re(w-v)\), \(\delta=\Im(w-v)\).
Equations~\eqref{eq:models} and \eqref{eq:overlap} give
\[
 \log|\langle\psi_v|\psi_w\rangle|
 =\frac{\nu}2\log\frac{\sigma^2-h^2}{\sigma^2+\delta^2}
 -\frac{\Lambda\beta\sigma|w-v|^2}{(\sigma^2-h^2)(\sigma^2+\delta^2)}.
\]
The first term is nonpositive and the coefficient of
\(-\Lambda|w-v|^2\) is bounded away from zero on compact subsets
of \(\Re w>-\beta/2\). Thus \eqref{eq:echo} holds on every
compact disk. Since \(-\phi'(s)=\beta/s^2\), the integral
\eqref{eq:edge-cold} diverges and these disks cover all finite times.

At fixed \(\Lambda\), the early and late quadratic coefficients
are respectively the variance and mean of \(\beta M\)
\cite[Eqs.~(3.26) and (3.31)]{LiSpectral}. From
\(-\partial_s\log Z_\Lambda=M_s+\nu/s\) we obtain
\[
 \lim_{\tau\to0}\frac{K_\beta(t)}{\tau^2}=2\Lambda+\nu,\qquad
 \lim_{\tau\to\infty}\frac{K_\beta(t)}{\tau^2}=\Lambda+\nu,
 \qquad \tau=|t|/\beta .
\]
The JT prefactor shifts both by \(3/2\). In the joint limit
\(\Lambda,\tau\to\infty\), \eqref{eq:tail-ldp} with
\(L(h)=(1-h)^{-1}-1\) gives \(K_\beta(t)/(\Lambda\tau^2)\to1\).

\subsection{The logarithmic correction to the JT and BTZ action}\label{app:isolated}

For the correction to \eqref{eq:result} we take
\(\Lambda\to\infty\) at fixed \(\tau\) first. Write
\(a_y=y_-\), \(b_y=y_+\), \(r=a_y/b_y\), \(u=\sqrt{b_y}\) and
\(Y_y=a_y+(b_y-a_y)\sin^2(\theta/2)\). Substitution of
\(Y_y=u^2[1-(1-r)\cos^2(\theta/2)]\) in \eqref{eq:dimensionless}
gives complete elliptic integrals with parameter \(1-r\):
\begin{equation}\label{eq:jt-elliptic}
 \frac{\pi u}{2}=\mathsf K(1-r),\qquad
 q=\frac{a_y+b_y}{4}-\frac{u}{\pi}\,\mathsf E(1-r).
\end{equation}
For small \(D_y=(b_y-a_y)/2\), expand about the midpoint
\(m_y=(a_y+b_y)/2\). Since \(\av{(Y_y-m_y)^2}=D_y^2/2\),
\[
 m_y=1+\frac38D_y^2+O(D_y^4),\qquad
 q=\frac18D_y^2+O(D_y^4).
\]
Hence \((1-a_y)(b_y-1)\sim 8q\), giving \(q\sim 2\tau^2\)
by the clock integral in \eqref{eq:dimensionless}.

At large \(q\), \(b_y\to\infty\) and
\(\mathsf K(1-r)=\log(4/\sqrt r)+o(1)\), so
\[
 \sqrt{a_y}=4u\,\ee^{-\pi u/2}(1+o(1)).
\]
At \(y=1\), use
\((1-Y_y^{-1/2})/(Y_y-1)=Y_y^{-1/2}-(1+\sqrt{Y_y})^{-1}\)
and \(\av{Y_y^{-1/2}}=1\) in \eqref{smgeo:height}:
\[
 \tau=\frac{\sqrt{(1-a_y)(u^2-1)}}2
       \left(1-\av{\frac1{1+\sqrt{Y_y}}}\right).
\]
Replacing \(\sqrt{Y_y}\) by \(u|\sin(\theta/2)|\)
costs at most \(\sqrt{a_y}\) in the average. For \(u>1\),
\[
 \frac2\pi\int_0^{\pi/2}\frac{\dd v}{1+u\sin v}
 =\frac2\pi\frac{\operatorname{arcosh}u}{\sqrt{u^2-1}} .
\]
It follows that
\[
 \pi\tau=\frac{\pi u}2-\log(2u)+o(1),\qquad
 \frac{s_{\max}}\beta=\frac1{\sqrt{a_y}}
     =\tfrac12\ee^{\pi\tau}(1+o(1)).
\]
Since \(a_y\) decreases strictly, \(s_{\max}=L\) defines a unique
time. Inverting gives \eqref{eq:hot} for \(L/\beta\to\infty\)
after the large-\(c\) limit.

Using \(\mathsf E(1-r)\to1\) in \eqref{eq:jt-elliptic} and
inverting the time relation gives
\[
 q=u^2/4-u/\pi+o(u),\qquad
 u=2\tau+(2/\pi)\log(4\tau)+o(1).
\]
Substitution gives the logarithmic correction \cite{BTZ1}
and the term linear in \(\tau\):
\begin{equation}
 j(\ii t)=\tau^2+\frac{2\tau}{\pi}\,[\log(4\tau)-1]+o(\tau).
 \label{eq:sub}
\end{equation}
The clock equation yields the logarithmic slope directly:
\[
 \begin{aligned}
 \frac{\dd q}{\dd\tau}&=\sqrt{(1-a_y)(u^2-1)}=u+o(1),\\
 \frac{\dd\log q}{\dd\log\tau}
 &=2-\frac{2}{\pi\tau}\,[\log(4\tau)-2]+o(\tau^{-1}).
 \end{aligned}
\]

\subsection{Localization of the JT packet in bridge coordinates}\label{app:bridge-chart}

The comparison at equal length in figure~\ref{fig:action} uses
the canonical image of the packet center \((M_s,t)\).
With \(C=C_{\rm JT}\), \eqref{eq:length} gives
\(k_\beta=\Lambda/\pi\) and \(\ell_0=2\log[\beta/(\pi C)]\).
Hamilton's equations fix the orientation in \eqref{eq:JTH}:
\[
 \iota_{\partial_t}(\dd p_\ell\wedge\dd\ell)
 =\dot p_\ell\,\dd\ell-\dot\ell\,\dd p_\ell=-\dd M,
 \qquad
 \dd p_\ell\wedge\dd\ell=\dd M\wedge\dd t .
\]
In the flat measure \(\dd e\), \(e=M/\Lambda\), the wave
function \eqref{eq:HH} is proportional to
\[
 \sqrt{\sinh(2\Lambda\sqrt{\beta e})}\,\ee^{-\Lambda se/2-\ii \Lambda te}.
\]
The probability exponent
\(2\sqrt{\beta e}-se\) has a unique nondegenerate maximum at
\(e_s=\beta/s^2\). Cut off smoothly inside \(e>0\), retaining a
fixed neighborhood of \(e_s\). The lost norm is exponentially small.
For the normalized packet \(v\), Laplace's method gives
\(\|(e-e_s)v\|=O(\Lambda^{-1/2})\), and near \(e_s\)
\[
 (\ii\Lambda^{-1}\partial_e-t)v
 =\left[\frac{\ii}{2}(\sqrt{\beta/e}-s)+O(\ee^{-c\Lambda})\right]v .
\]
The cutoff derivative has exponentially small contribution
in norm. Thus \(\|(\ii\Lambda^{-1}\partial_e-t)v\|
=O(\Lambda^{-1/2})\), without a self-adjoint time operator on
the half-line.

The small orbits above have \(Y_y=1-D_y\cos\theta+O(D_y^2)\).
By \eqref{eq:map}, \(w/\beta=(D_y/4)\ee^{\ii\theta}+O(D_y^2)\),
so \(j=2|w/\beta|^2+O(|w/\beta|^3)\). At the reference bridge,
\eqref{eq:bridge} gives to first order
\(\Re w/\beta=(\ell-\ell_0)/4\) and \(t/\beta=P_\ell/\pi\).
These give the two quadratic terms in section~\ref{sec:jt-btz}.

\subsection{The low-temperature bound for symmetric products}\label{app:symmetric-products}

To verify \eqref{eq:cftassume} for bosonic symmetric products,
take a fixed compact modular-invariant seed with positive
central charge \(c_1\), a unique vacuum and a gap
\cite{Keller,HKS}. In the product over cycles \cite[Eq.~(5.4)]{HKS},
a cycle of length \(k\) carrying a seed state of dimension \(\Delta\) has
excitation energy
\[
 \epsilon_{k,\Delta}=\frac{2\pi}{L}
 \left[\frac{\Delta}{k}+\frac{c_1}{12}(k-1/k)\right] .
\]
Dropping the spin projection gives an upper bound. For seed
multiplicities \(d_\Delta\), modular inversion yields
\[
 \sum_{\Delta}d_\Delta \ee^{-s\epsilon_{k,\Delta}}
 =\ee^{-\pi c_1ks/(6L)} Z_{\rm seed}(s/k)
 =O_s\!\left(\exp\left[-\frac{\pi c_1 k}6
                    \left(\frac{s}{L}-\frac{L}{s}\right)\right]\right).
\]
For \(s>L\) the bound is summable in \(k\). Excluding the \(k=1\)
vacuum leaves a positive gap, so
\[
 W_c(s)\le\prod_{(k,\Delta)\ne(1,0)}
 (1-\ee^{-s\epsilon_{k,\Delta}})^{-d_\Delta}<\infty .
\]
This bound is independent of the copy number: length-one vacua
fill unused copies uniquely.

\subsection{Suppression of returns in the hot CFT}\label{app:hot-overlap}

For \(s_{\max}<L\), \eqref{eq:coldtip} gives
\(|\beta+w+\bar v|\le L-\epsilon\) for all \(w,v\) in a
neighborhood of the closed BTZ disk, with \(\epsilon>0\).
This margin lets us use the real bound \eqref{eq:cftassume}
even for overlaps at separated times.

For \(\Re z\ge s_0>L\), positivity gives
\(|W_c(z)|\le W_c(s_0)=O(1)\). Cauchy estimates and \(W_c(s)\ge1\)
then give \(\Re W_c\ge1/2\) and bounded \(\log W_c\) in a common
complex neighborhood of each compact interval in \((L,\infty)\).
Modular inversion and analytic continuation yield
\begin{align}
 Z_c(z)&=\ee^{\pi cL/(6z)}W_c(L^2/z),
 \label{eq:modular}\\
 \frac1\Lambda\log\frac{Z_c(z)}{Z_c(\beta)}
     &=\frac{\beta}{z}-1+O(\Lambda^{-1}),
 \label{sm:cardy}
\end{align}
where the first identity holds for \(\Re z>0\) and the
holomorphic expansion holds in a neighborhood of any compact
interval in \(0<s<L\).

For \(s_1=\beta+2\Re w,\ s_2=\beta+2\Re v\) and
\(z=\beta+w+\bar v=\sigma+\ii u\), factor the overlap as
\begin{equation}
 |\langle\psi_v|\psi_w\rangle|=
 \frac{|Z_c(z)|}{Z_c(\sigma)}
 \frac{Z_c(\sigma)}{\sqrt{Z_c(s_1)Z_c(s_2)}} .
 \label{sm:split}
\end{equation}
The first factor is at most one. On the compact hot interval
containing the \(s_i\), \eqref{sm:cardy} gives
\((\log Z_c)''/\Lambda\ge m>0\) for large \(c\).
Since \(\sigma=(s_1+s_2)/2\), the second factor is bounded by
\(\exp[-m\Lambda(s_1-s_2)^2/8]\).

For \(|u|\ge\delta>0\), apply modular inversion and positivity
to the first factor. Invert the real argument again if it exceeds
\(L\):
\begin{equation}
 |Z_c(z)|\le Z_c(L^2\sigma/|z|^2)=Z_c(r),\qquad
 r=\min\{L^2\sigma/|z|^2,\,|z|^2/\sigma\}\le L .
 \label{eq:realbound}
\end{equation}
The real argument moves uniformly towards the transition:
\[
 r-\sigma=\min\left\{\frac{\sigma(L^2-|z|^2)}{|z|^2},
                       \frac{u^2}{\sigma}\right\}>0.
\]
Choose \(\epsilon'>0\) smaller than the uniform lower bound on
\(r-\sigma\) so that \(\sigma+\epsilon'\) stays in a compact hot
interval. Convexity and \(Z_c'(L)=0\) give
\[
 \frac{Z_c(r)}{Z_c(\sigma)}
 \le \frac{Z_c(\sigma+\epsilon')}{Z_c(\sigma)}
 =\exp\!\left[-\frac{\Lambda\beta\epsilon'}{\sigma(\sigma+\epsilon')}
                +O(1)\right].
\]
For separated packets at least one of \(|s_1-s_2|\) and \(|u|\)
is bounded below. This proves \eqref{eq:echo}.

\subsection{Packet concentration at first contact with thermal AdS}\label{app:hot-contact}

At \(t_*=t_{\rm hot}>0\), let \(f_*\) map the unit disk onto
the isolated BTZ disk \(U_*\) of area \(q_*=j(\ii t_*)\).
The estimate \eqref{eq:realbound} loses its uniform margin at
the cold tip \(f_*(1)\), but the packet lies at
\(f_*(\zeta)=\ii t_*\) with \(|\zeta|=1\), \(\zeta\ne1\).
Complex conjugation covers negative time.

\paragraph{The mean.}
Apply the flux identity \eqref{eq:balance} to the fixed domain
\(U_*\), which need not be harmonic for the finite CFT.
Testing with Poisson extensions of nonnegative boundary data and
discarding the nonnegative residual measure gives
\begin{equation}
 \frac{\mathcal K_\Lambda(\ii t_*)}{\Lambda}\le
 \int_{U_*} P_\zeta(f_*^{-1}(w))\phi_\Lambda''(\beta+2x)
                  \frac{\dd x\,\dd t}{\pi},
 \qquad P_\zeta(z)=\frac{1-|z|^2}{|\zeta-z|^2}.
 \label{sm:tip}
\end{equation}
The right side is continuous in \(\zeta\): the pullback density
is bounded for fixed \(\Lambda\), and
\(\av{P_\zeta(r\ee^{\ii\theta})}=1\) controls the outer annulus
uniformly. The left side is lower semicontinuous as a sum of
nonnegative continuous terms, so the bound holds pointwise.

For \(s=\beta+2x\le L-\delta\), \eqref{sm:cardy} gives convergence
under the integral. On the cap \(L-\delta<s\le L\) the kernel is
bounded, while the vertical width is \(O(\sqrt\delta)\) by
\eqref{smgeo:height}. Modular invariance gives \(Z_c'(L)=0\), so
\[
 \int_{L-\delta}^{L}\phi_\Lambda''(s)\,\dd s=-\phi_\Lambda'(L-\delta)
 \ \longrightarrow\ \frac{\beta}{(L-\delta)^2}.
\]
Thus the cap contributes \(O(\sqrt\delta)\) after \(c\to\infty\).
As \(\delta\downarrow0\) the remaining integral tends to \(q_*\)
by the mean-value law, proving
\(\limsup_{c\to\infty}\mathcal K_\Lambda(\ii t_*)/\Lambda\le q_*\).

\paragraph{The lower tail.}
Fix \(0<q<Q<q_*\) and set \(L_q(\ii t)=\E_{\ii t}(q-n/\Lambda)_+\).
The cutoff has neighboring entries differing by at most \(1/\Lambda\).
Its finite-rank commutator with \(H\) therefore satisfies
\[
 |\dot L_q|\le \|[H,(q-N_\beta/\Lambda)_+]\|
 \le 2\max_{1\le n\le \Lambda q+1}b_n/\Lambda\le C_{q,Q},
\]
where \eqref{sm:lanczos} applies on the strictly hot disk of
area \(Q\). For \(q<j(\ii t)<q_*\), \eqref{eq:convergence} on
any strictly hot disk containing \(\ii t\) gives \(L_q(\ii t)\to0\).
The speed bound is independent of this choice, so
\[
 \limsup_{c\to\infty}L_q(\ii t_*)\le C_{q,Q}|t_*-t|.
\]
Taking \(t\uparrow t_*\) and then \(q\uparrow q_*\) gives
\(L_{q_*}(\ii t_*)\to0\), since \(L_{q_*}\le L_q+q_*-q\).
Combining this with the upper bound from \eqref{sm:tip} gives
\[
 \E_{\ii t_*}\abs{n/\Lambda-q_*}
 =\mathcal K_\Lambda(\ii t_*)/\Lambda-q_*+2L_{q_*}(\ii t_*)
 \longrightarrow0 .
\]

\subsection{Schmidt weights and the entropy of a Krylov site}\label{sm:entropy}

The entropy law \eqref{eq:entropy} follows from a uniform
\(O(\log\Lambda)\) comparison at finite size. In the Schmidt expansion
\begin{equation}
 \ket{K_n}=\sum_i p_n(E_i)\frac{\ee^{-\beta E_i/2}}
 {\sqrt{Z_\Lambda(\beta)}}\ket{\bar i,i} ,
 \label{sm:schmidt}
\end{equation}
count each degenerate state separately and write \(\E_n\) for
expectation with weights \(P_{ni}\) in \eqref{eq:weights}.

For \(0\le n\le\Lambda Q\), impose the hypotheses of
section~\ref{sec:regular} on a slightly larger disk and assume
\(p_\Lambda(\beta)\to p(\beta)\) finite. Choose a compact
interval \(J\) inside the branch whose
interior contains all \(s=\beta+2\Re w\) sampled by the block,
including the finite-system orbits for large \(\Lambda\)
by appendix~\ref{sm:stability}. Set
\[
 p_\Lambda(s)=\Lambda^{-1}\log Z_\Lambda(s)
             =p_\Lambda(\beta)+\phi_\Lambda(s),\qquad
 h_\Lambda(e)=\min_{s\in J}\{se+p_\Lambda(s)\}.
\]
For \(e_i=E_i/\Lambda\), the largest Gibbs probability of state
\(i\) on \(J\) is \(\ee^{-\Lambda h_\Lambda(e_i)}\). We claim
\begin{equation}
 -\tfrac12\log(1+n)-C
 \ \le\ S_{\rm LR}(K_n)-\Lambda\,\E_n h_\Lambda(E/\Lambda)
 \ \le\ \tfrac12\log\Lambda+C .
 \label{sm:entropy-window}
\end{equation}

\paragraph{A bound on each Schmidt weight.}
The \(o(1)\) norm error in \eqref{eq:loop} need not be small
compared with an individual amplitude. Instead use the exact
triangular expansion from section~\ref{sec:regular}:
\[
 (-1)^n\ket{K_n}=\sum_{m=0}^n v_m(R^{-1})_{mn},\qquad
 \sup_n\sum_{m=0}^n |(R^{-1})_{mn}|\le C
\]
by \eqref{sm:weighted} at weight exponent zero. The phase in
the angular integral for \(v_m\) has unit modulus, the weights
\(\chi_{m/\Lambda}\) are uniformly bounded and \(c_m\le C(1+m)^{1/4}\).
Hence
\[
 |\langle\bar i,i|v_m\rangle|
 \le C(1+m)^{1/4}\max_{s\in J}
        \frac{\ee^{-sE_i/2}}{\sqrt{Z_\Lambda(s)}}
 =C(1+m)^{1/4}\ee^{-\Lambda h_\Lambda(e_i)/2}.
\]
Summing the column and squaring gives
\begin{equation}
 P_{ni}\le C\sqrt{1+n}\,\ee^{-\Lambda h_\Lambda(e_i)}.
 \label{sm:entropy-weight}
\end{equation}
Averaging \(-\log P_{ni}\) over nonzero weights proves the lower bound in
\eqref{sm:entropy-window}.

\paragraph{A common Gibbs mixture.}
Take a grid \(s_1,\ldots,s_M\) on \(J\) containing both endpoints,
with mesh at most \(\Lambda^{-1/2}\) in fixed units and
\(M=O(\sqrt{\Lambda})\). Set
\[
 G_i=\frac1M\sum_{r=1}^M\frac{\ee^{-s_r E_i}}{Z_\Lambda(s_r)} .
\]
At an interior minimizer \(s_*\) of \(se_i+p_\Lambda(s)\)
the derivative vanishes, so the nearest grid point satisfies
\[
 0\le s_r e_i+p_\Lambda(s_r)-h_\Lambda(e_i)
 \le \tfrac12\sup_J|p_\Lambda''|\,|s_r-s_*|^2=O(\Lambda^{-1}).
\]
Here \(p_\Lambda''=\phi_\Lambda''\) is uniformly bounded and
endpoint minima lie on the grid. Retaining the nearest term and
using \eqref{sm:entropy-weight} gives
\[
 \ee^{-\Lambda h_\Lambda(e_i)}\le C M G_i,\qquad
 P_{ni}\le C\Lambda G_i .
\]
Nonnegativity of relative entropy yields the other half of
\eqref{sm:entropy-window}:
\[
 S_{\rm LR}(K_n)\le-\sum_iP_{ni}\log G_i
 \le\Lambda\,\E_n h_\Lambda(E/\Lambda)+\log M+C .
\]
The cross entropy is finite since \(h_\Lambda\) grows at most
linearly and the second energy moment is finite.

\paragraph{The orbit limit.}
For \(n/\Lambda\to q\) in the block, uniform convergence
\(p_\Lambda\to p\) on \(J\) gives
\[
 h(e)=\min_{s\in J}\{se+p(s)\},\qquad
 \sup_e|h_\Lambda(e)-h(e)|\le \sup_J|p_\Lambda-p|\to0 .
\]
Every energy in the orbit band satisfies \(e=-p'(s(e))\)
for some \(s(e)\in\operatorname{int}J\). Convexity makes this
minimum global, so \(h(e)=\mathcal S(e)\) on the band.

By \eqref{sm:lanczos} the second moments satisfy
\[
 \E_n[(E/\Lambda)^2]
 =\frac{a_n^2+b_n^2+b_{n+1}^2}{\Lambda^2}=O(1).
\]
Thus the weak limit \eqref{eq:arcsine} applies to the continuous,
at most linearly growing \(h\). Dividing \eqref{sm:entropy-window}
by \(\Lambda\) gives
\begin{equation}\label{sm:entropy-limit}
 \lim_{\substack{\Lambda\to\infty\\n/\Lambda\to q}}
 \frac{S_{\rm LR}(K_n)}{\Lambda}
 =\lim_{\substack{\Lambda\to\infty\\n/\Lambda\to q}}
     \E_n h_\Lambda(E/\Lambda)
 =\int \mathcal S(e)\,\dd\nu_q(e).
\end{equation}
At \(q=0\) the law is a point mass. For \(q>0\) the band has
positive width, so strict concavity
\(\mathcal S''(e)=-1/p''(s(e))<0\) puts the orbit average below
the equilibrium entropy density \(\mathcal S(A(q))\).

In the hot CFT with \(s_{\max}(q)<L\), take \(J\subset(0,L)\).
By \eqref{eq:modular},
\(p(s)=\beta/s\), so \(\mathcal S(e)=2\sqrt{\beta e}\) on the
band. Then \eqref{eq:dimensionless} gives \eqref{eq:cardyentropy}.
For \(q>0\), the two gaps in \eqref{eq:site-entropy-gap} can
be written explicitly. With \(y=\beta e\) and
\(\langle y^{-1/2}\rangle_\vartheta=1\),
\[
 \int\mathcal S(e)\,\dd\nu_q(e)-2
 =2\left\langle\frac{(\sqrt y-1)^2}{\sqrt y}\right\rangle_\vartheta>0 ,
\]
whereas the deficit at fixed mean mass is
\begin{equation}\label{sm:entropy-btz}
 \mathcal S(A(q))-\int\mathcal S(e)\,\dd\nu_q(e)
 =2\sqrt\beta\left[\sqrt{A(q)}-\langle\sqrt e\rangle_\vartheta\right]>0 .
\end{equation}

\subsection{Suppression of macroscopic momentum after projection}\label{sm:spin}

The bound \(P_{ni}\le C\Lambda G_i\) transfers exponential
momentum tails from the Gibbs mixture to each site. The hot CFT
trace sums over spins, unlike the fixed-spin ensemble of
\cite{Rotating}. Introduce a source \(r\) for the right momentum:
\[
 P=\frac{2\pi}{L}(L_0-\bar L_0),\qquad Z_c(s,r)=\Tr\ee^{-sH+rP}.
\]
The chiral inverse temperatures are \(s-r,s+r\).
Choose \(|r|\) small enough that both are strictly inside \((0,L)\)
uniformly for \(s\in J\subset(0,L)\). Modular inversion in the two chiral
variables gives the dual pair \(L^2/(s-r),L^2/(s+r)\).
To justify the independent variables, the trace is holomorphic
in both right half-planes by absolute convergence. The modular
identity for conjugate arguments extends from this totally real
slice by uniqueness of the two-variable Taylor expansion.

Both dual inverse temperatures exceed a fixed \(s_0>L\). After removing
the vacuum exponential, positivity and \(L_0,\bar L_0\ge0\)
bound the dual trace between 1 and \(W_c(s_0)\). It follows that
\[
 \log Z_c(s,r)=\frac{\pi c L}{12}\left(\frac1{s-r}+\frac1{s+r}\right)+O(1),
 \qquad
 \log\langle\ee^{rP}\rangle_s=
 \frac{\Lambda\beta r^2}{s(s^2-r^2)}+O(1).
\]
Given \(\delta>0\), choose \(r>0\) with
\(\sup_{s\in J}\beta r/[s(s^2-r^2)]<\delta/2\). Applying the
exponential moment bound with both signs gives
\[
 \pr_n(|P|>\delta\Lambda)
 \le C\Lambda\max_{s\in J}\pr_s(|P|>\delta\Lambda)
 \le C'\Lambda\,\ee^{-r\delta\Lambda/2}.
\]
Thus \(P/\Lambda\to0\) in probability. Together with
\eqref{eq:arcsine} this gives the joint law in
section~\ref{sec:site-entropy}.

For an Einstein dual this also controls the rotating black hole
entropy. In the region \(e=E/\Lambda\ge |P|/\Lambda\) it obeys
\[
 \frac{S_{\rm BH}(E,P)}{\Lambda}
  =\sqrt{\beta(e+P/\Lambda)}+\sqrt{\beta(e-P/\Lambda)}
  \le 2\sqrt{\beta e}.
\]
Extend this function by zero outside the black hole region.
The limiting mass band stays a positive distance from zero.
Joint convergence of \((E/\Lambda,P/\Lambda)\) to the orbit law
at zero scaled momentum, together with the bounded second energy
moment, therefore gives the claimed average of the nonrotating
horizon entropy.

\section{Contact times and the interior action}\label{app:horizons}

\subsection{First contact and continuation on a planar branch}\label{app:planar-contact}

For a planar horizon \(M/M_\beta=(\beta T_H)^D\).
At first contact, \(M_-=0\) but \(\kappa=0\) in
\eqref{eq:edge-system}. Put \(b=M_+/M_\beta\),
\(Y=b\sin^2(\theta/2)\). The moments needed for centering
and action are
\[
 \av{Y^p}=b^p\frac{\Gamma(p+1/2)}{\sqrt\pi\,\Gamma(p+1)},
 \qquad p>-\tfrac12 .
\]
The centering condition \(\av{Y^{-1/D}}=1\) has no finite
solution in BTZ (\(D=2\)), where the integral diverges
logarithmically. For \(D>2\),
\(\av{Y^{1-1/D}}=\frac{D-2}{2(D-1)}\,b\av{Y^{-1/D}}\).
At contact \eqref{eq:edge-system}--\eqref{eq:edge-height} thus
give \(b_c\), \(I_c\) and \(\tau_c=|t_c|/\beta\):
\begin{align}
 b_c&=\left[\frac{\Gamma(1/2-1/D)}{\sqrt\pi\,\Gamma(1-1/D)}\right]^D,
 & I_c&=\frac{\beta M_\beta b_c}{4(D-1)},\notag\\
 \tau_c&=\frac{\sqrt{b_c-1}}2
 \av{\frac{1-Y^{-1/D}}{Y-1}}, &Y&=b_c\sin^2(\theta/2).
 \label{eq:flat-contact}
\end{align}
For \(b>b_c\), \(\av{Y^{-1/D}}=(b_c/b)^{1/D}\), so
\(\kappa=\beta[1-(b_c/b)^{1/D}]\) and
\(2I/(\beta M_\beta)=\av{Y-Y^{1-1/D}}\) gives
\begin{equation}\label{eq:flat-hard}
 \frac{I}{\beta M_\beta}
 =\frac b4\left[1-\frac{D-2}{D-1}(b_c/b)^{1/D}\right].
\end{equation}

\subsection{Temperature dependence of the first spherical contact}\label{app:sphere-first}

The time \(\tau_{\rm HP}=t_{\rm HP}/\beta\) to reach
\(M_-=M_c=2C_L\) increases strictly from zero to the planar
value \(\tau_c\) in \eqref{eq:flat-contact} as \(R_\beta\)
runs from one to infinity. The endpoint laws are
\begin{equation}\label{eq:sphere-correction}
 t_{\rm HP}\sim\frac{\beta_c-\beta}{2}\quad(R_\beta\downarrow1),
 \qquad
 \tau_c-\tau_{\rm HP}\sim C_D
 \begin{cases}
 R_\beta^{1-D/2},&3\le D<6,\\
 R_\beta^{-2}\log R_\beta,&D=6,\\
 R_\beta^{-2},&D>6
 \end{cases}
 \quad(R_\beta\to\infty).
\end{equation}
In AdS\(_5\) the \(R_\beta^{-1}\) shift is one power larger than
the local curvature correction to the equation of state.

\paragraph{Centering at the transition.}
Use \eqref{eq:horizon-family} on \(R\ge1>\sqrt\lambda\) to define
\[
 z=\frac{M-M_c}{C_L}=R^{D-2}(R^2+1)-2,\qquad
 H(z)=\frac{R}{R^2+\lambda},\qquad v=\frac{M_\beta-M_c}{C_L}.
\]
In \(y=z/v\) the reference mass is one and the inverse
temperature in units of \(\beta\) is \(F_v(y)=H(vy)/H(v)\).
At contact the band is \([0,b]\). Setting \(Y=b\sin^2(\theta/2)\)
in \eqref{eq:edge-system} and \eqref{eq:edge-height} gives
\begin{equation}\label{eq:contact-center}
 \av{F_v(Y)}=1,\qquad
 \tau_{\rm HP}=\frac{\sqrt{b-1}}2\av{\frac{1-F_v(Y)}{Y-1}} .
\end{equation}
The first average exceeds one at \(b=1\) and decreases strictly
to zero as \(b\to\infty\). Thus \(b>1\) is unique.
Near coexistence let \(\alpha=-H'(0)/H(0)=1/[2(D-1)^2]\).
Then \(F_v(y)=1+\alpha v(1-y)+O(v^2)\) on bounded intervals,
also after differentiation in \(y\). The centering equation
brackets \(b\) between 1 and 3 for small \(v\), then gives
\(b=2+O(v)\). Hence \(\tau_{\rm HP}\sim\alpha v/2\), while
\(\beta/\beta_c=H(v)/H(0)=1-\alpha v+O(v^2)\).

\paragraph{Variation of a centered band.}
Write \(F=F_v\) and \(P(y)=(1-F(y))/(y-1)\).
Integration by parts against \(\dd y/[\pi\sqrt{y(b-y)}]\) gives
\[
 \av{Y(b-Y)P'(Y)}=\av{(Y-b/2)P(Y)} .
\]
Splitting \(b-1=(b-Y)+(Y-1)\) and using
\((Y-1)P'=-F'-P\) gives
\[
 \left.\partial_{\log b}\tau_{\rm HP}\right|_F
 =-\frac{\av{YF'(Y)}}{2\sqrt{b-1}},\qquad
 \av{\delta F(Y)}+\av{YF'(Y)}\,\delta\log b=0 .
\]
Eliminating \(\delta\log b\) gives the total variation
\begin{equation}\label{eq:sphere-variation}
 \delta\tau_{\rm HP}=-\frac1{2\sqrt{b-1}}
 \av{(b-Y)\frac{\delta F(Y)}{Y-1}} .
\end{equation}
For \(p(z)=-\dd\log H/\dd\log z\) we have
\[
 Dp(z)=\frac{(R^2+1-2R^{2-D})(R^2-\lambda)}{(R^2+\lambda)^2}.
\]
The right-hand side increases from zero to one. Indeed, with
\(x=R^2\ge1\) and \(D\ge3\),
\[
 \begin{aligned}
 \frac{\dd}{\dd x}\frac{(x+1)(x-\lambda)}{(x+\lambda)^2}
 &=\frac{(3\lambda-1)x+3\lambda-\lambda^2}{(x+\lambda)^3}>0,\\
 \frac{\dd}{\dd\log R}\log\frac{2R^{2-D}(x-\lambda)}{(x+\lambda)^2}
 &=2-D+\frac{2x}{x-\lambda}-\frac{4x}{x+\lambda}
 \le-\frac2{D-1}.
 \end{aligned}
\]
Thus
\[
 \frac{\partial_{\log v}F_v(y)}{y-1}
 = F_v(y)\frac{p(v)-p(vy)}{y-1}<0 ,
 \qquad \partial_{\log v}\tau_{\rm HP}>0
\]
by \eqref{eq:sphere-variation}.

\paragraph{The planar limit and its first correction.}
As \(v\to\infty\), \(0\le p\le\gamma=1/D\) and
\(H(z)\sim z^{-\gamma}\) give
\[
 F_v(y)\longrightarrow y^{-\gamma},\qquad
 F_v(y)\le\max(1,y^{-\gamma}).
\]
This majorant is angularly integrable for \(D>2\), and the slope
bound controls the difference quotient near one. Thus \(b\to b_c\)
and \(\tau_{\rm HP}\to\tau_c\).
To extract the correction, interpolate linearly from \(F_v\)
to \(y^{-\gamma}\), writing \(b_\sigma\) for the centered endpoint
at interpolation parameter \(\sigma\in[0,1]\).
The centered \(b_\sigma\) lies between the two endpoint values,
so \(b_\sigma\to b_c\) uniformly. The boundary term in the
integration by parts still vanishes as \(O(y^{1/2-\gamma})\)
at zero. Integrating \eqref{eq:sphere-variation} gives
\[
 \tau_c-\tau_{\rm HP}=\int_0^1\frac{\dd\sigma}{2\pi\sqrt{b_\sigma-1}}
 \int_0^{b_\sigma}\sqrt{\frac{b_\sigma-y}{y}}\,
 \frac{y^{-\gamma}-F_v(y)}{1-y}\,\dd y .
\]
Away from \(y=0\) the quotient is \(O(v^{-2\gamma})\), including
at \(y=1\), by the differentiable expansion
\[
 H(z)=z^{-\gamma}\left[1-a_Dz^{-2\gamma}
 +O(z^{-\min(4\gamma,1)})\right],\qquad a_D=(D-3)/D.
\]
On \(0<y<\eta<1\) replacing \(1/H(v)\) by \(v^\gamma\) costs
\(O(v^{-2\gamma})\) in the integral, since \(z^\gamma H(z)\)
increases to one by \(p(z)<\gamma\). With \(z=vy\) the inner
integral on this interval becomes, up to that error,
\[
 v^{\gamma-1/2}\int_0^{v\eta}
 \frac{\sqrt{b_\sigma-z/v}}{1-z/v}\,
 \frac{z^{-\gamma}-H(z)}{\sqrt z}\,\dd z .
\]
The last factor is positive, integrable at zero and satisfies
\[
 \frac{z^{-\gamma}-H(z)}{\sqrt z}
 = z^{-3\gamma-1/2}
   \left[a_D+O(z^{-\min(2\gamma,1-2\gamma)})\right]\quad(z\to\infty).
\]
For \(D<6\) the kernel is integrable at infinity, so the first
factor in the integrand can be replaced by \(\sqrt{b_c}\) in
the limit. At \(D=6\) the tail \(a_D/z\) gives
\(\sqrt{b_c}\,a_D\log v\) to leading order: replacing the
smooth factor by \(\sqrt{b_\sigma}\) costs \(O(1)\) in the
integral. For \(D>6\) retain the original \(y\) variable.
The expansion gives
\[
 v^{2\gamma}(y^{-\gamma}-F_v(y))
 \longrightarrow a_D(y^{-3\gamma}-y^{-\gamma}).
\]
The left side is bounded by \(C(y^{-3\gamma}+y^{-\gamma})\)
near zero, integrable against \(\dd y/\sqrt y\) precisely in
this last regime.
Using \(v\sim R_\beta^D\) gives \eqref{eq:sphere-correction}
with \(P_D=\sqrt{b_c/(b_c-1)}/(2\pi)\) and
\[
 \frac{C_D}{P_D}=
 \begin{cases}
 \displaystyle\int_0^\infty \frac{z^{-\gamma}-H(z)}{\sqrt z}\,\dd z,
 &3\le D<6,\\
 D a_D,&D=6,\\
 \displaystyle a_D\int_0^{b_c}\sqrt{\frac{1-y/b_c}{y}}\,
 \frac{y^{-\gamma}-y^{-3\gamma}}{y-1}\,\dd y,&D>6 .
 \end{cases}
\]
In particular \(C_D>0\) even for \(D=3\), where \(a_D=0\).

\subsection{Action growth across the coexistence interval}\label{app:contacts}

The coefficients in \eqref{eq:sphere-times} concern the continued
action, hence only the upper bound \eqref{eq:edge-upper} on
the spread. Take \(t>0\) and \(\delta\beta=\beta_c-\beta\).
The slope at the hot end of the gap follows from \eqref{eq:horizon-family}:
\[
 h=-\left.\frac{\dd\beta_H}{\dd M}\right|_{M_c^+}
  =-\frac{\partial_R\beta_H(1)}{\partial_R M(1)}
  =\frac{\beta_c}{(D-1)^2 M_c}.
\]
Set \(\xi=M-M_c\), \(M_-=M_c-X\), \(M_+=M_c+\eta\) and
\(d=M_\beta-M_c\sim\delta\beta/h\).
The continued inverse temperature is \(s(\xi)=\beta_H(M_c+\xi)\)
for \(\xi>0\) and \(s(\xi)=\beta_c\) in the gap. Thus
\(\beta_c-s(\xi)=h\xi_++O(\xi_+^2)\), with \(\xi_+=\max(\xi,0)\).

\paragraph{Moving lower endpoint.}
For \(d\ll X\le M_c\) only the hot arc contributes to the
centering equation:
\[
 \delta\beta=\int_0^\eta\frac{h\xi+O(\xi^2)}
             {\pi\sqrt{(X+\xi)(\eta-\xi)}}\,\dd \xi .
\]
The centering integral increases with \(\eta\) at fixed \(X\);
at any fixed \(\eta/X>0\) it is bounded below by a positive
multiple of \(hX\). Thus \(\eta/X\to0\), and
\[
 \delta\beta\sim\frac h{\pi\sqrt X}\int_0^\eta
 \frac{\xi\,\dd \xi}{\sqrt{\eta-\xi}}=\frac{4h\eta^{3/2}}{3\pi\sqrt X}.
\]
In particular \(d\ll\eta\ll X\). The hot arc has angular weight
\[
 \int_0^\eta\frac{\dd\xi}{\pi\sqrt{(X+\xi)(\eta-\xi)}}
 =\frac2\pi\arctan\sqrt{\eta/X}\sim\frac2\pi\sqrt{\eta/X}.
\]
There the divided difference in \eqref{eq:edge-height} is
\(h[1+o(1)]\). On the cold arc its contribution to the height
is bounded up to a constant by
\[
 \sqrt{X\eta}\int_0^X\frac{\delta\beta\,\dd u}
 {(d+u)\sqrt{(X-u)(\eta+u)}}
 =O\big(\delta\beta[1+\log(\eta/d)]\big)=o(h\eta).
\]
Here \(u=-\xi\); on \(0<u<\eta\) the integrand including the
prefactor is \(O(\delta\beta/(d+u))\), while on \(\eta<u<X/2\)
it is \(O(\delta\beta\sqrt\eta\,u^{-3/2})\). The last half
contributes \(O(\delta\beta\sqrt{\eta/X})\).
For the action use \(\av{\xi}=(\eta-X)/2\) and
\(\av{\xi(\beta_c-s)}\le\eta\,\delta\beta\). Thus
\[
 t\sim \frac{\sqrt{X\eta}}2\,\frac{2h}\pi\sqrt{\eta/X}
 =\frac{h\eta}{\pi},\qquad
 2I=\av{\xi(\beta-s)}\sim \frac{\delta\beta X}{2}.
\]
Eliminating \(\eta\) yields \(X\sim16\pi t^3/[9h(\delta\beta)^2]\).
Setting \(X=M_c\) gives
\(t_2^3\sim9hM_c(\delta\beta)^2/(16\pi)\), as in
\eqref{eq:sphere-contacts}.

\paragraph{Pinned lower endpoint.}
Let \(\eta_2\) denote \(\eta\) at \(X=M_c\) and \(t=t_2\).
For \(M_-=0\) and \(\eta_2\ll\eta\ll M_c\), the same hot-arc
integral gives
\[
 \kappa=\av{\beta_c-s}-\delta\beta
 \sim\frac{4h\eta^{3/2}}{3\pi\sqrt{M_c}}\gg\delta\beta,
 \qquad
 2I=M_c\kappa+\av{\xi(\beta-s)}\sim M_c\kappa .
\]
Indeed \(\abs{\av{\xi(\beta-s)}}\le
M_c\delta\beta+\eta(\kappa+\delta\beta)=o(M_c\kappa)\).
The extra height in \eqref{eq:edge-height} is
\(O(\kappa\sqrt{\eta/M_c})=o(h\eta)\), so \(t\sim h\eta/\pi\)
still holds, corresponding to \(t_2\ll t\ll\beta_c\).
Using \(S_c=\beta_c M_c\), \(u=t/\beta_c\) and
\(\varepsilon=\delta\beta/\beta_c\) gives the coefficients of
the upper bound in \eqref{eq:sphere-times}:
\[
 \frac{I(t)}{S_c}\sim
 \begin{cases}
 \dfrac{4\pi(D-1)^2}{9\varepsilon}\,u^3,
     &u_{\rm HP}\ll u\ll u_2,\\[2mm]
 \dfrac{2\sqrt\pi(D-1)}{3}\,u^{3/2},
     &u_2\ll u\ll 1 .
 \end{cases}
\]

\subsection{Null synchronization and invariance under radial shifts}\label{app:null-rays}

To fix the time coordinate in \eqref{eq:optical-map}, write
the radial metric of the reference solution as
\[
 \dd s_2^2=-F_\beta(r)\dd v^2+2B_r(r)\dd v\,\dd r,\qquad B_r>0 ,
\]
with \(v\) equal to boundary time at infinity.
Time translation symmetry and the boundary clock alone allow
any shift \(v=\delta+g(r)\) with \(g(\infty)=0\). Requiring
the curves of fixed \(\delta\) to be null gives
\[
 \left.\dd s_2^2\right|_{\dd\delta=0}
 =g'(2B_r-F_\beta g')\,\dd r^2=0,\qquad
 g'=0\quad\text{or}\quad g'=2B_r/F_\beta .
\]
Since \(F_\beta(r_\beta)=0\), only \(g'=0\) is regular across
the future horizon. The boundary condition fixes \(v=\delta\);
outgoing rays at the past horizon give the time reverse.
Even without the null condition,
\[
 \dd M\wedge\dd\delta
 =M'(r)\dd r\wedge(\dd v-g'(r)\dd r)=M'(r)\dd r\wedge\dd v ,
\]
so any smooth shift preserves \eqref{eq:surface-action} and
the split at \(r=r_\beta\).

For \eqref{eq:horizon-family}, \(B_r=1\), hence the spacetime
volume element integrated over the transverse directions is
\(\mathcal V r^{D-1}\dd r\,\dd v\). On shell
\(\mathcal R-2\Lambda_{\rm cos}=-2D/L^2\) for all \(k\).
When \(\mathcal R_\Sigma=0\), the weight in
\eqref{eq:horizon-integral} is \(D(D-1)/L^2\), giving
\[
 I=-\frac{D-1}{4\pi}I_{\rm EH,bulk}[\mathcal R_q],\qquad
 I_{\rm EH,bulk}=\frac1{16\pi G_N}\int_{\mathcal R_q}
 (\mathcal R-2\Lambda_{\rm cos})\sqrt{-g}\,\dd^{D+1}x .
\]

\subsection{The excitation energy of a hyperbolic black hole}\label{app:hyperbolic}

Two properties of the hyperbolic branch enter the interior
action: the threshold is reached only at infinite time, and
the logarithmic slope of the excitation energy increases with
temperature. For \(k=-1\), \(D>2\), expand \eqref{eq:horizon-family}
at \(R_0=\sqrt\lambda\), where \(M_0=M(R_0)<0\):
\[
 T_H\sim\frac{D}{2\pi L}(R-R_0),\qquad
 M-M_0\sim D C_L R_0^{D-2}(R-R_0)^2\propto T_H^2 .
\]
The integrand in \eqref{eq:edge-cold} is therefore proportional
to \(1/s\) at large \(s\), provided the branch persists.

For \(G(T)=M(T)-M_0\), define \(C(T)=G'(T)\) and
\(n(T)=TC(T)/G(T)\). On the hyperbolic branch
\eqref{eq:horizon-family} gives, with \(u=(R^2-\lambda)/(R^2+\lambda)\),
\[
 C(T)\propto\frac{TR^D}{R^2+\lambda},\qquad
 \frac{\dd\log C}{\dd\log T}=1+(D-1)u-u^2,\qquad
 \frac1{n(T)}=\int_0^1\frac{C(vT)}{C(T)}\,\dd v .
\]
The logarithmic derivative increases from \(1\) to \(D-1\).
Thus \(C(vT)/C(T)\) decreases with \(T\) for \(0<v<1\), and
\(n\) increases from \(2\) to \(D\). The endpoint values follow from
\(G(T)\propto T^2\) near zero and \(G(T)\propto T^D\) at high
temperature. For the planar branch \(n=D\) identically.

\subsection{Time extent of the spacetime region at fixed radius}\label{app:extent}

Consider a planar or hyperbolic branch persisting to zero
temperature, including isolated BTZ. To compute the boundary
of \(\mathcal R_q\) on either side of contact, measure masses
above threshold in units of \(\Delta=M_\beta-M_0\). Denote
the rescaled band by \([a,b]\) and put
\[
 y=\frac{M-M_0}{\Delta},\qquad
 \ell(y)=\frac1{\beta T_H(M_0+\Delta y)},\qquad
 U(y)=T_q(M/\Lambda)/\beta ,
\]
with \(U=0\) outside the band.
Let \(Y=a+(b-a)\sin^2(\theta/2)\), \(g(y)=y\ell(y)\) and
\(g[Y,y]=(g(Y)-g(y))/(Y-y)\). Since
\(\kappa/\beta=1-\av{\ell(Y)}\) and \(a\kappa=0\),
\[
 y\av{\frac{\ell(y)-\ell(Y)}{Y-y}}+
 \frac{y\kappa}{(y-a)\beta}
 =\av{\ell(Y)-g[Y,y]}+\frac{\kappa}{\beta}
 =1-\av{g[Y,y]} .
\]
Thus
\begin{equation}\label{eq:offset-height}
 U(y)=\frac{\sqrt{(y-a)(b-y)}}{2y}\,[1-H_b(y)],\qquad
 H_b(y)=\av{g[Y,y]},\qquad \tau=U(1).
\end{equation}
The logarithmic slopes of \(\ell\) and \(g\) are \(-1/n\)
and \(1-1/n\), respectively. Thus \(\ell\) decreases and \(g\)
increases, so \(0\le g[Y,y]\le\ell(Y)\) and \(0\le H_b\le1\).

\paragraph{Large orbits.}
As \(b\to\infty\), \(a\to0\): otherwise centering would require
\(\av{\ell(Y)}=1\) while the average tends to zero by bounded
convergence. At fixed \(y>0\), \(g[Y,y]\) is bounded and
vanishes as \(Y\to\infty\). Hence \(H_b(y)\to0\) and
\eqref{eq:offset-height} gives \(b\sim4\tau^2\),
\(U(y)\sim\tau/\sqrt y\).

For BTZ and the hyperbolic branch,
\(\ell(y)=c/\sqrt y+O(1)\) at zero. The remainder is bounded
and tends to zero at infinity, so its angular mean is \(o(1)\).
The centering equation becomes
\[
 1=\frac{2c}{\pi\sqrt b}\mathsf K(1-a/b)+o(1)
  =\frac{c}{\pi\sqrt b}\log\frac{16b}{a}+o(1),
 \qquad \log(1/a)\sim\pi\sqrt b/c .
\]
For planar horizons in \(D>2\), \(a=0\) after contact.

\paragraph{Radial limits for flat horizons.}
With \(y=(r/r_\beta)^D\) and \(v_\pm=\pm\beta U(y)\),
\[
 |v_\pm|\sim\frac{t}{\sqrt y}\quad(y>0\ \text{fixed}),\qquad
 \frac{r_+}{r_\beta}\sim(2\tau)^{2/D},\qquad
 \tau=t/\beta\to\infty .
\]
The inner radius approaches zero exponentially in BTZ,
\(\log(r_-/r_\beta)\sim-\pi\tau\), but reaches zero at the
finite time \(\tau_c\) in \(D>2\). For fixed \(\tau>\tau_c\),
\(g[Y,y]\to\ell(Y)\) as \(y\downarrow0\); the integrable
majorant \(\ell(Y)\) gives \(H_b(0)=\av{\ell(Y)}=(b_c/b)^{1/D}\).
Thus \eqref{eq:offset-height} gives
\[
 \frac{|v_\pm|}{\beta}\sim
 \frac{\sqrt b}{2}\big[1-(b_c/b)^{1/D}\big]
 \left(\frac{r_\beta}{r}\right)^{D/2}
 \qquad(r\downarrow0).
\]
The divergence is integrable in mass since \(\dd M\propto
r^{D-1}\dd r\). Every point with \(r>0\) and finite \(v\)
eventually lies in \(\mathcal R_q\) on the isolated branch.
In BTZ the cold tip approaches the singularity and the hot tip
the right boundary. At finite \(t\) the horizon segment in
figure~\ref{fig:btz-slices} stops at \(V_{\min}=\ee^{-2\pi t/\beta}>0\).

\subsection{The gap below the Lloyd line as a thermal integral}\label{app:offset-proof}

The tail in \eqref{eq:offset} depends only on the turning
masses. Appendix~\ref{app:extent} gives \(X/\Delta=1-a
=1-o(\tau^{-2})\) and \(Y/\Delta=b-1\sim4\tau^2\) for the
widths in \eqref{eq:in-layer}.
Expanding \eqref{eq:lloyd-rate} gives
\[
 \frac{\pi}{2X}\frac{\dd I_{\rm in}}{\dd t}
 =1-\frac{X}{3Y}+O\big((X/Y)^2\big)
 =1-\frac1{12\tau^2}+o(\tau^{-2}),
\]
so the positive rate difference is integrable and
\[
 \Delta_\infty=\int_0^\infty
 \left(\frac{2\Delta}{\pi}-\frac{\dd I_{\rm in}}{\dd t}\right)\dd t,
 \qquad
 \Delta_\infty-\left(\frac{2\Delta t}{\pi}-I_{\rm in}(t)\right)
 \sim\frac{\Delta\beta^2}{6\pi t}.
\]
The constant itself depends on the whole equation of state:
\begin{equation}\label{eq:offset-kernel}
 \Delta_\infty=\frac{\Delta}{\pi^2}\int_0^\infty
 J\!\left(\sqrt{\frac{M(T)-M_0}{\Delta}}\right)\frac{\dd T}{T^2},
 \qquad J(x)=\frac{1+x^2}2\log\left|\frac{1+x}{1-x}\right|-x .
\end{equation}

\paragraph{Subtracting the leading shape.}
In \(I_{\rm in}=(\beta\Delta/\pi)\int_0^1U(y)\,\dd y\),
replacing \(U(y)\) by \(\tau/\sqrt y\) gives the Lloyd line.
Subtract before sending \(b\to\infty\): the two angular
averages in \eqref{eq:offset-height} need not have finite
limits separately after multiplication by \(\sqrt b\). We have
\[
 \frac{\tau}{\sqrt y}-U(y)=
 \frac{\sqrt b}{2\sqrt y}\,[H_b(y)-H_b(1)]+\varepsilon_b(y),
 \qquad
 \int_0^1|\varepsilon_b(y)|\,\dd y=O(\sqrt{ab}+b^{-1/2}) .
\]
The estimate follows by separating \(y<a\) and using
\(1-\sqrt{(1-a/y)(1-y/b)}\le a/y+y/b\) elsewhere.
In the angular average the rescaled density
\(\sqrt b/[\pi\sqrt{(Y-a)(b-Y)}]\) tends to \(1/(\pi\sqrt Y)\).
Taking the limit in the integrated difference gives
\begin{equation}\label{eq:offset-double}
 \frac{\Delta_\infty}{\beta\Delta}
 =\frac1{2\pi^2}\int_0^1\frac{\dd y}{\sqrt y}
 \int_0^\infty\big(g[Y,y]-g[Y,1]\big)\frac{\dd Y}{\sqrt Y}.
\end{equation}
For \(Y>2\), the coefficient of \(g(Y)\) in the difference
is \((y-1)/[(Y-y)(Y-1)]=O(Y^{-2})\). Since \(g(Y)\le Y\),
the difference is \(O(Y^{-1})\), making the rescaled tail
beyond \(R>2\) uniformly \(O(R^{-1/2})\).
For \(Y<2\), \(g'(Y)=O(Y^{-1/2})\) implies
\(|g[Y,y]|\lesssim1/(\sqrt Y+\sqrt y)\). Integrating first over
\(y\) bounds the contribution from \(a<Y<\eta\) by
\(O(\sqrt\eta[1+|\log\eta|])\) uniformly in \(a\).

\paragraph{Integration over inverse temperature.}
Write \(\ell(Y)=\int\mathbf 1_{Y<z}(-\dd\ell(z))\) and set
\(g_z(Y)=Y\mathbf 1_{Y<z}\). The common term
\(\mathbf 1_{Y<z}\) cancels between the two divided differences:
\[
 g_z[Y,y]-\mathbf 1_{Y<z}
 =y\,\frac{\mathbf 1_{Y<z}-\mathbf 1_{y<z}}{Y-y}\le0 .
\]
Substitution of \(Y=u^2\) on the side of \(z\) opposite \(y\)
gives, for \(x=\sqrt z\), \(z\ne y\),
\[
 \int_0^\infty (g_z[Y,y]-\mathbf 1_{Y<z})\frac{\dd Y}{\sqrt Y}
 =-\sqrt y\,L_x(\sqrt y),\qquad
 L_x(u)=\log\left|\frac{x+u}{x-u}\right| .
\]
Since \(\partial_u[(u^2-x^2)L_x(u)+2xu]=2u L_x(u)\), the
remaining integral in \eqref{eq:offset-double} is
\[
 2L_x(1)-\int_0^1L_x(\sqrt y)\,\dd y
 =(1+x^2)L_x(1)-2x=2J(x).
\]
For \(z\ge\eta>0\) absolute convergence permits this exchange: the
logarithms are locally integrable and decay as \(z^{-1/2}\) at
infinity. This cutoff replaces \(\ell(Y)\) by
\(\ell(\max\{Y,\eta\})\), preserving the bounds on \(g'\)
near zero and on \(g\) at infinity. The endpoint estimates
above therefore allow \(\eta\downarrow0\) in \eqref{eq:offset-double}.
Finally \(-\dd\ell(z)=\dd T/(\beta T^2)\) at
\(T=T_H(M_0+\Delta z)\), proving \eqref{eq:offset-kernel}.

\subsection{Planar and hyperbolic values of the gap}\label{app:offset-evaluation}

For \(D>2\) on the hyperbolic branch, the normalized gap
decreases strictly with the reference temperature, with limits
\begin{equation}\label{eq:offset-hyperbolic}
 \frac{D-2}{2\pi(D-1)}\tan\frac\pi D
 <\frac{\Delta_\infty}{\beta\Delta}<\frac2{\pi^2}.
\end{equation}
At \(T_*=1/\beta\), set \(F_{T_*}(x)=T_*/G^{-1}(x^2G(T_*))\)
with \(G(T)=M(T)-M_0\). In terms of the slope
\(n(T)=\dd\log G/\dd\log T\) of appendix~\ref{app:hyperbolic},
\eqref{eq:offset-kernel} becomes
\[
 \frac{\pi^2\Delta_\infty}{\beta\Delta}
 =\int_0^\infty J(x)[-F_{T_*}'(x)]\,\dd x,\qquad
 -\frac{\dd\log F_{T_*}}{\dd\log x}
 =\frac2{n(G^{-1}(x^2G(T_*)))} .
\]
For \(T_2>T_1\), set \(\delta F=F_{T_2}-F_{T_1}\).
The slope formula and \(F_{T_i}(1)=1\) imply
\((x-1)\delta F(x)>0\) for \(x\ne1\). Integration by parts gives
\[
 -\int_0^\infty J(x)\delta F'(x)\,\dd x
 =\int_0^\infty J'(x)\delta F(x)\,\dd x<0,
\]
since \(J\) increases up to \(x=1\) and decreases thereafter:
\[
 J(x)=\sum_{j\ge1}\frac{4j\,x^{2j+1}}{4j^2-1}
 \quad(0<x<1),\qquad J(1/x)=J(x)/x^2.
\]
The boundary term vanishes even at the
logarithmic singularity: \(\delta F(1)=0\) and
\(\delta F(x)=O(|x-1|)\).

\paragraph{The two power laws.}
The low- and high-temperature limits of \(F_{T_*}\) are \(x^{-1}\)
and \(x^{-2/D}\), respectively. The slope bounds together with
\(J(x)\sim4x^3/3\) at zero and \(J(x)\sim4/(3x)\) at infinity
justify taking both limits under the integral. It remains to evaluate
\[
 \int_0^\infty J(x)\,p x^{-p-1}\dd x
 =\frac{\pi(1-p)}{2-p}\tan\frac{\pi p}{2},\qquad 0<p<1 .
\]
Folding the integral at one and using the power series above
gives, with \(z=1-p\),
\[
 p\sum_{j\ge1}\frac{4j}{4j^2-1}
 \left(\frac1{2j+z}+\frac1{2j-z}\right)
 =\frac{4p}{1-z^2}\sum_{j\ge1}
 \left(\frac1{4j^2-1}-\frac{z^2}{4j^2-z^2}\right).
\]
Substitution of
\(\sum_{j\ge1}(4j^2-z^2)^{-1}
=1/(2z^2)-\pi\cot(\pi z/2)/(4z)\)
gives the stated value, with continuous limit two at \(p=1\).
Taking \(p=1\) and \(p=2/D\) gives the endpoints of
\eqref{eq:offset-hyperbolic}.
For a planar branch, \(F_{T_*}(x)=x^{-2/D}\) at every temperature.
Using \(S_\beta=D\beta\Delta/(D-1)\) gives \eqref{eq:offset-planar}.
For a hyperbolic branch the same entropy relation holds
asymptotically at high temperature, while near extremality
\(G(T)\sim cT^2\) gives
\(S_\beta-S_{\rm BH}(M_0)\sim 2cT_*\sim 2\beta\Delta\)
by the first law.

\section{Numerical checks of the orbit construction}\label{app:numerics}

\subsection{Orbit inversion and the BTZ horizon}\label{app:num-orbit}

For figures~\ref{fig:btz-slices}, \ref{fig:action} and~\ref{fig:growth}
we invert \(U(y)=T_q(y/\beta)/\beta\) at \(y=\beta e\), using
\(\log(b_y/a_y)\) in \eqref{eq:jt-elliptic}. For
\(Y_y=a_y+(b_y-a_y)\sin^2(\theta/2)\), \eqref{smgeo:height} gives
\[
 U(y)=
 \frac{\sqrt{(b_y-y)(y-a_y)}}{2\sqrt y}
 \left\langle
 \frac1{\sqrt{Y_y}(\sqrt y+\sqrt{Y_y})}
 \right\rangle_\theta .
\]
At \(P\) in figure~\ref{fig:action},
\(U(2)=\operatorname{arsinh}(1)/(\pi\sqrt2)\) gives
\((a_y,b_y,q)=(0.226004,2.970873,0.204207)\).
We use 512 and 1024 angular midpoints, checking both enclosed
areas by periodic quadrature.

For figure~\ref{fig:growth}, \(\av{Y_y^{-1/2}}=1\) gives
\[
 U(1)=\frac{\sqrt{(1-a_y)(b_y-1)}}{2}
       \left(1-\av{\frac{1}{1+\sqrt{Y_y}}}\right).
\]
Adaptive quadrature splits \(\theta/2\) at geometrically spaced
points from \(\sqrt{a_y/b_y}\) to one radian.
For \(a_y<10^{-32}\) we replace \(\sqrt{Y_y}\) by
\(\sqrt{b_y}|\sin(\theta/2)|\), with error at most \(\sqrt{a_y}\)
in the average. The last three rows of \texttt{growth.csv} solve
\(a_y^{-1/2}=L/\beta\).

For figure~\ref{fig:btz-slices} we solve \(U(1)=\tau\) at
\(\tau=|t|/\beta=0.2,0.5,1\) with 2048 angular midpoints.
With composite Gauss--Legendre quadrature the horizon and area
errors satisfy, before the change to Kruskal coordinates,
\[
 |U(1)-\tau|<3\times10^{-15},\qquad
 \left|\frac1\pi\int_{a_y}^{b_y}U(y)\,\dd y-q\right|<4\times10^{-14},
\]
where \(q\) is computed independently from \eqref{eq:jt-elliptic}.

\subsection{Direct projection of the JT packets}\label{app:num-packet}

For the independent projection in figure~\ref{fig:action}(c),
tilt the JT density \eqref{eq:HH} by \(\ee^{-\beta E}\).
In \(z=\sqrt{\beta E}\) the normalized law is
\[
 \dd\mu_\Lambda(z)=
 \frac{z}{\sqrt{\pi \Lambda}}\left[\ee^{-(z-\sqrt \Lambda)^2}
                     -\ee^{-(z+\sqrt \Lambda)^2}\right]\dd z .
\]
Let \(p_n(z^2)\) be the real orthonormal polynomials in this
measure, with positive leading coefficients. The amplitudes of
a packet at \(s=\beta\eta\) in the reference basis are
\[
 \psi_n=\frac{\int p_n(z^2)\,\ee^{-[(\eta-1)/2+\ii t/\beta]z^2}
                                      \dd\mu_\Lambda(z)}
 {[\int \ee^{-(\eta-1)z^2}\dd\mu_\Lambda(z)]^{1/2}},
 \qquad \eta=s/\beta .
\]
For \(P\) we set \(\eta=1/\sqrt2\) and \(t/\beta=\operatorname{arsinh}(1)/(\pi\sqrt2)\).
We compute the recurrence by midpoint quadrature, rescaling adjacent
polynomials together at each node to avoid overflow. The retained
sites \(R\), mesh \(\delta z\) and upper cutoff \(z_{\max}\) are
\[
 \begin{array}{c|ccc}
 &R&\delta z&z_{\max}\\\hline
 \text{fine}&\lfloor2.4\Lambda+105\rfloor &0.082/\sqrt R&
       \sqrt\Lambda+2.85\sqrt R\\
 \text{coarse}&\lfloor1.9\Lambda+105\rfloor &0.13/\sqrt R&
       \sqrt\Lambda+2.6\sqrt R
 \end{array}
\]
with \(z_{\max}\) rounded down to a whole number of cells.
For \(\Lambda=16,64,256\), the zero-padded probability vectors
differ by less than \(10^{-10}\) in total variation. We also
check \(\psi_0\) against \eqref{eq:overlap} and the retained
probability against one. These are stability checks, not analytic
truncation bounds.

In figure~\ref{fig:packet-orbit} the orbit at \(q=1/4\) has
\(y_-=0.188275\), \(y_+=3.270086\) and
\(\tau_0=T_q(1/\beta)/\beta=0.358711\).
Put \(\eta=s/\beta=y^{-1/2}\), \(\tau=t/\beta\) and
\(u=(1+\eta)/2+\ii(\tau-\tau_0)\).
For panel (a), \eqref{eq:overlap} gives
\[
 Q_{\psi_{\ii t_0}}(w)=
 \left(\frac{\eta}{|u|^2}\right)^{3/2}
 \exp\!\left[\Lambda\left(2\Re\frac1u-1-\frac1\eta\right)\right].
\]
For (b) and (c) we evaluate the projection integral above at
each \((\eta,\tau)\), using \(p_{64}\) and
\((p_{64}+p_{65})/\sqrt2\), respectively, before taking the
squared modulus. On the \(420\times480\) grid, refinement changes the
absolute probabilities by less than \(10^{-12}\). At the two tips the unscaled ratio is
\[
 \frac{Q_{+_0}}{Q_{K_{64}}}(y_\pm,0)
 =\frac12\left|1+\frac{\psi_{65}}{\psi_{64}}\right|^2
 \qquad(\eta=y_\pm^{-1/2},\ t=0).
\]

\subsection{Mass distribution and transitions at a single site}\label{app:num-site}

In figure~\ref{fig:orbit-test}(a), the recurrence gives
\(\beta(a_n,b_{n+1})/\Lambda\) for \(0\le n\le\Lambda\);
\eqref{eq:jt-elliptic} gives \(\beta(A,B)=((a_y+b_y)/2,(b_y-a_y)/4)\)
at \(q=n/\Lambda\). For panel (b), take \(n=\Lambda/4\) and integrate
\(p_n(z^2)^2\dd\mu_\Lambda(z)\) up to \(\sqrt{\Lambda y}\),
including the fraction of the final cell. Compared with the cumulative
law \eqref{eq:arcsine}, the maximum absolute deviations on the grid are
\(0.10336,0.05255,0.02843\) for \(\Lambda=16,64,256\);
mesh refinement changes the curves by less than \(10^{-5}\).

For panel (c), remove the phase of the band center and evolve
for \(t=\lambda/(2\Lambda B)\). With
\(\widehat Y_q=(H/\Lambda-A)/(2B)\), \eqref{eq:spectral-harmonic}
gives, at fixed \(k,\lambda\) and \(n/\Lambda\to q>0\),
\begin{equation}
 W_k(\lambda)=\ii^k\bra{K_{n+k}}\ee^{-\ii\lambda\widehat Y_q}\ket{K_n}
 \ \longrightarrow\
 \ii^k\int_0^{2\pi}\ee^{-\ii\lambda\cos\vartheta-\ii k\vartheta}
 \frac{\dd\vartheta}{2\pi}=J_k(\lambda).
 \label{eq:wave}
\end{equation}
At \(n=\Lambda/4\), \(k=0,1\) we evaluate
\[
 W_k(\lambda)=\ii^k\int_0^\infty p_{n+k}(z^2)p_n(z^2)
 \exp\left[-\ii\lambda\frac{z^2/\Lambda-\beta A}{2\beta B}\right]\dd\mu_\Lambda(z).
\]
On the grid \(\lambda=0,0.05,\ldots,12\) the maximum deviations
of the \emph{complex} amplitudes from \(J_k\) are
\[
\begin{array}{c|cc|cc}
 \Lambda &|\beta a_n/\Lambda-\beta A|&|\beta b_{n+1}/\Lambda-\beta B|&
 \max|W_0-J_0|&\max|W_1-J_1|\\\hline
 16&0.08890&0.10769&0.22487&0.17417\\
 64&0.02221&0.02760&0.02881&0.06709\\
 256&0.00555&0.00695&0.01027&0.02135
\end{array}
\]
Refinement changes the entries by less than \(10^{-10}\).
Panel (c) shows \(\Re W_1\) at selected grid points.

\subsection{Numerical continuation through threshold contact}\label{app:num-edge}

In figure~\ref{fig:edge-contact} use \(e_*\) as the energy unit and
put \(y=a+(b-a)\sin^2(\theta/2)\). Before contact decrease \(r=a/b\)
from one to zero. For \(D>2\) continue at \(a=0\) with
\(\kappa/\beta=1-[b(0)/b]^{1/D}\). Centering before contact and
\eqref{eq:edge-height} on both branches give
\[
 b(r)=\av{[r+(1-r)\sin^2(\theta/2)]^{-1/D}}^D,\qquad
 \frac{|t|}{\beta}=\frac{\sqrt{(1-a)(b-1)}}{2}
 \left[1-\av{\frac{y^{1-1/D}-1}{y-1}}\right].
\]
For \(0<\theta<\pi\) we use \(u=\log\tan(\theta/2)\), so that
\(\dd\theta/\pi=\dd u/(\pi\cosh u)\). Halving the mesh spacing
from \(0.08\) to \(0.04\) on \([-104,50]\) changed the dimensionless
data by less than \(10^{-9}\).

The scripts in \texttt{anc/} reproduce these comparisons:
\texttt{orbits.py} computes the JT orbits, site probabilities
and growth curve, \texttt{geometry.py} the thermal overlaps and
edge data, and \texttt{btz\_slices.py} the BTZ sections.

\end{document}